\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{2ec9c2ef2690539dec29f1a8829279d692602f1171e7b0834226bcde1a48aa84}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cO}{\mathcal O}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cW}{\mathcal W}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fm}{\mathfrak m}
\newcommand{\one}{\mathbf 1}
\newcommand{\Nm}{\mathrm N}
\newcommand{\card}[1]{\##1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\rep}[1]{[#1]}
\newcommand{\Zone}{Z^1}
\newcommand{\Bone}{B^1}
\newcommand{\Hone}{H^1}
\newcommand{\cyc}{\chi_{\mathrm{cyc}}}
\newcommand{\cycb}{\bar\chi_{\mathrm{cyc}}}
\newcommand{\eD}{e_D}
\newcommand{\Kum}{K}
\newcommand{\Geo}{\mathrm{Geo}}
\newcommand{\Pts}{\mathrm{Pts}}
\newcommand{\Picone}{\mathrm{Pic}_1}
\newcommand{\Picp}{\mathrm{Pic}_p}
\newcommand{\dF}{\abs{d_F}}

\newcommand{\finsum}{\sum\nolimits^{\mathrm f}}
\newcommand{\finprod}{\prod\nolimits^{\mathrm f}}
\newcommand{\Mt}{\widetilde M}
\newcommand{\cst}{c_*}
\newcommand{\Xip}{\Xi}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}
\DeclareMathOperator{\Gen}{Gen}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\red}{red}

\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Kumm}{Kum}
\DeclareMathOperator{\Good}{Good}

\DeclareMathOperator{\col}{col}

\DeclareMathOperator{\Ex}{E}
\numberwithin{equation}{section}
\newcounter{Hequation}
\AddToHook{env/equation/begin}{\stepcounter{Hequation}}

\newcommand{\mainletter}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}\renewcommand{\theHtheorem}{main.#1}}

\title{Generating Selmer Classes in Cyclic Twists of Odd Prime Degree}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Generating Selmer Classes in Cyclic Twists of Odd Prime Degree}

\hypersetup{
  pdftitle={Generating Selmer Classes in Cyclic Twists of Odd Prime Degree},
  pdfauthor={Yifeng Li},
  pdfsubject={Let p be an odd prime. We study twists of semisimple p-adic Galois representations carrying a commuting action of Q\_p(zeta\_p). A Selmer class is generating if it survives every nonzero idempotent commuting with both actions. Under Brauer injectivity, local invariant hypotheses, a Frobenius condition, stable local conditions and the existence of a nonzero symmetric or skew-symmetric isotropic cyclotomic form, we prove that the number of twists of height at most H admitting a generating class, each counted with a fixed power of one plus its rational Selmer dimension as weight, is o(H (log H)\textasciicircum(kappa-1)), where kappa = (p-1)/[F(mu\_p):F] for the base field F. The height of a twist by a character is the product of the norms of the primes outside a fixed finite set at which the character ramifies; the applications also order the characters, and the cyclic fields of degree p they cut out, by the absolute discriminant of the field. The proof uses a signed obstruction to lifting and cancellation of its nontrivial Fourier coefficients. For realisation classes satisfying the hypotheses of the paper, a comparison of paired constituents gives density-one vanishing of the rational Selmer space in both orderings, simultaneous Diophantine stability for finite lists of abelian and curve realisations in the discriminant order, and convergence to zero of every moment of positive integer order of the new corank. The results are formalised in Lean 4.},
  pdfkeywords={Selmer groups, cyclic twists, abelian varieties, Diophantine stability, rank growth, Galois cohomology, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $p$ be an odd prime. We study twists of semisimple $p$-adic Galois representations carrying a commuting action of $\Qp(\zeta_p)$. A Selmer class is generating if it survives every nonzero idempotent commuting with both actions. Under Brauer injectivity, local invariant hypotheses, a Frobenius condition, stable local conditions and the existence of a nonzero symmetric or skew-symmetric isotropic cyclotomic form, we prove that the number of twists of height at most $H$ admitting a generating class, each counted with a fixed power of one plus its rational Selmer dimension as weight, is $o(H(\log H)^{\kappa-1})$, where $\kappa=(p-1)/[F(\mu_p):F]$ for the base field $F$. The height of a twist by a character is the product of the norms of the primes outside a fixed finite set at which the character ramifies; the applications also order the characters, and the cyclic fields of degree $p$ they cut out, by the absolute discriminant of the field. The proof uses a signed obstruction to lifting and cancellation of its nontrivial Fourier coefficients. For realisation classes satisfying the hypotheses of the paper, a comparison of paired constituents gives density-one vanishing of the rational Selmer space in both orderings, simultaneous Diophantine stability for finite lists of abelian and curve realisations in the discriminant order, and convergence to zero of every moment of positive integer order of the new corank. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction and main theorems}\label{sec:intro}

% Introduction and main theorems

Let $A$ be an abelian variety over a number field $F$. Mazur and Rubin call $A$ Diophantine
stable in an extension $B/F$ if $A(B)=A(F)$. For $A$ simple, and for a curve of genus at least one
without a condition of simplicity, in each case with all geometric endomorphisms of $A$ or of the
Jacobian defined over $F$, they find a set of primes $\ell$ of positive
density such that for every $n\ge1$ infinitely many cyclic extensions of degree $\ell^n$, completely
split at any prescribed finite set of places, give Diophantine stability \cite[Definition~1.1,
Theorems~1.2 and~1.3, p.~2]{MRStability}. They then
ask whether, for an odd prime $\ell$ and $m\ge1$, the cyclic extensions of degree $\ell^m$ of $F$
without new points have density one when ordered by conductor \cite[Question~A, p.~2]{MRQuestion}.
In degree $\ell$, Smith writes the rank over the field cut out by a nontrivial character as the rank
over $F$ plus the rank of a twist of dimension $(\ell-1)\dim A$ and, for odd $\ell$, expects no rank
growth for $100\%$ of the cyclic extensions of degree $\ell$, the diagonal entries of the symmetric
Cassels--Tate pairings of even index being the obstacle to proving it \cite[Example~3.9, (3.4),
pp.~15--16]{SmithII}; when $A[\ell^\infty]$ has alternating structure and satisfies the further
conditions of that case, he shows that the rank grows by at most $\ell-1$ for $100\%$ of these
extensions \cite[Example~3.9, p.~16]{SmithII}. We prove a theorem on generating Selmer classes of
twisted $p$-adic representations and, from it, a density-one vanishing theorem for rational Selmer
spaces under the realisation hypotheses of \cref{sec:realizations}, for every odd prime $p$ and in
both natural orderings.

For an algebraic closure $L$ of a number field $F$ and $G=\Gal(L/F)$, the twisted Selmer space $S_\chi$ of a character $\chi\colon G\to\Fp$, its
dimension $r_\chi$ and the generating event $\Gen(\chi)$, that some class survives every nonzero
idempotent commuting with $\rho$ and $Z$, are defined in \cref{def:selmer}, the conditions on
$(\rho,Z,C)$ and $\beta$ in \cref{def:conditions,def:isotropic}, and Brauer injectivity (B0) and the local
invariant hypotheses (B1) in \cref{def:core-inputs}. The nontrivial characters are ordered in two
ways (\cref{def:samples}): $\cX_S(H)$ consists of those whose support $h_S(\chi)$, the set of primes
outside $S$ at which $\chi$ ramifies, has norm product at most $H$, and $\cD(X)$ of those whose field
$B_\chi=L^{\ker\chi}$ has $\abs{d_{B_\chi}}\le X$; $m_\cY(U,P)$ is the proportion of
$\chi\in\cY\cap U$ with property $P$. Put $\kappa=(p-1)/[F(\mu_p):F]$, $s(H)=H(\log H)^{\kappa-1}$
and $b(H)=\log\log H$.

\begingroup\mainletter{A}
\begin{theorem}\label{thm:generating}
Assume B0, let $p$ be an odd prime and assume B1 for $p$. Let $F$ be a number field with algebraic
closure $L$, $G=\Gal(L/F)$, $n\in\N$, $V=\Qp^n$, $\rho$ a representation of $G$ on $V$, $Z\in
\End_{\Qp}(V)$, $S$ a finite set of primes of $F$, $C$ a family of local conditions for $(\rho,Z)$
and $\beta$ a bilinear form on $V$. Suppose that $(g,x)\mapsto\rho(g)x$ is jointly continuous on
$G\times V$, $Z\rho(g)=\rho(g)Z$ for all $g$, $\Phi_p(Z)=0$ for the $p$-th cyclotomic polynomial
$\Phi_p$, $S$ contains every prime above $p$, $(\rho,Z)$ is semisimple, $\rho$ is unramified
outside $S$, $(\rho,Z)$ has no Frobenius roots outside $S$, $C$ is stable, $\beta\ne0$, either
$\beta(x,y)=\beta(y,x)$ for all $x,y$ or $\beta(x,y)=-\beta(y,x)$ for all $x,y$,
$\beta(Zx,Zy)=\beta(x,y)$ for all $x,y$, and $\beta$ is cyclotomic and isotropic for
$(\rho,Z,S,C)$. Write $S_\chi$, $r_\chi$ and $\Gen(\chi)$ for the objects of \cref{def:selmer}
attached to $(\rho,Z,S,C)$. Then:
\begin{enumerate}[label=(\roman*)]
\item $S_\chi$ is finite-dimensional for every character $\chi$, including $\chi=0$;
\item $\cX_S(H)$ is finite for every real $H$;
\item for every $h\in\N$,
\[
\frac1{s(H)}\finsum_{\chi\in\cX_S(H)}\one_{\Gen(\chi)}(1+r_\chi)^h\longrightarrow0\qquad(H\to\infty);
\]
\item there are a map $\cG$ assigning to every real $H$ a set $\cG(H)$ of sets of primes of $F$ and a
real $K$ such that for every $M\in\N$ there is $C_1$ with
\[
\card\{\chi\in\cX_S(H):h_S(\chi)\notin\cG(H)\}\,b(H)^M\le C_1\,s(H)
\]
eventually, and
\[
\finsum_{\chi\in\cX_S(H)}\one_{h_S(\chi)\in\cG(H)}\one_{\Gen(\chi)}\,p^{r_\chi/(p-1)}\le K\,s(H)
\]
eventually;
\item for every $h\in\N$ there is $C_2$ with $\finsum_{\chi\in\cX_S(H)}(1+r_\chi)^{2h}\le
C_2(1+b(H))^{2h}s(H)$ eventually.
\end{enumerate}
\end{theorem}
% Lean: Statements.GeneratingClassesOdd (B0199/Statements/Main.lean), generating_classes (B0199/Main.lean), R0544 (B0199/Verify.lean), Moment.Assembly.generatingClassesOdd, Moment.Assembly.charSample_finite, Moment.Assembly.tendsto_generating, Moment.Assembly.rank_moment, Moment.Assembly.generating_moment, Moment.Assembly.supports_moment (B0199/Moment/Generating.lean), Moment.Assembly.exists_levelStart, Moment.Assembly.tendsto_liftableGenerating (B0199/Moment/Descent.lean), Moment.Algebra.stepDescent (B0199/Moment/Algebra/Truncation.lean), thm_generating_classes (P0076/Theorems.lean)
\endgroup

Since $\cX_S(H)$ is finite, (iii) for $h=0$ says that
$\card\{\chi\in\cX_S(H):\Gen(\chi)\}/s(H)\to0$. If moreover the only subspaces of $V$ stable under
$\rho(G)$ and $Z$ are $0$ and $V$, then $\chi$ is generating if and only if $S_\chi\ne0$, so that
$\card\{\chi\in\cX_S(H):S_\chi\ne0\}/s(H)\to0$ and
$s(H)^{-1}\sum_{\chi\in\cX_S(H),\,S_\chi\ne0}(1+r_\chi)^h\to0$ for every $h\in\N$: as $\beta\ne0$
forces $n\ne0$, the identity is a nonzero idempotent, and every nonzero idempotent commuting with
$\rho(G)$ and $Z$ has stable image $V$ and equals $1$.
% Lean: cor_generating_count, generating_iff_of_simple (P0076/Generating.lean)
For $p=2$ the quadratic predecessor of Theorem~A is \cite[Theorem~G]{LiGoldfeld}: for a symmetric
form and square classes ordered by the discriminant weight, the weighted average over generating
classes tends to zero.

A cyclic realisation $A$ at $(p,F,L)$ carries a $p$-adic representation $\rho_A$ of $G$ on
$W=\Qp^{2\dim A}$, a finite set $S_A$ of primes, a group $\Geo$ of geometric points, an assigned
corank function $\corank_A$ and Kummer local conditions (\cref{def:realization}); a realisation
class assigns a set of realisations to every $(p,F,L)$. The rational Selmer space $S_\chi(A)$ is
that of $\rho_A\otimes1$ on $V=W^{p-1}$ twisted by $Z^{\rep{\chi(g)}}$, with $Z$ the companion
matrix of $\Phi_p$, and self-dual constituents are defined in
\cref{def:columns,def:realization-objects}. The Selmer and general Selmer hypotheses are the fields
(1)--(13) and (1)--(19) of \cref{def:selmer-hypotheses,def:general-hypotheses}.

\begingroup\mainletter{B}
\begin{theorem}\label{thm:vanishing}
Let $\cA$ be a cyclic realisation class, $p$ an odd prime, $F$ a number field with algebraic
closure $L$ and $A\in\cA(p,F,L)$. Suppose that either
\begin{enumerate}[label=(\alph*)]
\item $\cA$ satisfies the general Selmer hypotheses, or
\item $\cA$ satisfies the Selmer hypotheses and $A$ has self-dual constituents.
\end{enumerate}
Then for every set $U$ of characters of positive lower density in $\cX_{S_A}$,
\[
m_{\cX_{S_A}}\bigl(U,\,S_\chi(A)=0\bigr)(H)\longrightarrow1\qquad(H\to\infty),
\]
and for every set $U$ of characters of positive lower density in $\cD$,
\[
m_{\cD}\bigl(U,\,S_\chi(A)=0\bigr)(X)\longrightarrow1\qquad(X\to\infty).
\]
\end{theorem}
% Lean: Statements.SelmerVanishing, Cyclic.CyclicRealization.SelmerVanishesAlmostAlways (B0199/Statements/Main.lean), selmer_vanishing (B0199/Main.lean), R0545 (B0199/Verify.lean), Cyclic.rationalSelmerVanishing_of_sparse (B0199/Theorems/Selmer.lean), Cyclic.rationalSelmerVanishing_of_dualSelmer (B0199/Theorems/DualSelmer.lean), Cyclic.tendsto_massIn_one (B0199/Densities/Mass.lean), thm_selmer_vanishing (P0076/Theorems.lean)
\endgroup

Keliher and Park prove, under the extended Riemann hypothesis and for an elliptic curve $E$ over a
number field whose mod-$p$ image contains $\mathrm{SL}_2(\Fp)$, that for odd $p$ the cyclic
extensions of degree $p$ without rank growth, ordered by the product of the norms of all their
ramified primes, have lower density at least $\prod_{k\ge0}(1+p^{-k})^{-1}$ \cite[Theorem~1.1, (3), p.~2]{KP}. Kistner
states, for an odd prime $p$, an elliptic curve $E$ over $\Q$ with irreducible $E[p]$ and a fixed
nontrivial finite abelian $p$-group, with the marked extensions ordered by their conductor, that the rank and the Selmer corank do not increase
with probability tending to one \cite[Theorems~6.1 and~7.1]{KistnerDraft}, and that in cyclic
degree $p$ the exponential means of both increments tend to one \cite[Corollary~6.4,
Section~6.7, and Theorem~7.1]{KistnerDraft}.

Let $\cB(X)$ be the set of intermediate fields $B$ of $L/F$ with $B/F$ Galois of degree $p$ and
$\abs{d_B}\le X$, and $m_\cB(P)(X)$ the proportion of $B\in\cB(X)$ with property $P$. A curve
realisation $X$ has a Jacobian $J_X$ and a $G$-set $\Pts$ of points (\cref{def:realization});
$A(B)$ and $X(B)$ are the elements of $\Geo$ and $\Pts$ fixed by $\Gal(L/B)$. The stability and
general stability hypotheses add the fields (20)--(26) of \cref{def:stability-hypotheses}.

\begingroup\mainletter{C}
\begin{theorem}\label{thm:stability}
Let $\cA$ be a cyclic and $\cC$ a curve realisation class, $p$ an odd prime, $F$ a number field
with algebraic closure $L$, $k,l\in\N$, $A_1,\dots,A_k\in\cA(p,F,L)$ and
$X_1,\dots,X_l\in\cC(p,F,L)$. Suppose that either
\begin{enumerate}[label=(\alph*)]
\item $(\cA,\cC)$ satisfies the general stability hypotheses, or
\item $(\cA,\cC)$ satisfies the stability hypotheses and every $A_i$ and every Jacobian $J_{X_j}$
has self-dual constituents.
\end{enumerate}
Then $m_\cB(P)(X)\to1$ as $X\to\infty$, where $P(B)$ is the property that $A_i(B)=A_i(F)$ and
$\corank_{A_i}(B)=\corank_{A_i}(F)$ for every $i$, and $X_j(B)=X_j(F)$ for every $j$.
\end{theorem}
% Lean: Statements.DiophantineStability, Cyclic.StableAlmostAlways (B0199/Statements/Main.lean), diophantine_stability (B0199/Main.lean), R0546 (B0199/Verify.lean), Cyclic.exists_exceptional_fields, Cyclic.diophantineStability_of_sparse (B0199/Theorems/Stability.lean), Cyclic.vsub_mem_of_cyclicField, Cyclic.exists_exceptional_fields_curve, Cyclic.curveStability_of_sparse (B0199/Theorems/Curves.lean), Cyclic.curveStability_of_dualSelmer (B0199/Theorems/DualSelmer.lean), Cyclic.exists_nsmul_mem_of_finrank_le (B0199/Theorems/Ranks.lean), Cyclic.nsmul_mem_bot, Cyclic.exists_finite_representatives (B0199/Theorems/Points.lean), thm_diophantine_stability (P0076/Theorems.lean)
\endgroup

Kistner proves in Lean, for every odd prime $p$ and every $m>0$, that the points of an abelian
variety over a number field are unchanged in a proportion tending to one of the cyclic extensions
of degree $p^m$ in a fixed algebraic closure, ordered by the absolute norm of the finite conductor
(\texttt{MRField.mazurRubinQuestionA} of 23 December 2026, \cite[QuestionAnswer.lean,
lines~30--37]{KistnerQuestion}). The conductor--discriminant formula \cite[V, Theorem~3.27,
p.~165]{CFT} expresses the relative discriminant of an abelian extension through the conductors of
its characters. OpenAI prove in Lean that the $p^\infty$-Selmer corank of an abelian variety equals
its Mordell--Weil rank over every finite extension of the base \cite[Corollary~1.8, p.~14]{OAIsha},
formally \path{SAV.Corollary1_10} of \cite{OAIMath}, and Mazur, Rubin and Silverberg decompose the
restriction of scalars along a finite abelian extension, up to isogeny, into the twists attached to
its cyclic subextensions \cite[Theorems~5.2 and~5.5, pp.~10--11]{MRS}. Theorem~C is the counterpart,
for realisation classes and in the discriminant order, of the prime-degree case of Question~A, together with simultaneous stability for curves and
coranks. What this paper adds is the generating class theorem for jointly semisimple
representations, the phase of the obstruction at the two ends for odd primes, and the reduction of
the general case to it through paired constituents.

For a finite list of abelian varieties $A_i/F_i$ and every sufficiently
large prime $\ell$, OpenAI prove in Lean point stability, vanishing of the $\ell$-primary
Tate--Shafarevich groups and nonvanishing of the twisted $L$-values at $1$, simultaneously over
$F_iM$, after base change from $F_i$ to $F_iM$, with $M$ the maximal subfield of $\Q(\zeta_q)$ of
$\ell$-power degree, for a Chebotarev set of primes $q\equiv1\pmod\ell$ \cite[Theorem~14.1, p.~83]{OAIArtin},
with \path{BSD.P8.Simultaneous.simultaneous} in \cite{OAIMath}. Wang proves, for a finite list of
abelian varieties over number fields, every sufficiently large prime $\ell$ and every $a\ge1$, that
infinitely many cyclic extensions of $\Q$ of degree $\ell^a$ with prescribed splitting and
disjointness add no points to any member after compositum \cite[Theorem~1.1, p.~1]{Wang}.

For a cyclic realisation $A$ and an intermediate field $B$ of $L/F$ put
$\Delta(B)=\corank_A(B)-\corank_A(F)$, the difference taken in $\R$. A set $\mathcal V$ of
intermediate fields has positive lower density in $\cB$ if there is $c>0$ with
$m_\cB(B\in\mathcal V)(X)\ge c$ eventually; for sets of characters positive lower density, and the
field average $\Ex_\cB$, are those of \cref{def:samples}. The moment and general moment hypotheses are (1)--(13) with (20), and
(1)--(20).
% Lean: FieldLowerDensity, eventually_fields_of_density (P0076/Relative.lean)

\begingroup\mainletter{D}
\begin{theorem}\label{thm:moments}
Let $\cA$ be a cyclic realisation class, $p$ an odd prime, $F$ a number field with algebraic closure
$L$ and $A\in\cA(p,F,L)$. Suppose that either $\cA$ satisfies the general moment hypotheses, or
$\cA$ satisfies the moment hypotheses and $A$ has self-dual constituents. Write $S=S_A$. Then for
every integer $h\ge1$:
\begin{enumerate}[label=(\alph*)]
\item as $X\to\infty$ and $H\to\infty$ respectively,
\[
\Ex_\cB(\Delta^h)(X)\longrightarrow0,\qquad
\frac1{\card\cX_S(H)}\finsum_{\chi\in\cX_S(H)}\Delta(B_\chi)^h\longrightarrow0;
\]
\item for every set $\mathcal V$ of intermediate fields of positive lower density in $\cB$ and every
set $U$ of characters of positive lower density in $\cX_S$, as $X\to\infty$ and $H\to\infty$
respectively,
\[
\frac{\finsum_{B\in\cB(X)\cap\mathcal V}\Delta(B)^h}{\card(\cB(X)\cap\mathcal V)}\longrightarrow0,
\qquad
\frac{\finsum_{\chi\in\cX_S(H)\cap U}\Delta(B_\chi)^h}{\card(\cX_S(H)\cap U)}\longrightarrow0.
\]
\end{enumerate}
\end{theorem}
% Lean: cor_moments_vanish, cor_restricted_moments_vanish, NewCorankMomentsVanish, RestrictedNewCorankMomentsVanish, newCorankMomentsVanish_of, restrictedMomentsVanish_of, newCorank_nonneg_field, newCorank_nonneg_char, positive_fields_tendsto_zero, positive_chars_tendsto_zero (P0076/Moments.lean), cor_moments_self_dual, cor_moments_general, cor_sparse_self_dual, cor_sparse_general (P0076/Corollaries.lean), pow_le_split, average_split, tendsto_zero_of_split, restricted_average_le (P0076/Averages.lean), FieldLowerDensity, eventually_fields_of_density (P0076/Relative.lean), Cyclic.newCorank_eq, Cyclic.selmerTwist_ne_bot_of_newCorank, Cyclic.finsum_mem_le_of_le (B0199/Theorems/MomentBounds.lean), Cyclic.newCorankMomentsBounded_of_selfDual (B0199/Theorems/Moments.lean), Cyclic.boundedNewRankMoments_of_dualSelmer (B0199/Theorems/DualMoments.lean)
\endgroup

Smith proves, for every prime $\ell$ and every abelian variety $A/F$, that there are $c_0,C_0>0$,
depending on $A$, $F$ and $\ell$, such that for $H>C_0$ and every positive integer
$m<c_0\log\log\log H$ the sum of $\exp(m\rank A(K))$ over the cyclic extensions $K$ of degree $\ell$
with absolute discriminant at most $H$ is at most $\exp(C_0m^2)$ times their number
\cite[Theorem~1.1, p.~2]{SmithII}. He bounds the $g$-th moment of the Selmer size normalised by the
largest favoured divisor \cite[Theorem~2.6, p.~7]{SmithII}, for local conditions in the sense of
\cite[Definition~4.3, p.~22]{SmithI}, and gives finitely many quotients $N/T_1,\dots,N/T_k$
of the twistable module $N$ such that every admissible twist is favoured for one of them \cite[Remark~2.8, p.~7]{SmithII}.

\paragraph{The two arguments.} The proof of Theorem~A counts integral representatives level by
level. For almost all supports a generating class yields a full column with at least
$p^{r_\chi/(p-1)}$ level-two representatives up to a bounded factor (\cref{prop:full-columns}),
tested by the Frobenius equations of the first moment (\cref{prop:first-moment}). A relative phase
$\Phi_m\in p^{-1}\Z/\Z$ vanishes on every level-two representative that is the reduction of a level-$(m+1)$
representative once $(-1)^m$ equals the sign $\epsilon_T$ of the residue form (\cref{lem:residue-sign,prop:phase}).
After the missing vertex of a cube of labels is recovered (\cref{sec:cube}), the phase enters at the
surviving endpoint with the coefficient $(-1)^m a(-2\cst)\ne0$ for every nonzero frequency $a$
(\cref{sec:ends}), and Frobenius cancellation on a compositum whose rows are separated by conjugated
inertia makes these frequencies negligible (\cref{prop:cancellation}). Averaging over the $p$
frequencies, the number of pairs surviving from one selected level to the next is at most $1/p$
times the current count plus $o(s(H))$, for each fixed truncation; iterating and removing the
truncation proves Theorem~A. The comparison of pairing values, the recovery of a missing corner, the
cancellation of the character sums and the contraction between levels follow Martin over the rational numbers \cite[pp.~10--11,
Lemma~20.1, Propositions~24.1 and~27.2, Section~27]{Martin}, and the missing corner and the average
over coloured cubes are carried out for quadratic twists over number fields in \cite[Sections~6
and~9.1]{LiGoldfeld}. The second argument removes the self-dual restriction. A simple summand with a
form of its own satisfies the conclusions of Theorem~A (\cref{prop:realization-algebra}(b),(c)), and
in the self-dual case the nonzero Selmer spaces have density zero (\cref{prop:blocks}(c)). When a
simple summand pairs only with a different one, finite duality and the trace identities of fields
(18) and (19) give the two parts equal Selmer dimension for the same twist
(\cref{prop:equal-dimensions}); the partner supplies a second class, and the sum of the two survives
every nonzero commuting idempotent (\cref{prop:blocks}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0199}{\texttt{B0199}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:generating,thm:vanishing,thm:stability} are the results \texttt{R0544}, \texttt{R0545} and
\texttt{R0546}, and in the
Lake project \href{https://github.com/yifen9/math/tree/main/papers/P0076/lean}{\texttt{papers/P0076/lean}}
of \cite{li2026math}, where \cref{thm:moments} is the theorem \path{cor_moments_vanish} with
\path{cor_restricted_moments_vanish}. \Cref{app:lean} lists the declarations of every numbered
statement.

\section{Twists and local conditions}\label{sec:defs}

% Twists and local conditions

\subsection{Places, characters and samples}\label{sec:defs-samples}

We have $0\in\N$. Cardinalities, finite sums, quotients, dimensions, logarithms
and powers are total as in \cref{app:lean}. \emph{Eventually} means for all sufficiently large real
parameters; limits are along the reals. Throughout, $p$ is a prime, $F$ a
number field, $L$ an algebraic closure of $F$ and $G=\Gal(L/F)$ with its Krull topology.

\begin{definition}\label{def:places}
A \emph{prime} of $F$ is a nonzero prime ideal $\fq$ of $\cO_F$, with norm
$\Nm\fq=\card(\cO_F/\fq)$ and valuation $\ord_\fq$; a \emph{place} is a prime or an
infinite place. For each prime $\fq$ fix a prime $\fP_\fq$ of $\cO_L$ above it, with stabiliser
$G_\fq$ and inertia group $I_\fq$. For each infinite place $v$ fix, if there is one, an embedding
$\iota_v\colon L\to\C$ inducing $v$, and put $G_v=\{g\in G:\abs{\iota_v\circ g}=\abs{\iota_v}\}$, or $G_v=G$ if there is none. For a finite set $S$ of
primes a place is \emph{old} if it lies in $S$ or is infinite. A
\emph{Frobenius} at a prime $\fP$ of $\cO_L$ above $\fq$ is a $\varphi\in G$ with
$\varphi(x)-x^{\Nm\fq}\in\fP$ for all $x\in\cO_L$. $\abs{d_K}$ is the absolute discriminant
of a number field $K$.
\end{definition}
% Lean: Arithmetic.PrimeIdeal, Arithmetic.primeNorm, Arithmetic.absoluteDiscriminant, Arithmetic.Place, Arithmetic.ord (B0198/Arithmetic/Defs.lean), Twists.primeAbove, Twists.embeddingAbove, Twists.infiniteDecomposition, Twists.decomposition, Twists.IsOld, Twists.IsFrobenius (B0198/Statements/Main.lean)

\begin{definition}\label{def:samples}
A \emph{character} is a locally constant homomorphism $\chi\colon G\to\Fp$, the
trivial one written $0$; $\rep a\in\{0,\dots,p-1\}$ represents $a\in\Fp$, and $B_\chi=L^{\ker\chi}$. For a finite set $S$
of primes the \emph{support} of $\chi$ is $h_S(\chi)=\{\fq\notin S:\chi(g)\ne0\text{ for some }g\in
I_\fq\}$, and $\Nm h_S(\chi)=\finprod_{\fq\in h_S(\chi)}\Nm\fq$, or $1$ if
$h_S(\chi)$ is infinite. For reals $H,X$ put
\[
\cX_S(H)=\{\chi\ne0:\Nm h_S(\chi)\le H\},\qquad \cD(X)=\{\chi\ne0:\abs{d_{B_\chi}}\le X\},
\]
where $\abs{d_B}=0$ for $F\subseteq B\subseteq L$ with $[B:F]=\infty$; $\cB(X)$ is the set of such $B$ Galois over $F$ with $[B:F]=p$ and $\abs{d_B}\le X$. Put
\[
\kappa=\frac{p-1}{[F(\mu_p):F]},\qquad s(H)=H(\log H)^{\kappa-1},\qquad
H_X=\Bigl(\frac X{\dF^p}\Bigr)^{1/(p-1)}.
\]
For a family $\cY$ of sets
$\cY(x)$ of characters, a set $U$ and a property $P$,
\[
m_\cY(U,P)(x)=\frac{\card\{\chi\in\cY(x)\cap U:P(\chi)\}}{\card(\cY(x)\cap U)},
\]
and $U$ has \emph{positive lower density} in $\cY$ if there is $c>0$ with
$\card(\cY(x)\cap U)/\card\cY(x)\ge c$ eventually. For a property $P$ and a function $f$ of
intermediate fields,
\[
m_\cB(P)(X)=\frac{\card\{B\in\cB(X):P(B)\}}{\card\cB(X)},\qquad
\Ex_\cB(f)(X)=\frac1{\card\cB(X)}\finsum_{B\in\cB(X)}f(B).
\]
\end{definition}
% Lean: Cyclic.PChar, Cyclic.fieldOf, Cyclic.ramifiedAt, Cyclic.supportSet, Cyclic.supportNorm, Cyclic.charSample, Cyclic.kappa, Cyclic.scale, Cyclic.discAbs, Cyclic.discSample, Cyclic.massIn, Cyclic.PositiveLowerDensityP, Cyclic.cyclicFields, Cyclic.fieldMass, Cyclic.fieldAverage (B0199/Statements/Defs.lean), Cyclic.supportBound (B0199/Statements/Realizations.lean)

\subsection{Twisted Selmer spaces}\label{sec:defs-selmer}

\begin{definition}\label{def:cohomology}
Let $H$ be a topological group, $V$ a topological $\Qp$-vector space and $R\colon H\to\End_{\Qp}(V)$
any map. $\Zone(H,R)$ is the space of continuous $u\colon H\to V$ with $u(gh)=u(g)+R(g)u(h)$,
$\Bone(H,R)$ the space of maps $g\mapsto R(g)x-x$ with $x\in V$, and
$\Hone(H,R)=\Zone(H,R)/(\Zone(H,R)\cap\Bone(H,R))$.
For $n\in\N$, $V=\Qp^n$ with the product
topology, maps $\rho\colon H\to\End_{\Qp}(V)$ and $Z\in\End_{\Qp}(V)$, and $\chi\colon H\to\Fp$, the
\emph{twist} is $\rho_\chi(g)=g_\chi=Z^{\rep{\chi(g)}}\rho(g)$.
\end{definition}
% Lean: Cyclic.SpaceP, Cyclic.twistP, Cyclic.cocyclesP, Cyclic.coboundariesP, Cyclic.H1P, Cyclic.restrictionP, Cyclic.restrictionH1P (B0199/Statements/Defs.lean)

\begin{definition}\label{def:selmer}
Let $n\in\N$, $V=\Qp^n$, $\rho\colon G\to\End_{\Qp}(V)$ a representation and $Z\in\End_{\Qp}(V)$. For
a place $v$ and a homomorphism $\psi\colon G_v\to\Fp$, continuous or not, let $\rho_{v,\psi}$ be the
twist of $\rho|_{G_v}$ by $\psi$. A family $C$ of \emph{local conditions} consists of a subspace
$C_v(\psi)\subseteq\Hone(G_v,\rho_{v,\psi})$ for each such pair $(v,\psi)$. For a finite
set $S$ of primes and a character $\chi$, the \emph{Selmer space} $S_\chi=S_\chi(\rho,Z,S,C)$ is the
space of $c\in\Hone(G,\rho_\chi)$ whose restriction to $G_v$ lies in $C_v(\chi|_{G_v})$ at every old place
$v$ and is $0$ at every other place, and $r_\chi=\dim_{\Qp}S_\chi$. Then $\chi$ is
\emph{generating}, written $\Gen(\chi)$, if some $u\in\Zone(G,\rho_\chi)$ with class in $S_\chi$
satisfies $e\circ u\notin\Bone(G,\rho_\chi)$ for every nonzero idempotent $e\in\End_{\Qp}(V)$
commuting with $Z$ and all $\rho(g)$.
\end{definition}
% Lean: Cyclic.localTwistP, Cyclic.LocalConditionsP, Cyclic.selmerP, Cyclic.selmerRankP, Cyclic.IsGeneratingP (B0199/Statements/Defs.lean)

\begin{definition}\label{def:conditions}
In the setting of \cref{def:selmer}, $(\rho,Z)$ is \emph{semisimple} if every subspace of $V$ stable
under $Z$ and all $\rho(g)$ has a stable complement; $\rho$ is
\emph{unramified outside} $S$ if $\rho(g)=1$ for every $g$ in the inertia group of a prime $\fP$ of
$\cO_L$ above a prime $\fq\notin S$; and $(\rho,Z)$ has \emph{no
Frobenius roots outside} $S$ if $\rho(\varphi)x=Z^ix$ with $i\in\N$ and $x\in V$ implies $x=0$, for
every Frobenius $\varphi$ at such a $\fP$. The family $C$ is \emph{stable} if,
for every $\Qp$-linear automorphism $e$ of $V$ commuting with $Z$ and all $\rho(g)$, every $v$ and
$\psi$, and all $u,w\in\Zone(G_v,\rho_{v,\psi})$ with $w=e\circ u$, the class of $w$ lies in
$C_v(\psi)$ whenever that of $u$ does. With the $p$-adic cyclotomic
character $\cyc\colon G\to\Zp^\times$, a bilinear form $\beta$ on $V$ is \emph{cyclotomic} if
$\beta(\rho(g)x,\rho(g)y)=\cyc(g)\beta(x,y)$ for all $g,x,y$.
\end{definition}
% Lean: Cyclic.SemisimpleP, Cyclic.UnramifiedOutsideP, Cyclic.NoRootFrobenius, Cyclic.StableP, Cyclic.cyclotomicP, Cyclic.IsCyclotomicP (B0199/Statements/Defs.lean)

\begin{definition}\label{def:isotropic}
A \emph{full lattice} in $V=\Qp^n$ is a set $T=M(\Zp^n)$ for a $\Qp$-linear automorphism $M$ of
$V$; it is \emph{stable} for $(\rho,Z)$ if $ZT\subseteq T$ and $\rho(g)T\subseteq T$ for all $g$. For
$k\in\N$ let $\red_k\colon\Qp\to\Zm{p^k}$ be reduction on $\Zp$ and $0$ outside $\Zp$. A bilinear
form $\beta$ on $V$ is \emph{isotropic} for $(\rho,Z,S,C)$ if there are a stable full lattice $T$ and
$c\in\Qp^\times$ with $c\beta(T,T)\subseteq\Zp$ such that for every old place $v$, every $\psi$, all
$u,w\in\Zone(G_v,\rho_{v,\psi})$ with values in $T$ and classes in $C_v(\psi)$, and every
$k\ge1$, there is a locally constant $b\colon G_v\to\Zm{p^k}$ with
\[
\red_k\bigl(c\beta(u(g),\rho_{v,\psi}(g)w(h))\bigr)=b(g)+\cyc(g)b(h)-b(gh)\qquad(g,h\in G_v),
\]
with $\cyc(g)$ read modulo $p^k$.
\end{definition}
% Lean: Cyclic.IsStableLatticeP, Cyclic.reductionP, Cyclic.IsotropicP (B0199/Statements/Defs.lean)

\subsection{Local invariants and Brauer injectivity}\label{sec:defs-core}

\begin{definition}\label{def:cochains}
For a number field $K$ with algebraic closure $L$, a closed subgroup $H\le\Gal(L/K)$ and an
abelian group $A$ on which $H$ acts additively with locally constant orbit maps $g\mapsto ga$,
\emph{cochains} are arbitrary maps $b\colon H\to A$ and
$\omega\colon H\times H\to A$, with $db(g,h)=b(g)+g\,b(h)-b(gh)$ and
$d\omega(g,h,k)=g\,\omega(h,k)-\omega(gh,k)+\omega(g,hk)-\omega(g,h)$; a $2$-cochain is
\emph{continuous} if it is locally constant on $H\times H$. We write $L^\times$ and $\mu_p(L)$
additively. For $\pi\in K$ and $h\in\Gal(L/K)$ the \emph{Kummer
cochain} $\Kumm_\pi(h)$ is some $a\in\mu_p(L)$ with $h(r)=ar$
for some $r\in L^\times$ with $r^p=\pi$, and arbitrary if there is no such $a$. For a place $v$ of
$K$ and $x\colon G_v\to\Zm p$ put $(x\cup\Kumm_\pi)(g,h)=\rep{x(g)}\,\Kumm_\pi(h)$. For a prime $w$ of
$K$, $e_wf_w$ is its absolute ramification index times its absolute residue degree.
\end{definition}
% Lean: Cohomology.DiscreteModule, Cohomology.DiscreteModule.One, Cohomology.DiscreteModule.Two, Cohomology.DiscreteModule.d₁, Cohomology.DiscreteModule.d₂, Cohomology.DiscreteModule.Continuous₂, Cohomology.unitsModule, Cohomology.DiscreteModule.restrict (B0198/Cohomology/Defs.lean), Cyclic.muAction, Cyclic.muDistribMulAction, Cyclic.muModule, Cyclic.kummerCocycle, Cyclic.cupKummer, Cyclic.localDegree (B0199/Statements/Defs.lean)

\begin{definition}\label{def:core-inputs}
\emph{Brauer injectivity} (B0) is the proposition that for all $K$, $L$ as in \cref{def:cochains} and every continuous $2$-cochain $c$ of $\Gal(L/K)$ in $L^\times$ with $dc=0$, if at
every place $v$ some locally constant $b_v\colon G_v\to L^\times$ has $db_v=c|_{G_v\times G_v}$, then
some locally constant $b\colon\Gal(L/K)\to L^\times$ has $db=c$ \cite{NSW}. The \emph{local invariant hypotheses} (B1) are: for all $K$, $L$ as in \cref{def:cochains} there are additive maps $\inv_v$, one for each place $v$, from the $2$-cochains
of $G_v$ in $\mu_p(L)$ to $\Zm p$ such that
\begin{enumerate}[label=(\roman*)]
\item $\inv_v(db)=0$ for all places $v$ and locally constant $1$-cochains $b$ of $G_v$;
\item for every continuous global $2$-cochain $\omega$ in $\mu_p(L)$ with $d\omega=0$ only finitely
many $\inv_v(\omega|_{G_v\times G_v})$ are nonzero, and their sum is $0$ \cite{NSW};
\item there is $c\in(\Zm p)^\times$ such that $\inv_\fq(x\cup\Kumm_\pi)=c\,x(\varphi)$ for every prime
$\fq\nmid p$ with $\Nm\fq\equiv1\pmod p$, every locally constant homomorphism $x\colon G_\fq\to\Zm p$
vanishing on $G_\fq\cap I_\fq$, every $\pi\in K^\times$ with $\ord_\fq\pi=1$ and every
Frobenius $\varphi\in G_\fq$ at $\fP_\fq$ \cite{NSW};
\item if $K$ contains a primitive $p$-th root of unity, then at every prime $w$ the pairing
$(a,b)\mapsto\inv_w\bigl((g,h)\mapsto\rep{a(g)}\,b(h)\bigr)$ of locally constant homomorphisms
$a\colon G_w\to\Zm p$ and $b\colon G_w\to\mu_p(L)$ has trivial left and right kernels
\cite{NSW}, and there are exactly $p^{2+e_wf_w}$ such $a$ if $w\mid p$ and $p^2$
otherwise \cite{NSW}.
\end{enumerate}
B0, (ii), (iii) and the nondegeneracy in (iv) are, in Brauer-group coordinates, the theorems
\path{Br.inject_global}, \texttt{muRep.res\textsubscript{2}\_finite\_support},
\texttt{muRep.sum\_muInv\_res\textsubscript{2}}, \path{Br.localInv_unram}, \path{Br.frob_formula} and
\path{CRep.Pair.good_cup} of \cite{OAIMath}.
\end{definition}
% Lean: Cyclic.BrauerInjectivityP, Cyclic.CoreInputs (B0199/Statements/Defs.lean)

\section{Supports and Frobenius detection}\label{sec:support}

% Supports and Frobenius detection

Prime ideal counts, ray class sums and power classes are those of batch B0198, the common arithmetic of \cite{LiGoldfeld}.

Throughout, $S$ is a finite set of primes of $F$ containing every prime above $p$, $h$ runs over
finite sets of primes, $\Nm h=\prod_{\fq\in h}\Nm\fq$, and $b=\log\log H$ for real $H$. A prime $\fq$
is \emph{allowed} if $\fq\notin S$ and $\Nm\fq\equiv1\bmod p$; put $w(h)=(p-1)^{\card h}$ if every
prime of $h$ is allowed and $w(h)=0$ otherwise. For a primitive $p$-th root of unity $\zeta\in L$, an
element $\tau\in G$ is a \emph{normalised tame generator} at $\fq$ if $\tau\in I_\fq$ and $\tau(y)=\zeta y$
for all $x\in F^\times$ with $\ord_\fq x=1$ and $y\in L$ with $y^p=x$.

\begin{lemma}[Support weights and dimension]\label{lem:support-weights}
Let $p$ be a prime and $S$ as above.
\begin{enumerate}[label=(\alph*)]
\item There is $C>0$ such that for all real $H\ge3$, finite sets $c$ of primes, sets $Q$ of primes and
$l\in\N$, with $\sigma_Q=\finsum_{\fq\in Q,\,\Nm\fq\le H}w(\{\fq\})/\Nm\fq$,
\[
\finsum_{\Nm h\le H}w(h)\le Cs(H),\quad
\finsum_{c\subseteq h,\,\Nm h\le H}w(h)\le\frac{Cw(c)s(H)}{\Nm c},\quad
\finsum_{\Nm h\le H,\ \card(h\cap Q)\ge l}w(h)\le\frac{Cs(H)\sigma_Q^l}{l!},
\]
and, if every prime of $Q$ is allowed,
$\finsum_{\Nm h\le H,\ \card(h\cap Q)<l}w(h)\le C2^l\exp\bigl(-\frac{p-1}4\finsum_{\fq\in Q,\,\Nm\fq\le H}
\Nm\fq^{-1}\bigr)s(H)$.
\item There are $E\in\N$ and $C>0$ such that every $\cX_S(H)$ is finite; every $h_S(\chi)$ is finite
and consists of primes $\fq$ not above $p$ with $\Nm\fq\equiv1\bmod p$; for every primitive $p$-th
root of unity $\zeta\in L$ and every choice of normalised tame generators $\tau_\fq$ at all allowed
$\fq$, one has $\chi(\tau_\fq)\ne0$ for $\fq\in h_S(\chi)$, and for every $h$ and every
$\gamma$ from primes to $\Fp$ at most $E$ characters satisfy $h_S(\chi)=h$ and $\chi(\tau_\fq)=\gamma(\fq)$
for $\fq\in h$; for every set $\mathcal S$ of sets of primes and real $H$,
$\card\{\chi\in\cX_S(H):h_S(\chi)\in\mathcal S\}\le E\finsum_{h\in\mathcal S,\,\Nm h\le H}w(h)$; and
$\card\cX_S(H)\le Cs(H)$ for $H\ge3$.
\item For every $h_0\in\N$ there is $C$ with
$\finsum_{\chi\in\cX_S(H)}(1+\card h_S(\chi))^{2h_0}\le C(1+b)^{2h_0}s(H)$ eventually.
\item Let $S'$ be a finite set of primes, $K\subseteq L$ finite Galois over $F$ containing every
$x\in L$ with $x^p=1$, with $I_\fq\subseteq\Gal(L/K)$ for $\fq\notin S'$, and $U$ a finite $\Fp$-vector
space on which $G$ acts by additive maps, trivially on $\Gal(L/K)$. There is $C\in\N$ such that for
every finite set $t$ of primes at most $C^{1+\card t}$ locally constant $z\colon G\to U$ with
$z(gh)=z(g)+g\,z(h)$ vanish on $I_\fq$ for every $\fq\notin S'\cup t$.
\item Let $p$ be odd with (B1) and let $(n,\rho,Z,S,C,\beta)$ satisfy the hypotheses of
\cref{thm:generating} other than (B0). Then $S_\chi$ is finite-dimensional for every $\chi$, and there
is $C$ with $r_\chi\le C(1+\card h_S(\chi))$ for every $\chi$.
\end{enumerate}
\end{lemma}
% Lean: Moment.Arith.IsAllowed, Moment.Arith.setNorm, Moment.Arith.supportWeight, Moment.Arith.WeightedSupportCounts, Moment.Arith.CharacterFibres, Moment.Arith.CocycleCountP, Moment.Arith.SelmerRankBound (B0199/Moment/Arith/Conditions.lean), Moment.Datum, Moment.IsNormalisedTame (B0199/Moment/Defs.lean), Moment.Arith.prod_allowed_le, Moment.Arith.sum_prod_le, Moment.Arith.prod_half_le, Moment.Arith.weightedSupportCounts (B0199/Moment/Arith/UpperCount.lean), Moment.Arith.value_eq_of_ramified, Moment.Arith.fibre_encard_le, Moment.Arith.characterFibres (B0199/Moment/Arith/CharacterFibres.lean), Moment.Arith.binomial_moment, Moment.Arith.supportMoments_second (B0199/Moment/Arith/SupportMoments.lean), Moment.Arith.cocycleCountP (B0199/Moment/Arith/CocycleCount.lean), Moment.Arith.twistedCocycles_bound (B0199/Moment/Arith/TwistedCocycles.lean), Moment.Arith.selmer_vanish_inertia, Moment.Arith.exists_trivializing_field, Moment.Arith.selmer_card_le, Moment.Arith.selmerRankBound (B0199/Moment/Arith/SelmerRank.lean)

\begin{proof}
(a) Allowed primes split completely in $F(\mu_p)$, so their Euler product up to $y\ge3$ is
$\ll(\log y)^\kappa$ (\path{prod_allowed_le}), and \path{sum_prod_le} bounds
$\sum_{\Nm h\le y}\prod_{\fq\in h}w'(\fq)$ for $0\le w'\le w$ by $y(\log y)^{\kappa-1}$ times the ratio
of the Euler products of $w'$ and $w$; below $y=3$ the sum is monotone and it is empty for $y<1$. This
gives the first bound; the injection $h\mapsto h\setminus c$ gives the second; covering by $l$-subsets
of $h\cap Q$ with $\sum_u\prod_{\fq\in u}w(\{\fq\})/\Nm\fq\le\sigma_Q^l/l!$ the third; and
$\one_{\card(h\cap Q)<l}\le2^{l-\card(h\cap Q)}$ with the weight halved on $Q$ the fourth
(\path{prod_half_le}).
(b) On $I_\fq$ a character factors through the tame quotient modulo $p$, on which Frobenius acts by
the power $\Nm\fq$ and which, when $\Nm\fq\equiv1\bmod p$, is generated by $\tau_\fq$; so a ramified
value forces $\Nm\fq\equiv1\bmod p$ and $\chi(\tau_\fq)\ne0$ (\path{value_eq_of_ramified}). Two
characters of one fibre differ by one of the finitely many characters unramified outside $S$
(\path{fibre_encard_le}); summing fibres and (a) give the counts.
(c) Expand $(1+\card h)^{2h_0}$ in $\binom{\card h}j$, $j\le2h_0$, count $j$-subsets by (b) and the
second bound of (a), and use $\sum_{\Nm\fq\le H}w(\{\fq\})/\Nm\fq\le\kappa b+O(1)$
(\path{binomial_moment}, \path{supportMoments_second}).
(d) The coordinates of $z|_{\Gal(L/K)}$ are characters unramified outside $S'\cup t$, at most
$c_0p^{[K:F](\card S'+\card t)}$ by Kummer theory over $K$; they and the values on coset
representatives of $\Gal(L/K)$ in $G$ determine $z$ (\path{cocycleCountP}).
(e) Isotropy gives a stable full lattice $T=M(\Zp^n)$, and $Z^p=1$ since $\Phi_p(Z)=0$. Let
$u_1,\dots,u_r$ be cocycles whose classes are independent in $S_\chi$. In their $\Qp$-span, the maps
with values in $T$ form a full lattice: each $u_i$ is continuous on the compact group $G$, hence
bounded, and evaluation at finitely many points of $G$ separates the span. A basis of this lattice
has reductions modulo $pT$ that are independent as maps $G\to T/pT$ (saturation), so the $p^r$
combinations with coefficients in $\{0,\dots,p-1\}$ have distinct reductions; in the coordinates
given by $M$ these are locally constant maps $w\colon G\to\Fp^n$ with $w(gh)=w(g)+\bar A(g)w(h)$, where
$\bar A(g)$ is the reduction of $M^{-1}g_\chi M$. At a prime $\fq\notin S\cup h_S(\chi)$ the twist is
trivial on $I_\fq$ and the local condition is $0$, so a Selmer cocycle is a local coboundary
vanishing on $I_\fq$ (\path{selmer_vanish_inertia}), and so is $w$. Let $K\supseteq F(\mu_p)$ be finite
Galois over $F$ with $\Gal(L/K)$ acting trivially on $T/pT$ (\path{exists_trivializing_field}); on
$\Gal(L/K)$ we have $\bar A(g)=\bar Z^{\rep{\chi(g)}}$ and $(\bar Z-1)^p=0$. On $\Gal(L/K)$ the map
$w\mapsto(\bar Z-1)w$ preserves these crossed maps, and two of them with the same image differ by a
map with values in $\ker(\bar Z-1)$, on which the action is trivial: a homomorphism unramified
outside the primes above $S\cup h_S(\chi)$. By Kummer theory over $K$ each of the $p$ steps of the
filtration by the powers of $\bar Z-1$ has fibres of size at most
$(c_0p^{[K:F](\card S+\card h_S(\chi))})^n$, and
the values on coset representatives of $\Gal(L/K)$ add a factor depending only on $K$ and $n$
(\path{twistedCocycles_bound}). Hence $p^r\le AB^{\card h_S(\chi)}\le p^{(A+B)(1+\card h_S(\chi))}$ with positive integers $A,B$
independent of $\chi$ (\path{selmer_card_le}), so $r\le(A+B)(1+\card h_S(\chi))$.
\end{proof}

For $a\in\Fp$ put $e(a)=\exp(2\pi i\rep a/p)$; for a finite set $Y$ of primes of a number field $T$ put
$\fm(Y)=\prod_{\fp\in Y}\fp^{\lfloor p\ord_\fp(p)/(p-1)\rfloor+1}$. Put $Z_0=\exp(b^8)$,
$\theta=1+\exp(-b^2)$, $k(\fq)=\lfloor\log(\Nm\fq/Z_0)/\log\theta\rfloor$ (the \emph{cell} of $\fq$),
$\lambda(k)=\log\log(Z_0\theta^k)$, $\ell(\fq)=\log\log\Nm\fq$ if $\Nm\fq\le Z_0$ and
$\ell(\fq)=\lambda(k(\fq))$ otherwise ($\ell(\fq)$ is the \emph{level} of $\fq$), and $\nu(k)=\lceil2[F:\Q]Z_0\theta^{k+1}\rceil$. A prime $\fq$
\emph{splits} in $K$ if $G_\fq\subseteq\Gal(L/K)$. Fix a list $K_1,\dots,K_m$ of intermediate fields
finite Galois over $F$ containing $\mu_p(L)$, a finite list $\mathcal I$ of maps $I=(I_1,I_2)\colon\R\to\R^2$
and $\delta>0$ such that for each $I$ eventually $b^{0.35}\le I_1(b)$, $I_2(b)\le0.9b$ and
$\delta b^{0.35}\le I_2(b)-I_1(b)$.
For $C_0,w_0>0$, a character $\chi$ is \emph{regular} at $H$ if, with $s=h_S(\chi)$, $s_>=\{\fq\in
s:\Nm\fq>Z_0\}$ and $s_\le=s\setminus s_>$:
(R1) $\card s\le C_0b$ and $\card s_\le\le b^{1/10}$;
(R2) $\card\{\fq\in s:t\le\ell(\fq)\le t+w_0\}\le b^{1/5}$ for all real $t$;
(R3) distinct primes of $s_>$ have distinct cells;
(R4) $\finprod_{\fq\in s_>}Z_0\theta^{k(\fq)+1}\cdot\finprod_{\fq\in s_\le}\Nm\fq\le H$;
(R5) for all $i$ and $I\in\mathcal I$, at least $(I_2(b)-I_1(b))/(8[K_i:F])$ primes $\fq\in s_>$ split in $K_i$ and
have $I_1(b)\le\ell(\fq)<I_2(b)$.

A \emph{shape} is a pair $\sigma=(g,\bar x)$ of a finitely supported $g$ from primes to $\Fp$ and a list
$\bar x$ of triples $(k_j,\beta_j,a_j)\in\Z\times\{0,1\}^m\times\Fp$; it is \emph{valid} if the $k_j$
increase strictly, $k_j\ge0$, $a_j\ne0$, and the support $\operatorname{supp}g$ consists of allowed
primes of norm at most $Z_0$. A \emph{tuple} of a valid $\sigma$ is a list of allowed $\fq_j$, one
for each $j$, with $\Nm\fq_j>Z_0$, $k(\fq_j)=k_j$, and $\fq_j$ split in $K_i$ if and only if
$\beta_j(i)=1$. For $\tau$ as in \cref{lem:support-weights}(b) and any primes $\fq_j$, one for each $j$,
the \emph{fibre} of $(\sigma,(\fq_j))$ consists of the $\chi\ne0$ with $h_S(\chi)=\operatorname{supp}g\cup\{\fq_j\}$, $\chi(\tau_\fq)=g(\fq)$ on
$\operatorname{supp}g$ and $\chi(\tau_{\fq_j})=a_j$. A shape is \emph{regular} if it is valid and
satisfies (R1), (R2), (R4), (R5) with $\operatorname{supp}g$ for $s_\le$, the entries of $\bar x$ for
$s_>$, $\lambda(k_j)$ for $\ell$, $Z_0\theta^{k_j+1}$ for the rounded norms and $\beta_j(i)=1$ for
splitting.

\begin{lemma}[Rectangles and detection]\label{lem:rectangles}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be odd with (B1), $n\in\N$ and $c>0$. There is $K_0>0$ such that for every number field
$T$ with $[T:\Q]\le n$ containing a primitive $p$-th root of unity, algebraic closure $L$ of $T$, reals
$A,B\ge2$ and $C'\ge1$, pairwise distinct locally constant homomorphisms $\psi_1,\dots,\psi_r\colon
\Gal(L/T)\to\Fp$ with $r\le cA$, finite sets $Y_i$ of primes of $T$ containing those above $p$ with
$\Nm\fm(Y_i)\le A^{C'}$ and $\psi_i$ trivial on the inertia groups of all primes of $L$ above primes
outside $Y_i$, every finite set $s$ of primes of $T$ outside all $Y_i$ with $\Nm w\in[B,2B]$ for every $w\in s$ and
$\card s\le cB$, Frobenius elements $\varphi_w$ at primes of $L$ above $w\in s$, and complex $u_i,v_w$
of absolute value at most $1$,
\[
\Bigl|\sum_{i=1}^r\sum_{w\in s}u_iv_we(\psi_i(\varphi_w))\Bigr|\le K_0AB\Bigl(\frac{(1+\log B)^n}{\sqrt A}
+\frac{(\abs{d_T}A)^{20(n+1)(1+C')}}{B^{1/4}}\Bigr).
\]
\item Let $p$ be odd with (B1), $K$ and $U$ as in \cref{lem:support-weights}(d) with $S'=S$, and
$\varphi_\fq$ a Frobenius at $\fP_\fq$ for every $\fq$. There are $c,C_1>0$ such that eventually the sum
of $w(h)$ over the $h$ with $\Nm h\le H$ and at most $b^{1/10}$ primes of norm at most $Z_0$, for which
a locally constant $z\colon G\to U$ with $z(gg')=z(g)+g\,z(g')$ is nonzero somewhere on $\Gal(L/K)$,
vanishes on $I_\fq$ for every $\fq\notin S$ with $\fq\notin h$ or $\Nm\fq>Z_0$, and has $z(\varphi_\fq)=0$
for every $\fq\in h$ with $\Nm\fq>Z_0$ split in $K$, is at most $C_1s(H)e^{-cb}$.
\end{enumerate}
\end{lemma}
% Lean: Moment.Arith.charValue, Moment.Arith.rayModulusP, Moment.Arith.GaloisRectangleP, Moment.Arith.FrobeniusDetectionP (B0199/Moment/Arith/Conditions.lean), Moment.Arith.sum_ord_frobenius_eq_zero (B0199/Moment/Arith/PowerReciprocity.lean), Moment.Arith.rectangle_correlation_general, Moment.Arith.rayRectangle (B0199/Moment/Arith/RayRectangle.lean), Moment.Arith.galoisRectangleP (B0199/Moment/Arith/GaloisRectangle.lean), Moment.Arith.negativeReciprocals_general, Moment.Arith.jointReciprocals_general (B0199/Moment/Arith/DetectionReciprocals.lean), Moment.Arith.exists_detection_character (B0199/Moment/Arith/DetectionCharacters.lean), Moment.Arith.frobeniusDetectionP (B0199/Moment/Arith/FrobeniusDetection.lean)

\begin{proof}
(a) By the $p$-adic logarithm, units of $T_\fp$ congruent to $1$ modulo $\fm(\{\fp\})$ are $p$-th
powers. For an integral $x$ prime to $Y_i$ that is a local
$p$-th power at every prime of $Y_i$, the Kummer cup of $\psi_i$ with $\Kumm_x$ is a local coboundary
at $Y_i$ and at the infinite places, at the other primes it is evaluated by B1~(iii) and the vanishing of
the cup of two unramified classes, and the sum formula B1~(ii) gives
$\sum_\fp\ord_\fp(x)\psi_i(\varphi_\fp)=0$ (\path{sum_ord_frobenius_eq_zero}). So $\psi_i$ defines a ray
class character $\xi_i$ modulo $\fm(Y_i)$ with $\xi_i(w)=e(\psi_i(\varphi_w))$ for $w\notin Y_i$. For
$i\ne j$ the character $\psi_i-\psi_j$ is nonzero, hence nonzero on the Frobenius of some prime outside
$Y_i\cup Y_j$ (Frobenius detection in the compositum of the cyclic fields of $\psi_i,\psi_j$), so
$\xi_i\ne\xi_j$. Apply Cauchy--Schwarz in $w$ with a smooth weight $W(\Nm I/B)$ on integral ideals $I$, where $W$ is
supported in $(0,3]$ and at least $1$ on $[1,2]$. By the ideal count the diagonal is $O(AB^2(1+\log B)^{2n})$. For $i\ne j$ the character
$\xi_i\bar\xi_j$ is nonprincipal of modulus norm at most $A^{2C'}$, and
\path{B0198.Arithmetic.smoothRaySum} bounds its weighted sum by
$C_{n,W}(2\abs{d_T}\Nm\fm)^{10(n+1)}\sqrt B$ (\path{rectangle_correlation_general}); the $r^2\le c^2A^2$
pairs contribute $O(A^2B^{3/2}(2\abs{d_T}A^{2C'})^{10(n+1)})$. Square roots give the bound
(\path{rayRectangle}, \path{galoisRectangleP}).

(b) Let $t$ be the set of primes of $h$ of norm at most $Z_0$. A nonzero
coordinate $\vartheta$ of $z|_{\Gal(L/K)}$ is a character of $\Gal(L/K)$ unramified outside the primes
above $S\cup t$, so there are at most $D^{1+\card t}$ of them by Kummer theory over $K$, with $D$
independent of $t$, and by the reciprocity of (a) $\vartheta$ defines a nonprincipal ray class character
of $K$ whose modulus has logarithmic norm $O(1+b^9)$ (\path{exists_detection_character}). The lower bound
for the reciprocal mass of the primes at which such a character is nontrivial
(\path{negativeReciprocals_general}), after removing the primes of norm at most $Z_0$ and those of
relative degree greater than one and projecting to $F$ at $Y=\exp(\exp(b/2))$, gives reciprocal mass at
least $b/(8[K:F])$ of allowed primes $\fq$ with $Z_0<\Nm\fq\le Y$, split completely in $K$, at which
$\vartheta$ is nonzero on a Frobenius (\path{jointReciprocals_general}); they are not in $h$, since
$z(\varphi_\fq)=0$ and $z(g\varphi g^{-1})=g\,z(\varphi)$ on $\Gal(L/K)$ would make $\vartheta$ vanish on
every Frobenius above $\fq$. The fourth bound of \cref{lem:support-weights}(a) with $l=1$, applied to
$h\setminus t$ at height $H/\Nm t$, saves $\exp(-(p-1)b/(32[K:F]))$, and summing over the $\vartheta$
and over $t$ with the weight $w(t)/\Nm t$ costs at most
$D\prod_{\fq\text{ allowed},\,\Nm\fq\le Z_0}(1+(p-1)D/\Nm\fq)\ll b^{8\kappa D}$, which this saving
absorbs (\path{frobeniusDetectionP}).
\end{proof}

In this paper the argument selects the parity of the levels from one fixed residue form
(\cref{lem:residue-sign}). Kistner's Lean project uses two consecutive orders with opposite transposition
signs \cite[\texttt{Project/MRChecks/Bipair.lean}, lines~61--75]{KistnerLean}, inertia commutators
\cite[\texttt{Project/MRChecks/Inertia.lean}, lines~99--130]{KistnerLean} and varying cochains on cells
\cite[\texttt{Project/MRField/FibreMovement.lean}, lines~33--53]{KistnerLean}, at commit \texttt{ff0c8ba}.

\section{From a generating class to a full column}\label{sec:columns}

% From a generating class to a full column

\subsection{Lattices, columns and sections}\label{sec:columns-sections}

We fix the data $p,F,L,n,\rho,Z,S,C,\beta$ of \cref{thm:generating} with all its hypotheses other than (B0),
$V=\Qp^n$; a primitive $p$-th root of unity $\zeta\in L$, a normalised tame generator $\tau_\fq$ at
each prime $\fq\notin S$ (\cref{sec:support}) and for each prime $\fq$ a Frobenius $\varphi_\fq\in G_\fq$ at $\fP_\fq$. Put $\lambda=Z-1$; as $(X-1)\Phi_p=X^p-1$ and
$\Phi_p(1)=p$, $Z^p=1$ and $\lambda$ is invertible.

For a stable full lattice $T$ (\cref{def:isotropic}) put $M_k=T/\lambda^kT$ and $M=M_1$; each
$g_\chi$ acts on $M_k$, and on $M$ as $\rho(g)$. The \emph{residual field} $K(T)$ is the subfield of $L$ fixed by every
$g\in G$ acting trivially on $M$ and fixing $\zeta$. A \emph{low column} on $T$ is a locally constant
$\nu\colon G\to M$ with $\nu(gh)=\nu(g)+\rho(g)\nu(h)$ and $\nu(gh)=\nu(g)$ for $h\in\Gal(L/K(T))$.
A \emph{level-$k$ representative} for $(T,\chi)$ is a locally constant $\theta\colon G\to M_k$ with
$\theta(gh)=\theta(g)+g_\chi\theta(h)$ such that on each $G_v$ it is the reduction modulo
$\lambda^kT$ of a $T$-valued $u\in\Zone(G_v,\rho_{v,\chi|G_v})$ whose class lies in
$C_v(\chi|_{G_v})$ if $v$ is old for $S$ and is $0$ otherwise. A \emph{low datum} is a pair
$d=(T,\nu)$ of a lattice of the list of \cref{lem:sections}(a) and a low column on it that is the
reduction modulo $\lambda$ of a level-$2$ representative for $(T,\chi)$ for some $\chi$; we fix one
such pair $(\chi_d,\tau_d)$. The group $G$ acts on $\Mt=M\oplus\Fp$ by
$g(s,a)=(\rho(g)s-\rep a\,\nu(g),a)$, on $M^\vee(1)=\Hom(M,\Fp)$ and $\Mt^\vee(1)=\Hom(\Mt,\Fp)$ by
$(gl)(m)=\cycb(g)\,l(g^{-1}m)$, and trivially on $\Fp$.

With $S'$ as in \cref{lem:sections}(b), $x\in L^\times$ is an \emph{$S'$-unit} if $sx$ and $sx^{-1}$
are integral for a nonzero $s\in\cO_F$ with all prime factors in $S'$. Let $K_1(d)$ be the subfield of $L$ fixed by the
$g\in\Gal(L/K(T))$ acting trivially on $M_2$ with $\chi_d(g)=0$, $\tau_d(g)=0$ and $g(y)=y$ whenever
$y^p\in K(T)$ is an $S'$-unit, and $K'_m(d)$ by the $g\in\Gal(L/K_1(d))$ acting trivially on
$M_{m+3}$ with $z(g)=0$ for every locally constant cocycle $z\colon G\to\Mt$ vanishing on $I_\fq$ for
all $\fq\notin S'$. For $U$ one of
$M$, $M^\vee(1)$, $\Mt$, $\Mt^\vee(1)$, $\Fp$, a \emph{section family} at $d$ consists of additive
maps $R^U_\fq$ from $U$ to the maps $G\to U$ such that for $\fq\notin S'$ with $\Nm\fq\equiv1\pmod
p$ and $t\in U$ with $\varphi_\fq t=t$, $R=R^U_\fq(t)$ is a locally constant cocycle with
$R(\tau_\fq)=t$, vanishing on $I_{\mathfrak r}$ for primes $\mathfrak r\notin S'$ other than $\fq$
and, if $\fq$ splits in $K_1(d)$, of the form $g\mapsto gx-x$ on $G_v$ for each place $v$ old for
$S'$.

\begin{lemma}\label{lem:sections}
\begin{enumerate}[label=(\alph*)]
\item There is a finite set of stable full lattices such that every stable full lattice equals
$e(T_0)$ for a listed $T_0$ and a $\Qp$-linear automorphism $e$ of $V$ commuting with $Z$ and every
$\rho(g)$; for every stable full lattice $T$ the low columns on $T$ form a finite set.
\item There is a finite set $S'$ of primes containing $S$, the primes above $p$ and every $\fq$ with
$\chi_d(I_\fq)\ne0$ for a low datum $d$, such that for every field $K$ with $F\subseteq K\subseteq
K(T)$, $T$ listed, and every nonzero ideal $I$ of $\cO_K$ there is a nonzero ideal $J$ of $\cO_K$
with $IJ$ principal and every prime of $\cO_K$ containing $J$ above a prime of $S'$.
\item For every stable full lattice $T$, low datum $d$ and $m\in\N$, the fields $K(T)$, $K_1(d)$ and
$K'_m(d)$ are finite Galois over $F$, $\Gal(L/K(T))$ and $\Gal(L/K_1(d))$ are the groups of the $g$
described in their definitions, $K'_m(d)$ contains every $x\in L$ with $x^p=1$, and
$I_\fq\subseteq\Gal(L/K_1(d))$ for every prime $\fq\notin S'$.
\item For every low datum $d$ there are section families $R^M$, $R^{M^\vee(1)}$, $R^{\Mt}$,
$R^{\Mt^\vee(1)}$, $R^{\Fp}$ at $d$ such that, with $\iota(s)=(s,0)$, for all $\fq$, $g$, $s\in M$,
$m\in\Mt$, $l\in\Mt^\vee(1)$:
\[
R^{\Mt}_\fq(\iota s)(g)=\iota\bigl(R^M_\fq(s)(g)\bigr),\quad
R^{\Mt}_\fq(m)(g)_2=R^{\Fp}_\fq(m_2)(g),\quad
R^{\Mt^\vee(1)}_\fq(l)(g)(\iota s)=R^{M^\vee(1)}_\fq(l\circ\iota)(g)(s).
\]
\end{enumerate}
\end{lemma}
% Lean: Moment.Main.LowLatticesSpec (B0199/Moment/Conditions.lean), Moment.lowLattices, Moment.residualField, Moment.IsLowColumn, Moment.lowColumns, Moment.representatives, Moment.HasReferencePair, Moment.extendedAction, Moment.dualAction, Moment.extendedDualAction, Moment.K1, Moment.Kprime, Moment.IsEnlargedSet, Moment.enlargedSet (B0199/Moment/Defs.lean), Moment.lowLattices_spec (B0199/Moment/Main/Twists.lean), Moment.lowColumns_spec, Moment.lowColumn_finite (B0199/Moment/Main/LowColumns.lean), Moment.Arith.exists_isEnlargedSet, Moment.Arith.enlargedSetSpec (B0199/Moment/Arith/EnlargedSet.lean), Moment.residualField_spec (B0199/Moment/Main/ResidualFields.lean), Moment.K1_spec, Moment.Kprime_spec (B0199/Moment/Main/LevelFields.lean), Moment.IsSectionFamilyP, Moment.IsSectionData (B0199/Moment/DetectionDefs.lean), Moment.Local.SectionFamiliesP (B0199/Moment/Local/PhaseConditions.lean), Moment.Local.exists_unit_matching (B0199/Moment/Local/UnitLagrangian.lean), Moment.Local.splitGenerator, Moment.Local.sectionFamiliesConditional (B0199/Moment/Local/SplitGenerators.lean), Moment.Local.sectionTuple_spec, Moment.Local.sectionFamilies_of_split (B0199/Moment/Local/SectionAssembly.lean), Moment.Assembly.sectionFamiliesP (B0199/Moment/Assembly.lean), Moment.inertia_le_K1 (B0199/Moment/Main/ReferenceInertia.lean), RamifiedCharacters.stable_lattice_finiteness (B0198/RamifiedCharacters/Algebra/StableLatticeFiniteness.lean)

\begin{proof}
(a) As $Z^p=1$, $(g,a)\mapsto Z^{\rep a}\rho(g)$ is a semisimple representation of $G\times\Zm p$ with
the same stable subspaces and the same stable lattices, and
\path{B0198.RamifiedCharacters.stable_lattice_finiteness}, applied to it, gives the list. As $M$ is finite, the subgroup fixing $K(T)$ is open and normal, and
low columns factor through the finite quotient.

(b) Let $S'$ consist of $S$, the primes above $p$, the ramified primes of the $\chi_d$ and the primes
below ideals representing the inverse ideal classes of the finitely many subfields of the listed $K(T)$.

(c) The defining subgroups are open, as $M_{m+3}$ is finite, $\chi_d$, $\tau_d$ are locally
constant, the $S'$-units modulo $p$-th powers are finitely generated and the $z$ are finitely many by
\cref{lem:support-weights}(d) with $K=K_1(d)$, $t=\emptyset$; and $\zeta\in K(T)\subseteq K'_m(d)$. They
are normal by $z(ghg^{-1})=g\,z(h)$ on the kernel of the finite action and as the $S'$-unit roots are
stable under conjugation. Outside $S'$ the character $\chi_d$ and the representation are unramified, $\tau_d$
vanishes on inertia by its local coboundary condition, and the extensions generated by $p$-th roots of
$S'$-units are unramified; so $I_\fq\subseteq\Gal(L/K_1(d))$ for $\fq\notin S'$
(\path{inertia_le_K1}).

(d) Fix $d$, a prime $\fq\notin S'$ with $\Nm\fq\equiv1\pmod p$, and let $D\subseteq K(T)$ be the
subfield fixed by $\varphi_\fq$. Then $\zeta\in D$, the prime $\fq_D$ of $D$ below $\fP_\fq$ has residue
degree one over $\fq$, and $\Gal(L/D)$ fixes every $t\in U$ with $\varphi_\fq t=t$. As $\zeta\in D$ and
$p$ is odd, the infinite decomposition groups of $D$ are trivial. By (b) some $x_0\in D^\times$ has valuation $1$ at $\fq_D$ and $0$ at the other
primes of $D$ not above $S'$. Let $S'_D$ be the primes of $D$ above $S'$.

Suppose that $\fq$ splits in $K_1(d)$. The $p$-th roots of $S'$-units of $D$ lie in $K_1(d)$, so their
Kummer cocycles vanish on $G_\fq$. We replace $x_0$ by $x_0/u_0$ for an $S'$-unit $u_0$ with the same
Kummer cocycle as $x_0$ on the decomposition groups of all $w\in S'_D$ (\path{exists_unit_matching}).
In the direct sum over $w\in S'_D$ of the local characters $G_w\to\Zm p$, paired by the sum of the
pairings of B1~(iv), the localised Kummer classes of $S'$-units form a subspace that is isotropic by
B1~(i)--(iii) and has dimension $\card S'_D+r_2(D)$ by Dirichlet's unit theorem (localisation is
injective, by reciprocity against the generators given by (b)); the sum has dimension
$2\card S'_D+[D:\Q]$ by B1~(iv), so the subspace equals its annihilator. The class of $x_0$ annihilates
it: the cup with the Kummer cocycle of an $S'$-unit $u$ has zero invariant outside $S'_D$, also at
$\fq_D$ by B1~(iii) as the cocycle of $u$ vanishes on $G_\fq$, and invariants of sum zero. This gives
$u_0$.

Let $\psi_0$ be the Kummer cocycle of a $p$-th root of $x_0$ on $\Gal(L/D)$, a homomorphism to $\Zm p$
as $\zeta\in D$, and $c$ the unit with $c\psi_0(\tau_\fq)=1$. Put $R^U_\fq(t)$ equal to the transfer to
$G$ of the cocycle $g\mapsto\rep{c\psi_0(g)}\,t$ of $\Gal(L/D)$, computed with one transversal and the
same $x_0$ for all five modules. It is a locally constant cocycle, unramified outside $S'\cup\{\fq\}$
as $\psi_0$ is. As $\fq_D$ has residue degree one, only the summand of the selected coset
contributes at $\tau_\fq$, and it gives $R^U_\fq(t)(\tau_\fq)=t$. When $\fq$ splits in $K_1(d)$, $\psi_0$ vanishes on the
decomposition groups above $S'$ and the infinite ones are trivial, and the transfer of a local
coboundary is a local coboundary. The transfer formula is linear in $t$ even before imposing
$\varphi_\fq t=t$, which gives the three identities
(\path{sectionFamilies_of_split}, \path{sectionFamiliesP}).
\end{proof}

\subsection{Low good supports and full columns}\label{sec:columns-full}

With $b$ and $Z_0$ as in \cref{sec:support}, the \emph{small} and \emph{large} primes of a
set $h$ of primes are those of norm at most $Z_0$ and greater than $Z_0$. For $K$ an intermediate field
and $U=M$ or $M^\vee(1)$, a \emph{detection event} for $(K,U)$ at $(H,h)$ is a locally constant
cocycle $z\colon G\to U$, nonzero somewhere on $\Gal(L/K)$, vanishing on $I_\fq$ for every
$\fq\notin S'$ that is not a small prime of $h$, with $z(\varphi_\fq)=0$ for every large prime $\fq$
of $h$ splitting in $K$. A set $h$ is \emph{low good} at $H$ if (i) $h=h_{S'}(\chi)$ for a $\chi$
regular at $H$ in the sense of \cref{sec:support} for $S'$, the fields $K_1(d)$ of all low data,
the intervals $[0.15b,0.25b)$, $[0.6b,0.7b)$ and a fixed pair of constants supplied by
\cref{lem:regular-grid}(a); (ii) there is no detection event at $(H,h)$ for $(K(T),M)$ with $T$ listed nor for $(K_1(d),M^\vee(1))$ with $d$ a low datum;
(iii) for every low datum $d$ and all $l_t\in M^\vee(1)$, one for each small prime $t$ of $h$, with
$l_t\circ\rho(\varphi_t)=l_t$, if $\finsum_tl_t(R^M_i(s)(\varphi_t))=0$ for every large prime $i$ of
$h$ splitting in $K_1(d)$ and every $s\in M$, then every $l_t=0$; here $R^M$ is a family fixed with
\cref{lem:sections}(d). A character $\chi$ is low good if $h_{S'}(\chi)$ is.

The \emph{large primes} of $\chi$ are the large primes of $h_{S'}(\chi)$. For a low datum $d=(T,\nu)$, a
level-$k$ representative $\theta$ for $(T,\chi)$ and a prime $\fq$, the \emph{label}
$s_\fq(\theta)\in M$ is a fixed choice among the classes of the $y\in T$ with
$\theta(\tau_\fq)=(Z^{\rep{\chi(\tau_\fq)}}-1)y+\lambda^kT$ (a fixed element of $M$ if there is
none). Then $\theta$ is \emph{full} at $H$ if the
$g(s_\fq(\theta),1)$, with $g\in G$ and $\fq$ a large prime of $\chi$, generate $\Mt$. Let
$A_T(\chi)$ be the number of level-$1$ representatives for $(T,\chi)$ and $F_d(\chi,H)$ the number of
level-$2$ ones reducing to $\nu$ modulo $\lambda$ and full at $H$.

\begin{proposition}\label{prop:full-columns}
\begin{enumerate}[label=(\alph*)]
\item For every real $H$ with $\log\log H>0$ and every character $\chi$ low good at $H$ with
$\Gen(\chi)$ there are a low datum $d=(T,\nu)$ and a level-$2$ representative $\theta$ for $(T,\chi)$,
full at $H$ and reducing to $\nu$ modulo $\lambda$, that for every $j\ge2$ is the reduction modulo
$\lambda^2$ of a level-$j$ representative for $(T,\chi)$.
\item For every stable full lattice $T$ and every character $\chi$, $p^{r_\chi}\le
A_T(\chi)^{p-1}$ and $p^{r_\chi/(p-1)}\le A_T(\chi)$.
\item For every low datum $d=(T,\nu)$, real $H$ and character $\chi$ with $F_d(\chi,H)>0$,
$A_T(\chi)\le p^{\card M\cdot\card M\cdot p}\,F_d(\chi,H)$.
\end{enumerate}
\end{proposition}
% Lean: Moment.exists_liftableGenerating, Moment.coboundary_at_new, Moment.selmer_transport (B0199/Moment/Main/LiftableColumns.lean), Moment.largePrimes, Moment.inertiaLabel, Moment.IsFull, Moment.fullCount, Moment.allowedCount, Moment.HasLift (B0199/Moment/Defs.lean), Moment.DetectionEvent, Moment.DetGood, Moment.SmallRank, Moment.lowSupports, Moment.LowGood, Moment.liftableGenerating (B0199/Moment/DetectionDefs.lean), Moment.differenceSpan, Moment.differenceSpan_top, Moment.differenceSpan_stable (B0199/Moment/Main/GeneratingLattice.lean), Moment.inertiaLabel_of_coboundary, Moment.lowDatum_nonempty, Moment.exists_largePrime (B0199/Moment/Main/GeneratingColumns.lean), Moment.reduceCocycle_mem (B0199/Moment/Main/ColumnReductions.lean), Moment.pow_selmerRank_le, Moment.rpow_selmerRank_le, Moment.selmer_map (B0199/Moment/Main/SelmerReductions.lean), Moment.lam_reduction_bound (B0199/Moment/Main/ReductionBound.lean), Moment.representatives_finite (B0199/Moment/Main/RepresentativeFiniteness.lean), Moment.allowedCount_le_fullCount (B0199/Moment/Main/RankCounts.lean)

\begin{proof}
(a) Let $u$ be a Selmer cocycle witnessing $\Gen(\chi)$. By \cref{lem:support-weights} for $S'$,
$h_{S'}(\chi)$ is finite and $\chi(\tau_\fq)\ne0$ on it. The set $I$ of large primes of $\chi$ is
nonempty, since the zero column on a listed lattice (the list is nonempty as $\beta$ is isotropic),
with the zero cocycle of the trivial character, is a low datum $d_0$, and regularity for $K_1(d_0)$ on $[0.15b,0.25b)$ gives at least
$0.1b/(8[K_1(d_0):F])>0$ of them. For $i\in I$ we have $i\notin S$, so $u(g)=g_\chi w_i-w_i$ on
$G_i$. Fix $b_0\in I$ and let $\Lambda$ be the $\Zp$-span of the $Z^k(g_\chi w_i-u(g)-w_j)$ with
$k\in\N$, $g\in G$, $i,j\in I$. By the cocycle law $\Lambda$ is stable under $Z$, $h_\chi$ and
$\rho(h)=Z^{p-\rep{\chi(h)}}h_\chi$; it is spanned by a compact set, hence lies in a lattice. It spans
$V$, so is a stable full lattice: otherwise the projection $e$ onto a stable complement is a nonzero idempotent
commuting with $Z$ and $\rho$ with $e(u(g))=g_\chi e(w_{b_0})-e(w_{b_0})$, because
$u(g)-(g_\chi w_{b_0}-w_{b_0})\in\Lambda$; this contradicts $\Gen(\chi)$. So $\Lambda=e_1(T)$ as in
\cref{lem:sections}(a). With $e=e_1^{-1}$, the maps $u'(g)=e(u(g)-g_\chi w_{b_0}+w_{b_0})$ and
$w'_i=e(w_i-w_{b_0})$ are $T$-valued, $u'$ is a cocycle with class in $S_\chi$ ($C$ is stable and
$u'-e\circ u$ is a coboundary), $u'(g)=g_\chi w'_i-w'_i$ on $G_i$, and the
$Z^k(g_\chi w'_i-u'(g)-w'_j)$ span $T$.

The reductions $\theta_k$ of $u'$ modulo $\lambda^kT$ are level-$k$ representatives; put
$\nu=\theta_1$. For $\fq\notin S'$ not a small support prime, $u'(I_\fq)\subseteq\lambda T$: if
$\fq\in I$ since $\rho(I_\fq)=1$ and $u'(g)=(Z^{\rep{\chi(g)}}-1)w'_\fq$, otherwise since $u'$ is a
coboundary on $G_\fq$ and $\rho_\chi(I_\fq)=1$. For $\fq\in I$ splitting in $K(T)$,
$u'(\varphi_\fq)=\varphi_{\fq,\chi}w'_\fq-w'_\fq\in\lambda T$, as $\varphi_\fq$ acts trivially on $M$.
So condition (ii) forces $\nu=0$ on $\Gal(L/K(T))$: $\nu$ is a low column, $d=(T,\nu)$ is a low datum,
$(\chi,\theta_2)$ witnessing the condition, and $\theta_2$ lifts to every $\theta_j$. For $i\in I$,
$\theta_2(\tau_i)=(Z^a-1)w'_i+\lambda^2T$ with $a=\rep{\chi(\tau_i)}\in(0,p)$, and $Z^a-1$ is $\lambda$
times a unit of $\Zp[Z]$, so $s_i(\theta_2)$ is the class $s_i$ of $w'_i$. The spanning elements of $T$
reduce to $\rho(g)s_i-\nu(g)-s_j$, and $(\rho(g)s_i-\nu(g)-s_j,0)=g(s_i,1)-(s_j,1)$; together with
$(s_{b_0},1)=(0,1)$ these generate $\Mt$, so $\theta_2$ is full.

(b) All sets of level-$k$ representatives are finite by induction on $k$: two lifts differ by a cocycle into
$\lambda^kT/\lambda^{k+1}T\simeq M$ counted by \cref{lem:support-weights}(d) with $K=K(T)$,
$t=h_S(\chi)$ (\path{representatives_finite}). The set $R$ of level-$1$ representatives contains $0$, so we may assume
$r=r_\chi>0$; let $u_1,\dots,u_r$ be Selmer cocycles scaled into $T$ with independent classes, and
$\Lambda_m\subseteq\Zp^r$ the subgroup of $z$ with $\sum_iz_iu_i=\lambda^mw$ plus a coboundary, $w$ a
$T$-valued Selmer cocycle. As $\lambda^{\pm1}$ preserves Selmer cocycles and two $T$-valued Selmer
cocycles with equal reduction in $R$ differ by $\lambda$ times one, $\Lambda_0=\Zp^r$ and
$[\Lambda_m:\Lambda_{m+1}]\le\card R$. If $p^r>\card R^{p-1}$, then $\lambda^{p-1}=pQ(\lambda)$ with
$Q\in\Zp[X]$ shows that no $\Lambda_m$ lies in $p\Zp^r$, since otherwise $p^{rk}\le\card R^{m+(p-1)k}$ for
all $k$; by compactness some $z\notin p\Zp^r$ lies in every $\Lambda_m$, and $\sum_iz_iu_i$, a limit of
coboundaries in the closed finite-dimensional space of coboundaries, is a coboundary, a contradiction.
Hence $p^r\le\card R^{p-1}$; take $(p-1)$-th roots.

(c) Fix $\theta$ counted by $F_d(\chi,H)$. Since $\card\Mt\le2^{\card M\cdot p}$ and each orbit that
enlarges the subgroup generated by the previous ones at least doubles it, the orbits of the
$(s_\fq(\theta),1)$ for $\fq$ in a set $W$ of at most $\card M\cdot p$ large primes generate $\Mt$. For
$\psi\in R$ vanishing at the $\tau_\fq$, $\fq\in W$, the injective assignment $\psi\mapsto\theta+\lambda\psi$
gives maps counted by $F_d(\chi,H)$, as the values at $\tau_\fq$, hence the labels, at $\fq\in W$ are
unchanged. So the kernel of $\psi\mapsto(\psi(\tau_\fq))_{\fq\in W}$ on $R$ has at most $F_d(\chi,H)$
elements, and $A_T(\chi)\le\card M^{\card W}F_d(\chi,H)\le p^{\card M\cdot\card M\cdot p}F_d(\chi,H)$.
\end{proof}

\section{The first moment and the supply of labels}\label{sec:first}

% The first moment and the supply of labels

Throughout this section the data of \cref{thm:generating} and the objects of \cref{sec:columns} are
fixed; a \emph{datum} is a low datum $d=(T,\nu)$, with reference pair $(\chi_*,\tau_*)=(\chi_d,\tau_d)$,
and, for the level-two representative $\tau$ under consideration, $s_\fq=s_\fq(\tau)$. We write $F_d(\chi)$ for $F_d(\chi,H)$ and $b=b(H)$, call a prime $\fq$ \emph{large} if $\Nm\fq>e^{b^8}$ and
\emph{small} otherwise, put $\sigma_\fq=\rho(\varphi_\fq)$ on $M$ and $k_\fq=\card{\ker(\sigma_\fq-1)}$, and
write $\vartheta_H=\ell$ for the level of \cref{sec:support}.

\begin{lemma}[Regularity and grid decomposition]\label{lem:regular-grid}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For the lists and $\delta$ fixed in \cref{sec:support} there are $C_0,w_0>0$ such that for every
$D\in\N$ there is $C$ with $\card\{\chi\in\cX_S(H):\chi\text{ not regular}\}\,b^D\le Cs(H)$ eventually.
\item For the lists and $\delta$ fixed in \cref{sec:support}, all $C_0,w_0>0$ and $\zeta,\tau$ as in
\cref{lem:support-weights}(b) there are $C$ and $E\in\N$ such that eventually: a character in the fibre
of a tuple of $\sigma$ is regular if and only if $\sigma$ is, and then $\Nm h_S(\chi)\le H$; regular
shapes are finite in number, with finitely many tuples and finite fibres;
$\finsum_{\chi\in\cX_S(H)\text{ regular}}\Phi(\chi)=\finsum_\sigma\finsum_{x}\finsum_{\chi}\Phi(\chi)$ for
every $\Phi$ from characters to $\C$, over regular $\sigma$, their tuples $x$ and the fibre of
$(\sigma,x)$; every fibre has at most $E$ elements; at most $\nu(k)$ primes $\fq\notin S$ with
$\Nm\fq>Z_0$ have cell $k$, for every $k\in\Z$; and, with $\Pi(\sigma)=\prod_j\nu(k_j)$ and sums over
regular shapes,
\[
\finsum_\sigma\Pi(\sigma)\le He^{Cb^3},\qquad
\finsum_{\sigma=(g,\bar x)}2^{\card\bar x}\Pi(\sigma)\le\frac{H}{\Nm\operatorname{supp}g}e^{Cb^3}\ \text{for each }g,
\qquad\finsum_g\frac1{\Nm\operatorname{supp}g}\le Cb^{8\kappa},
\]
the last sum over the $g$ occurring in regular shapes.
\end{enumerate}
\end{lemma}
% Lean: Moment.Arith.RegularP, Moment.Arith.SupportMomentsP, Moment.Arith.GridDecompositionP (B0199/Moment/Arith/Conditions.lean), Moment.Arith.weight_boundary (B0199/Moment/Arith/BoundaryWeights.lean), Moment.Arith.weight_split (B0199/Moment/Arith/SplitWeights.lean), Moment.Arith.supportMoments (B0199/Moment/Arith/RegularSupports.lean), Moment.Arith.gridDecomposition (B0199/Moment/Arith/GridDecomposition.lean)

\begin{proof}
(a) Take $C_0=12p$ and $w_0=1$ (\path{supportMoments}). The third bound of
\cref{lem:support-weights}(a) controls (R1), and (R2) as follows: cover all level intervals of length
$1$ by $O(b)$ intervals of length $2$, each of bounded reciprocal mass, and apply the third bound with
$l=\lfloor b^{1/5}\rfloor+1$ on each. The fourth bound controls (R5), the split reciprocal sum of a window
being at least $(I_2(b)-I_1(b))/[K_i:F]-O(\log b)$ (\path{weight_split}). For (R3), the harmonic mass of pairs of
distinct primes in one cell is $O(b(e^{-b^2}+Z_0^{-1/[F:\Q]}))$ by the short-interval bound. Given (R1), (R4) fails only if
$\Nm h\in(H\theta^{-C_0b},H]$; deleting one large factor leaves an interval $(Y'\theta^{-C_0b},Y']$ with
$Y'\ge Z_0$ containing $O(Y'be^{-b^2}+Y'^{1-1/[F:\Q]})$ primes. Summing this
against $w(h')/\Nm h'$ gives a factor $O((\log H)^\kappa)$, hence $O(\log H)$ after normalisation by
$s(H)/H$ (\path{weight_boundary}). Each failure has weight $O_D(s(H)b^{-D})$, converted to counts by
\cref{lem:support-weights}(b).

(b) By (R3) a regular character determines its shape, and as $\ell(\fq)=\lambda(k(\fq))$ for large $\fq$
regularity is a condition on the shape; (R4) gives $\Nm h_S(\chi)\le H$. Fibres are bounded
by \cref{lem:support-weights}(b), cells by the count of prime ideals in an interval. By (R4)
$\Pi(\sigma)\le(3[F:\Q])^{\card\bar x}H/\Nm\operatorname{supp}g$, and there are $e^{O(b^3)}$ lists of
at most $C_0b$ cells among $O(e^{b+b^2})$ with bits and values. Finally $\sum_g1/\Nm\operatorname{supp}g
\le\prod_{\fq\text{ allowed},\,\Nm\fq\le Z_0}(1+(p-1)/\Nm\fq)\ll(\log Z_0)^\kappa=b^{8\kappa}$
(\path{gridDecomposition}).
\end{proof}

For $m\ge3$ the \emph{windows of $m$} are the $m-2$ intervals
$[b^{0.35}+i\delta_m,\,b^{0.35}+(i+1)\delta_m)$, $0\le i<m-2$, with $\delta_m=(b^{0.45}-b^{0.35})/(m-2)$, and the two
intervals $[b^{0.72},b^{0.76})$ and $[b^{0.84},b^{0.9})$; a prime lies in a window when its level does. A
character $\chi$ satisfies $\mathrm{Req}_m$ if for every datum $d$, every level-two representative $\tau$ of
$\chi$ reducing to $\nu$ and full, every window $I$ of $m$ and every $w\in M$ there is a large
$\fq\in h_{S'}(\chi)$ in $I$, split in $K'_m(d)$, with $s_\fq(\tau)=w$. It is \emph{good at $m$},
$\chi\in\Good_m(H)$, if it is low good, regular in the sense of \cref{sec:support} for the fields
$K'_m(d)$ and the windows of $m$ (with a pair $C_0,w_0$ of \cref{lem:regular-grid}(a), fixed once), and satisfies
$\mathrm{Req}_m$.

For a group $\Gamma$, elements $\varphi,\tau\in\Gamma$, $Q\in\N$ and a map $C$ from $\Gamma\times\Gamma$
to an abelian group, the \emph{relation error} is
\[
\mathrm{err}_{\varphi,\tau,Q}(C)=C(\varphi,\tau)-C(\tau^Q,\varphi)-\sum_{0\le a<Q}C(\tau^a,\tau)+C(1,\tau).
\]
For a topological group $\Gamma$, a locally constant $C\colon\Gamma\times\Gamma\to\Fp$ is a \emph{central
cocycle} if $C(g,h)+C(gh,k)=C(h,k)+C(g,hk)$ for all $g,h,k$, and a \emph{central coboundary} if
$C(g,h)=f(g)+f(h)-f(gh)$ for a locally constant $f\colon\Gamma\to\Fp$. For a prime $\fq$
of a number field $K$ not above $p$, let $N_\fq$ be the subgroup generated by the
$g\in I_\fq$ that fix every $y\in L$ with $y^{p^k}=x$ for some $k\in\N$ and some $x\in K^\times$ with
$\ord_\fq x=1$, and let $\Gamma_\fq$ be the quotient of $G_\fq$ by $N_\fq\cap G_\fq$. A map $\omega$ on
$G_\fq\times G_\fq$ is \emph{tame-inflated} if $\omega(gk,hk')=\omega(g,h)$ for all $g,h\in G_\fq$ and
$k,k'\in N_\fq\cap G_\fq$.

\begin{lemma}[Tame relation errors]\label{lem:tame-invariant}
Let $p$ be an odd prime.
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be a compact, Hausdorff, totally disconnected topological group, $\varphi,\tau\in\Gamma$
and $Q\in\N$ with $Q\equiv1\pmod p$ and $\varphi\tau=\tau^Q\varphi$, such that the products $\tau^a\varphi^b$
with $a,b\in\N$ are dense in $\Gamma$ and for every open subgroup $U$ there are $m,k>0$ with
$\tau^m,\varphi^k\in U$ and locally constant $i,j\colon\Gamma\to\N$ with $i(\tau^a\varphi^b)=a\bmod pm$ and
$j(\tau^a\varphi^b)=b\bmod pk$ for all $a,b\in\N$. Then $\mathrm{err}=\mathrm{err}_{\varphi,\tau,Q}$ is
additive on maps $\Gamma\times\Gamma\to\Fp$ and vanishes on every map
$(g,h)\mapsto f(g)+f(h)-f(gh)$; there are locally constant $u,v\colon\Gamma\to\Fp$ with
$u(\tau^a\varphi^b)=b$ and $v(\tau^a\varphi^b)=a$ for all $a,b\in\N$ such that $(g,h)\mapsto u(g)v(h)$ is
a central cocycle with relation error $1$ and $C-\mathrm{err}(C)\,(u\cup v)$ is a central coboundary for
every central cocycle $C$; and a central cocycle is a central coboundary if and only if its relation
error is $0$.
\item Let $\Gamma$ be a group, $\varphi,\tau\in\Gamma$ and $Q\in\N$ with $Q\equiv1\pmod p$ and
$\varphi\tau=\tau^Q\varphi$, let $X,Y$ be $\Fp$-vector spaces with actions $\rho_X,\rho_Y$ of $\Gamma$ by
linear maps, trivial at $\tau$, and $P\colon X\times Y\to\Fp$ bilinear. For all $x\colon\Gamma\to X$ and
$y\colon\Gamma\to Y$ with $x(gh)=x(g)+\rho_X(g)x(h)$ and $y(gh)=y(g)+\rho_Y(g)y(h)$,
\[
\mathrm{err}_{\varphi,\tau,Q}\bigl((g,h)\mapsto P(x(g),\rho_Y(g)y(h))\bigr)=P(x(\varphi),y(\tau))-P(x(\tau),y(\varphi)).
\]
\item Let $K$ be a number field with algebraic closure $L$, $\fq$ a prime of $K$ not above $p$,
$\zeta\in L$ a primitive $p$-th root of unity, $\tau\in G_\fq$ a normalised tame generator at $\fq$ and
$\varphi\in G_\fq$ a Frobenius at $\fP_\fq$. Then $N_\fq\cap G_\fq$ is a closed normal subgroup of $G_\fq$, and
$\Gamma_\fq$ with the quotient topology is compact, Hausdorff and totally disconnected. In $\Gamma_\fq$
the images of $\varphi$ and of every $\tau'\in G_\fq\cap I_\fq$ satisfy
$\varphi\tau'=\tau'^{\Nm\fq}\varphi$. The images of $\varphi,\tau$ satisfy the hypotheses of (a) other
than the relation: the products $\tau^a\varphi^b$ with $a,b\in\N$ are dense in $\Gamma_\fq$, and for every
open subgroup $U$ of $\Gamma_\fq$ there are $m,k>0$ with $\tau^m,\varphi^k\in U$ and locally constant
$i,j\colon\Gamma_\fq\to\N$ with $i(\tau^a\varphi^b)=a\bmod pm$ and $j(\tau^a\varphi^b)=b\bmod pk$ for
all $a,b\in\N$.
\end{enumerate}
\end{lemma}
% Lean: Cohomology.relationError, Cohomology.CentralCocycle, Cohomology.CentralBoundary (B0198/Cohomology/Defs.lean), Moment.tameKernel, Moment.IsTameInflated (B0199/Moment/Defs.lean), Moment.Local.tameSubgroup, Moment.Local.tameSubgroup_normal, Moment.Local.decomposition_compactSpace, Moment.Local.tameSubgroup_isClosed, Moment.Local.tameQuotient_totallyDisconnected (B0199/Moment/Local/TameQuotient.lean), Moment.Algebra.HasTameCoordinatesP (B0199/Moment/Algebra/Defs.lean), Moment.Algebra.RelationErrorTame (B0199/Moment/Algebra/Conditions.lean), Moment.Algebra.relationErrorTame, Moment.Algebra.tame_normalize_prime, Moment.Algebra.cup_relation_error, Moment.Algebra.central_normalization_prime (B0199/Moment/Algebra/TameRelation.lean), Moment.Local.tame_exponents, Moment.Local.tame_relation, Moment.Local.tame_denseRange, Moment.Local.tame_coordinates (B0199/Moment/Local/TameCoordinates.lean)

\begin{proof}
(a) Additivity is clear. For $C(g,h)=f(g)+f(h)-f(gh)$ the terms telescope:
$\sum_{a<Q}C(\tau^a,\tau)=Qf(\tau)+f(1)-f(\tau^Q)$, and $\varphi\tau=\tau^Q\varphi$ gives
$\mathrm{err}(C)=0$. With $U=\Gamma$ put $u=j\bmod p$ and $v=i\bmod p$. Since
$\tau^a\varphi^b\tau^c\varphi^d=\tau^{a+cQ^b}\varphi^{b+d}$ and $Q\equiv1\pmod p$, $u$ and $v$ are additive
on the dense set of these products, hence locally constant homomorphisms, so $u\cup v$ is a central
cocycle, and $\mathrm{err}(u\cup v)=u(\varphi)v(\tau)=1$. Let $C$ be a central cocycle. It is constant on
the cosets of an open subgroup, so the coordinates for that subgroup give a locally constant $f$
with $f(\tau^a\varphi^b)=\sum_{i<a}C(\tau^i,\tau)+\sum_{i<b}C(\varphi^i,\varphi)-C(\tau^a,\varphi^b)$
(\path{tame_normalize_prime}). Then $C'=C-df$ is a central cocycle with
$C'(\tau^a\varphi^r,\tau^i\varphi^j)=ri\,\mathrm{err}(C)$ for all $a,r,i,j$
(\path{central_normalization_prime}); by density and local constancy $C'=\mathrm{err}(C)\,(u\cup v)$.
So $C$ is a central coboundary if and only if $\mathrm{err}(C)=0$ (\path{relationErrorTame}).

(b) As $\rho_X(\tau)=1$, $x(\tau^a)=a\,x(\tau)$, and likewise for $y$. Evaluating the cocycle law of $y$ on
$\varphi\tau=\tau^Q\varphi$ gives $\rho_Y(\varphi)y(\tau)=Qy(\tau)=y(\tau)$, so the first term is
$P(x(\varphi),y(\tau))$. The second term is $P(Qx(\tau),y(\varphi))=P(x(\tau),y(\varphi))$, the sum is
$\frac{Q(Q-1)}2P(x(\tau),y(\tau))=0$ as $p$ is odd and $Q\equiv1\pmod p$, and the last term vanishes since
$x(1)=0$ (\path{cup_relation_error}).

(c) For $y^{p^k}=x$ with $\ord_\fq x=1$ and $\tau'\in G_\fq\cap I_\fq$, the conjugate
$\varphi\tau'\varphi^{-1}$ acts on $y$ as $\tau'^{\Nm\fq}$ does, since $\varphi$ raises the $p^k$-th roots
of unity to the power $\Nm\fq$ and $\tau'$ multiplies $y$ by such a root and fixes the roots; so
$\varphi\tau'\varphi^{-1}\tau'^{-\Nm\fq}\in N_\fq$ (\path{tame_relation}).
The image of inertia in $\Gamma_\fq$ is a pro-$p$ procyclic group generated by $\tau$ and the quotient by
it is procyclic generated by $\varphi$; an open subgroup contains $\tau^m$ and $\varphi^k$ for suitable
$m,k>0$, and the exponents of $\tau$ modulo $pm$ and of $\varphi$ modulo $pk$ are locally constant
functions on $\Gamma_\fq$ (\path{tame_exponents}); the two generators give the density of the
products (\path{tame_denseRange}, \path{tame_coordinates}).
\end{proof}

\begin{proposition}\label{prop:first-moment}
\begin{enumerate}[label=(\alph*)]
\item For every datum $d$ there is a real $C$ such that for all sufficiently large $H$
\[
  \finsum_{\chi\in\cX_{S'}(H),\ \chi\ \mathrm{low\ good}}F_d(\chi)\le C\,s(H).
\]
\item For every $D\in\N$ there is a real $C$ such that eventually
$b^D\card\{\chi\in\cX_{S'}(H):\chi\text{ not low good}\}\le C\,s(H)$.
\item For every $m\ge3$ and $D\in\N$ there is a real $C$ such that eventually
$b^D\card\{\chi\in\cX_{S'}(H):\chi$ low good, regular for the fields $K'_m(d)$ and the windows of $m$, and
not satisfying $\mathrm{Req}_m\}\le C\,s(H)$.
\end{enumerate}
\end{proposition}
% Lean: Moment.Main.FirstMomentP, Moment.Main.LowGoodMassP, Moment.Main.RequiredMassP (B0199/Moment/Main/FirstMomentLemmas.lean), Moment.Main.firstMoment_of_split, Moment.Main.OffMatchingSumP (B0199/Moment/Main/FirstMomentSplit.lean), Moment.Main.lowGoodMass_of_detection, Moment.Main.DetectionMassP (B0199/Moment/Main/FirstMomentReduction.lean), Moment.detectionMass (B0199/Moment/Main/DetectionMass.lean), Moment.Main.requiredMass_of_on (B0199/Moment/Main/RequiredMass.lean), Moment.frobeniusCondition_selPhi (B0199/Moment/Main/FrobeniusEquations.lean), Moment.fullCount_le_sum_labelSet (B0199/Moment/Main/LabelCounts.lean), Moment.card_labelSet_mul_le (B0199/Moment/Main/MatchingSets.lean), Moment.card_smallLabels_le (B0199/Moment/Main/LabelBound.lean), Moment.Main.card_missing_le (B0199/Moment/Main/MissingLabels.lean), Moment.Main.offMatchingSum_of_on (B0199/Moment/Main/OffMatchingOn.lean)

A set $h$ of primes is \emph{detection good} if it satisfies condition (ii) of the definition of low
good supports in \cref{sec:columns-full}, and has \emph{small rank} if it satisfies (iii) there.

\begin{lemma}[Small-prime detection]\label{lem:small-detection}
For every real $H$ and every $\chi\in\cX_{S'}(H)$, if $h_{S'}(\chi)$ is detection good, then it has small
rank.
\end{lemma}
% Lean: Moment.Main.SmallRankDetectionP (B0199/Moment/Main/FirstMomentReduction.lean), Moment.smallRankDetection (B0199/Moment/Main/SmallRankDetection.lean), Moment.Local.cupReciprocityConditional (B0199/Moment/Local/CupReciprocity.lean), Moment.Local.tameCupErrorOdd (B0199/Moment/Local/TameCup.lean)

\begin{proof}
Let $h=h_{S'}(\chi)$, let $(l_t)$ satisfy the hypothesis of (iii) with $l_{t_0}\ne0$, and put
$z=\sum_tR^{M^\vee(1)}_t(l_t)$, a locally constant cocycle with $z(\tau_t)=l_t$ and zero on inertia at
every other prime outside $S'$. As $\tau_{t_0}\in I_{t_0}\subseteq\Gal(L/K_1(d))$ by
\cref{lem:sections}(c), $z$ is nonzero on $\Gal(L/K_1(d))$. Let $i\in h$ be large and split in $K_1(d)$
and $s\in M$; then $\sigma_is=s$, and $u=R^M_i(s)$ is a cocycle with $u(\tau_i)=s$, zero on inertia at the
small primes, and a local coboundary at the places old for $S'$. The cup $e(g,g')=z(g)(g\,u(g'))$, with
values in $\Fp$ identified with $\mu_p$ by $\zeta$, is therefore a local coboundary at every place
outside $\{i\}\cup\{t\}$: at the old places because $u$ is, elsewhere because both cocycles are
unramified. At $\fq\in\{i\}\cup\{t\}$ inertia acts trivially on $M$ and $M^\vee(1)$, and $z$, $u$, $e$
descend to $\Gamma_\fq$, where $\varphi_\fq\tau_\fq\varphi_\fq^{-1}=\tau_\fq^{\Nm\fq}$
(\cref{lem:tame-invariant}(c)). By \cref{lem:tame-invariant}(a) the descended cup is
$\mathrm{err}_\fq(e)\,(u_\fq\cup v_\fq)$ up to a coboundary, where $\mathrm{err}_\fq=\mathrm{err}_{\varphi_\fq,
\tau_\fq,\Nm\fq}$ and $u_\fq,v_\fq$ are its unramified and tame coordinates, and by B1~(i),(iii) its local
invariant is $c\,\mathrm{err}_\fq(e)$ with the common unit $c$ of B1~(iii). The sum formula B1~(ii) gives
$\sum_{\fq\in\{i\}\cup\{t\}}\mathrm{err}_\fq(e)=0$ (\path{cupReciprocityConditional}). By
\cref{lem:tame-invariant}(b),
$\mathrm{err}_\fq(e)=z(\varphi_\fq)(u(\tau_\fq))-z(\tau_\fq)(u(\varphi_\fq))$ (\path{tameCupErrorOdd}).
Hence the error at $i$ is $z(\varphi_i)(s)$ and at $t$ it is $-l_t(R^M_i(s)(\varphi_t))$, so
$z(\varphi_i)(s)=0$ by that hypothesis. Thus $z$ is a detection event for $(K_1(d),M^\vee(1))$ at
$(H,h)$, contradicting (ii) (\path{smallRankDetection}).
\end{proof}

\paragraph{Labels, the two equations and matching.}
Fix $d$. For each $s\in M$ fix a lift $\tilde s\in T$. For a prime $\fq$ and $s\in M$ with
$(\sigma_\fq-1)s=\nu(\varphi_\fq)$ define the \emph{offset} $o_\fq(s)\in M$ by
$\lambda\,o_\fq(s)=((\varphi_\fq)_{\chi_*}-1)\tilde s-\tau_*(\varphi_\fq)$ in $\lambda T/\lambda^2T$, using
$M\simeq\lambda T/\lambda^2T$; changing the lift by $\lambda t$ changes the offset by $(\sigma_\fq-1)t$,
which leaves the second equation below unchanged. A \emph{labelled support} is a pair $(P,\gamma)$ of a
finite set $P$ of primes and a map $\gamma\colon P\to\Fp$ with nonzero values. For a labelled support, a map
$z_0\colon G\to\Mt$ and $s=(s_\fq)\in M^P$ put
\[
x_\fq(s)=z_0(\varphi_\fq)+\textstyle\sum_{\fq'\in P}R^{\Mt}_{\fq'}(\gamma_{\fq'}(s_{\fq'},1))(\varphi_\fq)\in\Mt,
\qquad y_\fq(s)=x_\fq(s)_1-x_\fq(s)_2\,s_\fq-o_\fq(s_\fq)\in M.
\]
Let $\Lambda^\flat(P,\gamma,z_0)$ be the set of $s\in M^P$ satisfying the \emph{first equation}
$(\sigma_\fq-1)s_\fq=\nu(\varphi_\fq)$ at every $\fq\in P$, the \emph{second equation}
$y_\fq(s)\in(\sigma_\fq-1)M$ at every small $\fq\in P$, and \emph{full}: the vectors $g(s_\fq,1)$, $g\in G$,
$\fq\in P$ large, generate $\Mt$. Let $\Lambda(P,\gamma,z_0)\subseteq\Lambda^\flat(P,\gamma,z_0)$ impose the
second equation also at the large primes. A \emph{dual tuple} is a family $l=(l_i)$, $i$ over the large
primes of $P$, of $l_i\in M^\vee$ annihilating $(\sigma_i-1)M$; there are $\prod_ik_i$ of them. Put
$\ell_i(x,a)=l_i(x-as_i)$ on $\Mt$. For a real $D_*$, $l$ is \emph{matching} for $s$ if
\begin{equation}\label{eq:first-matching}
  \gamma_i\ell_j(g(s_i,1))+\gamma_j\cycb(g)\,\ell_i(g^{-1}(s_j,1))=0
\end{equation}
for all $g\in G$ and all large $i,j\in P$ with $\abs{\vartheta_H(i)-\vartheta_H(j)}\ge D_*$. For a predicate $a$ on pairs of a prime and an element of $M$, put
\[
\mathrm{Off}_a(P,\gamma,D_*,z_0)=\sum_{\substack{s\in\Lambda^\flat(P,\gamma,z_0)\\ a(i,s_i)\text{ for all large }i}}
\ \sum_{l\text{ not matching for }s}\mathrm{Re}\,e\Bigl(\sum_il_i(y_i(s))\Bigr),
\]
and $\mathrm{Off}=\mathrm{Off}_a$ for the predicate that always holds. A set $P$ of primes is \emph{low
regular} if it satisfies (R1)--(R5) for $S'$, the fields $K_1(d)$ of all low data, the intervals
$[0.15b,0.25b)$, $[0.6b,0.7b)$ and the constants fixed in \cref{sec:columns-full}, and has small rank; a
labelled support $(P,\gamma)$ is \emph{low} if $P$ consists of allowed primes, $\Nm P\le H$ and $P$ is low regular.
Let $\mathcal Z$ be the set of locally constant cocycles $z_0\colon G\to\Mt$ vanishing on $I_\fq$ for every
$\fq\notin S'$; it is finite by \cref{lem:support-weights}(d).

\begin{lemma}[Affine matching]\label{lem:affine-matching}
For every datum $d$ and every real $D_*$ there is a real $C$ such that eventually, for every low regular
$P$, every $\gamma\colon P\to\Fp$ with nonzero values and every map $z_0\colon G\to\Mt$,
\[
\sum_{s\in\Lambda^\flat(P,\gamma,z_0)}\card\{l\text{ dual tuple}:l\text{ matching for }s\}\le C\prod_ik_i.
\]
\end{lemma}
% Lean: Moment.Main.MatchingBoundP (B0199/Moment/Main/FirstMomentSplit.lean), Moment.Main.matchingBound, Moment.Main.card_missing_smallLabels_le (B0199/Moment/Main/MatchingBound.lean), Moment.Algebra.matchingOdd (B0199/Moment/Algebra/Matching.lean)

\begin{proof}
For matching $l$, \eqref{eq:first-matching} expresses $\ell_j$ on $g(s_i,1)$ through $\ell_i$; since
$l_j\mapsto\ell_j$ is injective, if the orbits of $(s_i,1)$, $i\in J$, span $\Mt$ and $j$ is far from all of
$J$, then $l_j$ is determined by $(l_i)_{i\in J}$ (\path{matchingOdd}). Let $\mu=\card{M^\vee}$ and
$\varsigma$ the number of subsets of $\Mt$, a bound for the size of a minimal spanning set. If the labels
span $\Mt$ on both windows $[0.15b,0.25b)$ and $[0.6b,0.7b)$, every $j$ is far from one of two spanning
sets chosen there (as $0.35b\ge2D_*$ eventually), and there are at most $\mu^{2\varsigma}$ matching $l$. In
any case one spanning set leaves at most $W$ near positions for each of its elements by (R2), where
$W\le kb^{1/5}$ with $k=\lceil2D_*/w_0\rceil+1$, so there are at most $\mu^{\varsigma(W+1)}$.

To count the $s$, fix the labels at the small primes. On the split large positions, where
$k_\fq=\card M$, the linear part of the small equations maps a product of copies of $M$ to
$\bigoplus_{t\text{ small}}M/(\sigma_t-1)M$. Its dual is injective by small rank, since the inertia
multipliers $\gamma_i$ are nonzero and the section families are compatible (\cref{lem:sections}(d)); so
the map is surjective, and its index $\prod_{t\text{ small}}k_t$ cancels the bound
$\prod_tk_t$ for the number of choices of the small labels. Hence $\card\Lambda^\flat\le\prod_ik_i$. Labels
taking every value in $M$ at the $n\ge0.1b/(8[K_1(d):F])$ split primes of one of the two windows span
$\Mt$ there; the tuples missing a value number at most
$\card M\,(1-1/\card M)^n\prod_{\fq\in P}k_\fq\le\card M^{b^{1/10}+1}(1-1/\card M)^n\prod_ik_i$, the small
primes being at most $b^{1/10}$ (\path{card_missing_smallLabels_le}). As eventually
$2\mu^{\varsigma(W+1)}\card M^{b^{1/10}+1}(1-1/\card M)^n\le1$, the sum is at most
$(\mu^{2\varsigma}+1)\prod_ik_i$ (\path{matchingBound}).
\end{proof}

\begin{lemma}[The off-matching rectangle]\label{lem:off-matching}
For every datum $d$, all finite lists of intermediate fields and of maps $\R\to\R^2$ and all reals
$C_0,w_0$, there are reals $D_*$ and $C$ such that eventually, for every predicate $a$ on pairs of a prime
and an element of $M$,
\[
\Bigl|\finsum_{(P,\gamma)}\ \finsum_{z_0\in\mathcal Z}\frac{\mathrm{Off}_a(P,\gamma,D_*,z_0)}{\prod_ik_i}\Bigr|\le
C\,s(H)e^{-b},
\]
the outer sum over the low labelled supports $(P,\gamma)$ such that $P$ satisfies (R1)--(R5) for the given lists and
constants.
\end{lemma}
% Lean: Moment.Main.OffMatchingOnP (B0199/Moment/Main/OffMatchingOn.lean), Moment.Main.offMatchingOn_of_cellRectangle (B0199/Moment/Main/OffMatchingLimit.lean), Moment.Main.CellRectangleP (B0199/Moment/Main/DeletedCells.lean), Moment.Main.FibreRectangleP (B0199/Moment/Main/FibreRectangle.lean), Moment.Main.cellRectangleOfFibre (B0199/Moment/Main/CellRectangleBound.lean), Moment.Main.fibreRectangleConditional, Moment.Main.row_rectangle_p (B0199/Moment/Main/FibreRectangles.lean), Moment.Main.pairCondition_transport (B0199/Moment/Main/PairConditions.lean), Moment.Main.pairOffset_congr (B0199/Moment/Main/CellRectangles.lean), Moment.Means.row_values (B0199/Moment/Means/RowValues.lean)

\begin{proof}
For $l$ not matching for $s$, select the first pair $(i,j)$ of distinct cell levels at which
\eqref{eq:first-matching} fails, the smaller cell first, and fix the deleted support, the labels, dual
labels, inertia coefficients and residual Frobenius classes at the other positions, the split bits and
the restrictions at the old places of the row dual section and of the column vector section; on each
such record the permitted rows and columns form a rectangle, which the predicate $a$ preserves
(\path{pairCondition_transport}, \path{pairOffset_congr}). With $m_i=(s_i,1)$, reciprocity for the cup
as in the proof of \cref{lem:small-detection} shows that
$\ell_i(R^{\Mt}_j(m_j)(\varphi_i))-R^{\Mt^\vee(1)}_i(\ell_i)(\varphi_j)(m_j)$ is fixed by the record, so
up to weights of modulus at most one the summand is the mutual term
$e\big(\gamma_i\ell_j(R^{\Mt}_i(m_i)(\varphi_j))+\gamma_jR^{\Mt^\vee(1)}_i(\ell_i)(\varphi_j)(m_j)\big)$.
Over the fixed field in $K(T)$ of the common Frobenius image of the columns, which contains $\mu_p$, this
is, for a fixed row prime, a character evaluated at the Frobenius of the column prime, with conductor
above $S'$ and the row prime; distinct rows give distinct characters, since conjugating inertia at the
row prime reads the nonzero left side of \eqref{eq:first-matching} (\path{row_values}). So
\cref{lem:rectangles}(a) applies (\path{row_rectangle_p}): as $B\ge A^{e^{D_*}}$ for cells of norms
$A\le B$ at levels at least $D_*$ apart, for large $D_*$ the double sum is at most
$2K_0AB(1+\log H)^n/\sqrt A$, and over the finitely many records the sum over the deleted pair is at
most $C_2C_3^{\card P}(H/\Nm P)(1+\log H)^ne^{-b^8/2}$ (\path{CellRectangleP},
\path{cellRectangleOfFibre}). Summing over at most $9e^{2b^2+2b}$ pairs of cells and the remaining
supports of at most $C_0b$ primes, with $\sum\prod_\fq\Nm\fq^{-1}\le(1+c(1+\log H))^{C_0b}$ and
$\log(1+\log H)=O(b)$, gives $H\exp(-b^8/2+O(b^2))\ll s(H)e^{-b}$ (\path{offMatchingOn_of_cellRectangle}).
\end{proof}

\begin{proof}[Proof of \cref{prop:first-moment}]
Fix $d$, a low good $\chi$ with support $P=h_{S'}(\chi)$ and inertia values
$\gamma_\fq=\chi(\tau_\fq)\ne0$, and a level-two representative $\tau$ of $\chi$ reducing to $\nu$. With
$\eta=\chi-\chi_*$ put
\[
  z_\tau(g)=\big((\tau(g)-\tau_*(g))/\lambda-\eta(g)\nu(g),\ \eta(g)\big)\in\Mt.
\]
Expanding the crossed laws of $\tau$ and $\tau_*$
with $Z^a\equiv1+a\lambda\pmod{\lambda^2}$ shows that $z_\tau$ is a cocycle for the action
$g(s,a)=(\rho(g)s-a\nu(g),a)$, with $z_\tau(\tau_\fq)=\gamma_\fq(s_\fq,1)$ for $\fq\in P$, and $z_\tau$
determines $\tau$. Hence $z_0=z_\tau-\sum_{\fq\in P}R^{\Mt}_\fq(\gamma_\fq(s_\fq,1))$ lies in $\mathcal Z$. At
$\fq\in P$ the restriction of $\tau$ is the reduction of an integral local coboundary (a rational
coboundary point is integral because the residual inertia value vanishes and $(Z^\gamma-1)/\lambda$ is
invertible on $T$), and evaluation at $\tau_\fq$ and $\varphi_\fq$ gives the first and the second
equation at $\fq$ (\path{frobeniusCondition_selPhi}). Therefore
$F_d(\chi)\le\sum_{z_0\in\mathcal Z}\card\Lambda(P,\gamma,z_0)$ (\path{fullCount_le_sum_labelSet}).

Next, the annihilator of $(\sigma_i-1)M$ in $M^\vee$ has $k_i$ elements, so
\[
  \card\Lambda\cdot\textstyle\prod_{i}k_i=\sum_{s\in\Lambda^\flat}\sum_{l}e\big(\sum_il_i(y_i(s))\big),
\]
$l$ over the dual tuples. Bounding the matching terms by one,
$\card\Lambda\le\prod_ik_i^{-1}\sum_{s\in\Lambda^\flat}\card\{l\text{ matching for }s\}+
\mathrm{Off}(P,\gamma,D_*,z_0)/\prod_ik_i$ for every $D_*$ (\path{card_labelSet_mul_le}).

(a) Take $D_*$ and $C$ from \cref{lem:off-matching} for the empty lists and the constants of
\cref{sec:columns-full}, and $C'$ from \cref{lem:affine-matching} for this $D_*$. The bound
$F_d(\chi)\le\sum_{z_0\in\mathcal Z}(C'+\mathrm{Off}(P,\gamma,D_*,z_0)/\prod_ik_i)$ has a nonnegative
right side; apply the fibre bound to it, extend to all low labelled supports, and only then split off the
signed off-matching term. At most $E$ characters share a labelled support $(P,\gamma)$
by \cref{lem:support-weights}(b), and at most $(p-1)^{\card P}$ labelled supports share a support, so by the weighted
support count of \cref{lem:support-weights}(a) the low labelled supports number at most $C_ws(H)$. Summing gives
$\finsum F_d(\chi)\le E\big(C_ws(H)C'\card\mathcal Z+Cs(H)e^{-b}\big)$ (\path{firstMoment_of_split},
\path{offMatchingSum_of_on}).

(b) A character that is not low good is either not regular for the low fields and intervals, and
these number $O_D(s(H)b^{-D})$ by the choice of the regularity constants, or regular with a support that
is not detection good, by \cref{lem:small-detection}. For each $T$ and each $d$,
\cref{lem:rectangles}(b) bounds the weight of the supports carrying a detection event by
$C_1s(H)e^{-cb}$, and the bounded character fibres of \cref{lem:support-weights}(b) turn this into
$O_D(s(H)b^{-D})$ characters (\path{detectionMass}, \path{lowGoodMass_of_detection}).

(c) If $\chi$ fails $\mathrm{Req}_m$ there are $d$, a full $\tau$, a window $I$ and $w\in M$ such
that no large split prime of $K'_m(d)$ in $I$ has label $w$. Regularity gives
$n\ge b^{0.35}/(8(m+1)[K'_m(d):F])$ such primes in $I$, all split in $K_1(d)\subseteq K'_m(d)$. Repeating
the count above with the predicate $a$ that excludes the label $w$ at these primes, the matching part is
at most $\card M\,(1-1/\card M)^n\mu^{\varsigma(W+1)}\card M^{b^{1/10}}\prod_ik_i$, which is eventually at
most $b^{-D}\prod_ik_i$ (\path{card_missing_le}), and \cref{lem:off-matching} for the fields $K'_m(d)$ and
the windows of $m$ bounds the restricted terms off matching by $O(s(H)e^{-b})$. Summing over the finitely
many $(d,I,w)$ proves (c) (\path{requiredMass_of_on}).
\end{proof}

For a datum $d$, natural numbers $R,j$ and real $H$ let $L_j(d,R,H)$ be the set of pairs $(\chi,\tau)$
with $\chi\in\cX_{S'}(H)$ low good, $0<F_d(\chi)\le R$, $A_T(\chi)\le R$, and $\tau$ a full level-two
representative of $\chi$ reducing to $\nu$ that lifts to a level-$j$ representative with $j\ge2$; in
particular $L_0(d,R,H)=L_1(d,R,H)=\varnothing$.

\section{A relative obstruction to lifting}\label{sec:phase}

% A relative obstruction to lifting

We fix the scale of $\beta$ and a sign $\epsilon_T$ (\cref{lem:residue-sign}) and attach to each level-two class a phase killed by $p$ that vanishes on
reductions of level-$(m+1)$ representatives (\cref{prop:phase}). We keep the data of
\cref{sec:columns-sections}. Let $\sigma\in\{\pm1\}$
satisfy $\beta(y,x)=\sigma\beta(x,y)$.

\needspace{12\baselineskip}
\begin{lemma}\label{lem:residue-sign}
Let $T$ be a stable full lattice.
\begin{enumerate}[label=(\alph*)]
\item There is a bijective $a\in\Qp[Z]$ with $\beta(aT,T)\subseteq\Zp$ and $\abs{\beta(ax,y)}>1$ for
some $x,y$ with $\lambda x,y\in T$, such that the identity of \cref{def:isotropic} holds for $T$,
every old place $v$, every $\psi$, all $u,w$ there and every $k\ge1$, with $c\beta(\cdot,\cdot)$
replaced by $\beta(a\,\cdot,\cdot)$.
\item Let $a_T$ be the element chosen in (a). There is $\epsilon\in\{\pm1\}$ with
$\abs{\beta(a_Ty,\lambda x)-\epsilon\,\beta(a_Tx,\lambda y)}\le1$ whenever $\lambda x,\lambda y\in T$;
$\epsilon_T$ denotes the sign so chosen.
\item If $T$ is the lattice of a low datum (\cref{sec:columns-sections}), the form
$b_T(x,y)=p\beta(a_T\lambda^{-1}x,y)\bmod p$ on $M_1$ is well defined and $\Fp$-valued, $b_T\ne0$,
and $b_T(y,x)=\epsilon_Tb_T(x,y)$ for all $x,y\in M_1$.
\end{enumerate}
\end{lemma}
% Lean: Moment.formScale, Moment.levelSign (B0199/Moment/Defs.lean), Moment.formScale_exists, Moment.formScale_spec, Moment.isotropy_of_scaled, Moment.lam_pow_pred_eq (B0199/Moment/Main/FormScale.lean), Moment.levelSign_exists, Moment.levelSign_spec, Moment.intOp_decomposition, Moment.intOp_surjective_of_unit, Moment.beta_intOp_left, Moment.lamAdjPoly_eq (B0199/Moment/Main/LevelSign.lean), Moment.kummer_lifting_prime, Moment.coboundary_division_prime (B0199/Moment/Main/CoboundaryDivision.lean), Moment.Cube.residueForm (B0199/Moment/Cube/Defs.lean), Moment.Cube.exists_residueForm_ne_zero (B0199/Moment/Cube/ResidueFormFacts.lean), Moment.Means.residueForm_mk, Moment.Means.residueForm_symm (B0199/Moment/Means/ResidueFormLaws.lean)

\begin{proof}
(a) Take $s\in\Qp^\times$, $x_0,y_0\in T$ with $s\beta(T,T)\subseteq\Zp$, $s\beta(x_0,y_0)=1$, and
put $t=s/p$. As $\Phi_p(X+1)=X^{p-1}+ph(X)$ with $h\in\Z[X]$, $t\lambda^{p-1}=-sh(\lambda)$ maps $T$
into $sT$, while $\abs{t\beta(x_0,y_0)}=p$. For the least $e\ge1$ with $\beta(t\lambda^eT,T)\subseteq\Zp$
put $a=t\lambda^e$; minimality gives $x',y\in T$ with $\abs{\beta(t\lambda^{e-1}x',y)}>1$, and
$x=\lambda^{-1}x'$. For isotropy take $T_0,c_0$ as in \cref{def:isotropic} and $e_0$ with
$p^{e_0}T\subseteq T_0$ and $c_0p^{2e_0}/t=p^r\mu$, $r\ge0$, $\mu\in\Zp^\times$. For $U=\lambda^eu$,
which is $T$-valued with class in $C_v(\psi)$ by stability,
$c_0\beta(p^{e_0}U(g),\rho_{v,\psi}(g)p^{e_0}w(h))=p^r\mu Y(g,h)$ with
$Y(g,h)=\beta(au(g),\rho_{v,\psi}(g)w(h))\in\Zp$, and isotropy of $T_0$ modulo $p^{r+k}$ gives $b$ with
$\red_{r+k}(p^r\mu Y)=db$. Modulo $p^r$, $b$ is a cocycle in $\Zm{p^r}(1)$, which Hilbert~90 and a
$p^k$-th root lift to a cocycle $b'$ modulo $p^{r+k}$; then $b-b'=p^rb''$, $\red_k(\mu Y)=db''$
and $\mu^{-1}b''$ is the primitive.

(b) Dividing out $\lambda$ while the constant coefficient is divisible by $p=\lambda F_1(\lambda)$, a
process that stops as $a_T$ is injective, gives $a_T=s\lambda^kU(\lambda)$ with $s\in\Qp^\times$,
$U\in\Zp[X]$, $U(0)\in\Zp^\times$. Invariance gives $\beta(x,\lambda y)=\beta(A(\lambda)x,y)$ with
$A=(X+1)^{p-1}-1=XB$, $B(0)=p-1$. For $\epsilon=\sigma(-1)^{k+1}$ and $u=X^kU$ one has
$\sigma Au-\epsilon(u\circ A)X=X^{k+1}R_1$ with $R_1(0)=U(0)(\sigma(p-1)-\epsilon(p-1)^k)\equiv0\pmod p$,
so $R_1(\lambda)=\lambda W(\lambda)$, $W\in\Zp[X]$, and the difference in (b) is
$s\beta(B(\lambda)\lambda x,\lambda^kW(\lambda)\lambda y)$. By Nakayama $U(\lambda)T=T$, so it equals
$\sigma\beta(a_Ty',B(\lambda)\lambda x)\in\Zp$ for some $y'\in T$.

(c) As $p\lambda^{-1}T\subseteq T$, $b_T$ is $\Fp$-valued and depends only on $x,y$ modulo $\lambda T$;
$b_T\ne0$ by (a) and $b_T(y,x)=\epsilon_Tb_T(x,y)$ by (b).
\end{proof}

\subsection{The relative phase}\label{sec:phase-relative}

Write $L^\times$ and $\mu_p(L)$ additively. A \emph{relative cycle} is a pair $z=(z_0,(z_v)_v)$ of
locally constant maps $z_0\colon G^3\to L^\times$ and $z_v\colon G_v^2\to L^\times$, one for each
place $v$, with $dz_0=0$ and $dz_v=z_0|_{G_v^3}$ (as in \cref{def:cochains}); it is a \emph{relative boundary} if $dH=z_0$ and $H|_{G_v^2}+dl_v=z_v$ for
locally constant $H\colon G^2\to L^\times$ and $l_v\colon G_v\to L^\times$. Let $H_{\rm rel}$ be the
quotient, with classes $[z]$. A map $x$ on $G_v^2$ is a \emph{boundary} if $x=db$ with $b$ locally
constant. For $\fq\notin S$ with $\fq\nmid p$ and a map $\omega$ on $G_\fq^2$ put
$E_\fq(\omega)=\mathrm{err}_{\varphi_\fq,\tau_\fq,\Nm\fq}(\omega)$, with the relation error and tame inflation as
defined before \cref{lem:tame-invariant}.

Fix $\zeta_{p^N}$ with $\zeta_p=\zeta$, $\zeta_{p^{N+1}}^p=\zeta_{p^N}$, and
$\iota\colon\Qp/\Zp\to\mu_{p^\infty}(L)$, $p^{-N}z\mapsto\zeta_{p^N}^{\red_N(z)}$ ($z\in\Zp$). For a
low datum $d=(T,\nu)$, a character $\chi$ and $m\ge1$, let $G$ act on $M_{m+1}$ by $g_\chi$, put
$\langle x,y\rangle=\iota(\beta(a_T\lambda^{-m-1}\tilde x,\tilde y)+\Zp)$ for any lifts
$\tilde x,\tilde y\in T$ (independent of the lifts, as
$\beta(a_TT,T)\subseteq\Zp$ and the adjoint of $\lambda$ is $-Z^{-1}\lambda$), and let $A_v$ be the group generated by the reductions to $M_{m+1}$ of the
cocycles $u$ in the definition of a level-$(m+1)$ representative. A \emph{lift of
$c\colon G\to M_{m+1}$ at level $j$} is $\mathbf a=(u,(y_v)_v)$ with $u\colon G\to M_{m+1}$ locally
constant, $\lambda^ju=c$, $\lambda^2du=0$, $y_v\in A_v$ and $\lambda^2(u|_{G_v}-y_v)=0$; its relative
cochain $\pi(\mathbf a)$ has components $(g,h,k)\mapsto\langle du(g,h),gh\,u(k)\rangle$ and
$(g,h)\mapsto\langle u(g)-y_v(g),g\,u(h)\rangle$ on $G_v^2$. For a homomorphism $F_0\colon H_{\rm rel}\to\Q/\Z$ and
$\tau\colon G\to M_2$ let $\Phi_m(\tau)=F_0[z]$ for a chosen relative cycle $z=\pi(\mathbf a)$,
$\mathbf a$ a lift of $\lambda^{m-1}\tau$ at level $m-1$ ($\lambda^{m-1}$ induces $M_2\to M_{m+1}$),
and $\Phi_m(\tau)=0$ if there is none.

\begin{proposition}\label{prop:phase}
\begin{enumerate}[label=(\alph*)]
\item Assume B0. There are $\cst\in\Fp^\times$ and a homomorphism $F_0\colon H_{\rm rel}\to\Q/\Z$
with $F_0[z]=\sum_{\fq\in Q}\rep{\cst e_\fq}/p$ for every relative cycle $z=(0,(z_v)_v)$, every
finite set $Q$ of primes $\fq\notin S$ with $\fq\nmid p$, $\Nm\fq\equiv1\pmod p$, and every
$e\colon Q\to\Fp$ such that $z_v$ is a boundary for each place $v\notin Q$ and, for $\fq\in Q$,
$z_\fq$ is $\mu_p(L)$-valued and tame-inflated with $e_\fq\zeta=E_\fq(z_\fq)$.
\item For every low datum, character $\chi$, $m\ge3$, $F_0$ and $\tau\colon G\to M_2$,
$p\,\Phi_m(\tau)=0$.
\item Let $d=(T,\nu)$ be a low datum, $\chi$ a character and $m\ge3$ with $(-1)^m=\epsilon_T$. Then
$g_\chi$ is an action on $M_{m+1}$ commuting with $\lambda$, with locally constant orbit maps;
$\langle\cdot,\cdot\rangle$ is biadditive with $\langle g_\chi x,g_\chi y\rangle=g\langle x,y\rangle$;
the elements of $A_v$ are locally constant cocycles and $(g,h)\mapsto\langle x(g),g_\chi y(h)\rangle$
is a boundary for $x,y\in A_v$; $\ker\lambda^{m-1}=\lambda^2M_{m+1}$; for every level-$2$
representative $\tau$, every $F_0$ and every lift $\mathbf a$ of $\lambda^{m-1}\tau$ at level $m-1$,
$\pi(\mathbf a)$ is a relative cycle $z$ with $F_0[z]=\Phi_m(\tau)$; and $\Phi_m(\tau)=0$ for every
$F_0$ and every level-$2$ representative $\tau$ that is the reduction of a level-$(m+1)$ representative.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\inv_v$, $c$ come from B1 and $\cst=c$. On the group $K$ of relative cycles $(0,(z_v))$
with each $z_v$ a boundary plus a locally constant $\mu_p(L)$-valued $2$-cocycle $\omega_v$, almost
all $z_v$ boundaries, put $f(z)=\sum_v\rep{\inv_v(\omega_v)}/p$. Two choices of
$\omega_v$ differ by a $\mu_p(L)$-valued map that is a boundary in $L^\times$, hence (Hilbert~90,
$p$-th roots) of a $\mu_p(L)$-valued one, killed by B1(i). If $z\in K$ is the relative boundary of $(H,(l_v))$,
then $dH=0$ and $pH|_{G_v^2}$ is a boundary for all $v$ (as $p\omega_v=0$); B0 gives $k$ with
$dk=pH$, and for pointwise $p$-th roots $r$ of $k$, $w=H-dr$ is a $\mu_p(L)$-valued cocycle with
$z_v-w|_{G_v^2}=d(l_v+r|_{G_v})$, so $f(z)=0$ by B1(ii). As $\Q/\Z$ is divisible, $f$ extends to
$F_0$. For $z$ as in (a) take $\omega_v=0$ for $v\notin Q$ and $\omega_\fq=z_\fq$ for $\fq\in Q$. Since
$G_\fq$ fixes $\mu_p(L)$, \cref{lem:tame-invariant}(a),(c) shows that $z_\fq$, in $\zeta$-coordinates, differs by a
boundary from $e_\fq\,\alpha\cup\gamma$, where $\alpha(\tau_\fq^a\varphi_\fq^b)=b$ and
$\gamma(\tau_\fq^a\varphi_\fq^b)=a$ on the tame quotient. For $\pi\in F^\times$ with $\ord_\fq\pi=1$,
$\Kumm_\pi$ is $\gamma+s\alpha$ in $\zeta$-coordinates for some $s$, and $\alpha\cup\alpha=d(-\alpha^2/2)$ as
$p$ is odd; so B1(i),(iii) give $\inv_\fq(\alpha\cup\gamma)=c$, hence $\inv_\fq(z_\fq)=ce_\fq$ and
$F_0[z]=\sum_{\fq\in Q}\rep{ce_\fq}/p$.

(b), (c) The laws are direct; with $\mu=Z^{p-1}-1=-Z^{-1}\lambda$, $\langle\lambda x,y\rangle=\langle x,\mu y\rangle$,
$\langle x,\lambda y\rangle=\langle\mu x,y\rangle$ and $\mu^2=Z^{-2}\lambda^2$. Injectivity of $\lambda$
on $T$ gives $\ker\lambda^j=\lambda^2M_{m+1}$, $j=m-1\ge2$; writing $y=\lambda^2y'$ yields
$(\ast)$: $\langle x,y\rangle=0$ if $\lambda^2x=0=\lambda^jy$, and likewise if $\lambda^jx=0=\lambda^2y$.
Elements of $A_v$, like their generators, are locally constant cocycles. For isotropy
take generators $x,y$, reductions of $u,w$. At old $v$, $e=(p\lambda^{-1})^{m+1}$
commutes with $Z,\rho$ and $eT\subseteq T$ (as $\lambda^{p-1}=pu'$, $u'\in\Zp[Z]$, $u'T=T$), so by
stability \cref{lem:residue-sign}(a) applies to $eu,w$ at $k=m+1$; for its $b$,
$\iota(p^{-m-1}b)$ is a primitive. Otherwise $u(g)=g_\chi x_0-x_0$, and $g\mapsto\iota(\beta(a_T\lambda^{-m-1}x_0,w(g))+\Zp)$
is a primitive by the cocycle law of $w$ and cyclotomy.

For a lift $\mathbf a=(u,(y_v))$ at level $j$, $\pi(\mathbf a)$ is a locally constant
relative cycle: $d$ of the global component is $\langle du(g,h),gh\,du(k,l)\rangle=0$ by $(\ast)$, and,
as $d(u|_{G_v}-y_v)=du$, $d$ of the component at $v$ is the global one minus
$\langle u(g)-y_v(g),g\,du(h,k)\rangle=0$. For a second lift $\mathbf b=(u',(y'_v))$, $\lambda^j$ kills
$u-u'$ and $y_v-y'_v$, and $\pi(\mathbf a)-\pi(\mathbf b)$ is the relative boundary of
$H(g,h)=\langle u(g)-u'(g),g\,u(h)\rangle$ and $-l'_v$, where
$dl'_v(g,h)=\langle y_v(g)-y'_v(g),g\,y_v(h)\rangle$ by isotropy; the remaining defect terms vanish by
$(\ast)$. So $F_0[\pi(\mathbf a)]=\Phi_m(\tau)$.

In (b), $\Phi_m(\tau)=F_0[\pi(\mathbf a)]$ for some lift, or $0$. Both components of
$\pi(\mathbf a)$ have first argument in $\ker\lambda^2=\lambda^{m-1}M_{m+1}$, killed by $p$ as
$p\in\lambda^2\Zp[Z]$ ($p\ge3$); so $p\,\pi(\mathbf a)=0$.

Finally, a level-$(m+1)$ representative $c'$ reducing to $\tau$ gives the lift $(c',(c'|_{G_v}))$ of
$\lambda^{m-1}\tau$ at level $m-1$ ($c'\equiv\tau$ modulo $\lambda^2$, $c'|_{G_v}\in A_v$), with
$dc'=0$, so $\pi=0$ and $\Phi_m(\tau)=0$.
\end{proof}

\section{Specifying lifts and completing a cube}\label{sec:cube}

% Specifying lifts and completing a cube

This section and \cref{sec:ends,sec:cancel} prove that the phase of \cref{prop:phase} has no bias
at any nonzero frequency. The level-by-level
comparison of pairing values, the recovery of a missing corner and the contraction between levels follow Martin
over the rational numbers, as recalled in \cref{sec:intro}.

Throughout, $S'$ is the enlarged set, $M_j=T/\lambda^jT$, and $L_j(d,R,H)$, $F_d$, $A_T$, $\Good_m$ are as
in \cref{sec:first}; $\epsilon_T$ and $b_T$ are as in \cref{lem:residue-sign}, and $F_0$,
$\Phi_m$ as in \cref{prop:phase}. We write $b=\log\log H$ and $e(x)=\exp(2\pi ix)$ for
$x\in\Q/\Z$.

\begin{proposition}\label{prop:cancellation}
Let $d$ be a low datum with lattice $T$ and low column $\nu$ (\cref{sec:columns-sections}), and let
$R\ge1$ and $m\ge3$ be integers with $(-1)^m=\epsilon_T$. Let $\cst\in\Fp^\times$ and let
$F_0\colon H_{\rm rel}\to\Q/\Z$ be a homomorphism that
satisfies the relation-error rule of \cref{prop:phase} with the unit $\cst$, and let $\Phi_m$
be the phase formed with $F_0$. Then for every $a\in\Fp\setminus\{0\}$
\[
  \lim_{H\to\infty}\frac1{s(H)}\Bigl\lvert\finsum_{(\chi,\tau)\in L_{m-1}(d,R,H)}
  e\bigl(\rep a\,\Phi_m(\chi,\tau)\bigr)\Bigr\rvert=0 .
\]
\end{proposition}

The characters outside $\Good_m$ are handled in \cref{sec:cancel} by the first moment. The first
step (\cref{sec:cube-labels,sec:cube-expansion}) writes the rest of the sum, for each frequency and up
to $o(s(H))$, as a linear combination of sums over $m$ padded prime cells of phases vanishing off
specified tuples, with at most $C(1+b)$ inactive primes per shape and absolute coefficients times
padded volumes summing to at most $s(H)\exp(C(1+b)^3)$. The specified tuples are closed under the
missing corner (\cref{lem:missing-corner}) and carry a prefix cocycle (\cref{lem:prefix});
\cref{lem:endpoint,lem:row-separation} finish the proof. Here $C$ depends on the fixed data, $m$
and $R$.

\subsection{Shapes, tables and strict labels}\label{sec:cube-labels}

Put $t=m-2$, $Z_0=\exp(b^8)$ and $\theta=1+\exp(-b^2)$. The cell of a prime $\fq$ with
$\Nm\fq>Z_0$ is $\lfloor\log(\Nm\fq/Z_0)/\log\theta\rfloor$, and its level is
$\log\log(Z_0\theta^k)$ for the cell $k$. The positions are $P=\{1,\dots,t\}\sqcup\{A,B\}$,
attached to the windows of the definition of $\Good_m$: $t$ consecutive windows in
$[b^{0.35},b^{0.45})$, then $[b^{0.72},b^{0.76})$ and $[b^{0.84},b^{0.9})$. A record consists of a cell, a
splitting pattern in the fields of level $m$ and a coefficient $\gamma\in\Fp$; its candidates
are the $\fq\notin S'$ with $\Nm\fq\equiv1\bmod p$, $\Nm\fq>Z_0$, the given cell and the given
pattern.

A \emph{shape} consists of $H$, $R$, a record $e_s$ for each $s\in P$, a finite set $I$ of
\emph{inactive} primes and a base character $\chi_{\rm base}$. A tuple $x\colon P\to\{\text{primes}\}$ is
\emph{admissible} if $x_s$ is a candidate of $e_s$, $\gamma_s\ne0$, the map $I\sqcup P\to
\{\text{primes}\}$ given by $x$ on $P$ is injective, and $h_{S'}(\chi_{\rm base})=I$. Its character
$\chi_x$ is $\chi_{\rm base}+\sum_s\gamma_s\sigma_{x_s}$, where from here on $\sigma_\fq=R^{\Fp}_\fq(1)$ denotes
the scalar section of \cref{lem:sections}(d). Let $E=E(I)\subset G$ be a finite set of least size that separates the
locally constant cocycles with values in $M_1$ and the scalar homomorphisms which vanish on
inertia at every $\fq\notin S'\cup I$: such a cocycle vanishing on $E$ is zero. Each
evaluation cutting down a nonzero kernel divides it by at least $p$, so \cref{lem:support-weights} gives $\card E\le C(1+\card I)$.

The \emph{strict label} at level $k\ge1$ of $\theta\colon G\to M_k$ records $\theta|_E$, the
restrictions of $\theta$ to the decomposition groups at the old places and at the primes of
$I$ (zero at other places), and the values $\theta(\tau_{x_s})$ at the selected tame
generators. On the representatives of level $k$ for $\chi_x$ the label is injective: the
difference of two representatives with one label reduces modulo $\lambda$ to a cocycle vanishing
on $E$ and on inertia off $S'\cup I$, hence to zero, so it is divisible by $\lambda$, and one
repeats. At fixed level there are at most $C^{1+\card I}$ labels, by local finiteness. For $1\le i\le j$, the level-$j$
labels of representatives reducing to one level-$i$ representative form an empty set or a set
of $p^e$ elements for some $e\in\N$, since these representatives form a translate of the kernel of reduction.

For a source prime $\fq$, a target prime $\fq'$ and each of the five section families $R^U$ of
\cref{lem:sections}(d), let $R^U_{\fq}[u]=R^U_\fq(u)$ if $\varphi_\fq u=u$ and $R^U_\fq[u]=0$
otherwise. The \emph{entry} of $(\fq,\fq')$ records, for each family, the maps $u\mapsto
R^U_\fq[u](\varphi_{\fq'})$, $u\mapsto R^U_\fq[u]|_{G_v}$ for the old places $v$ and the primes $v$ of
$I$, and $u\mapsto R^U_\fq[u]|_E$; further the values at $\varphi_{\fq'}$ of $\chi_{\rm base}$, of the
reference character and of the reference cocycle, and the untwisted action of $\varphi_{\fq'}$ on
$M_2$. The \emph{table} of $x$ assigns to each ordered pair of positions of $I\sqcup P$ the entry of
their primes.

\begin{lemma}\label{lem:table-transport}
Fix a low datum $d$ and $m$, and let a shape with inactive set $I$ be given.
\begin{enumerate}[label=(\alph*)]
\item The tables of the admissible tuples of the shape form a finite set of at most
  $C^{(1+\card I)^2}$ elements, where $C$ depends only on $d$ and $m$.
\item Suppose that every record of the shape splits in $K'_m$, and let $x,x'$ be admissible tuples with
  one table. Then $F_d(\chi_x,H)=F_d(\chi_{x'},H)$ and $A_T(\chi_x)=A_T(\chi_{x'})$; at every old place
  and every prime of $I$ the allowed local classes for $\chi_x$ and $\chi_{x'}$ agree at every level;
  the strict labels of the level-one representatives for $\chi_x$ and for $\chi_{x'}$ form one set, and
  so do those of the level-two representatives with low column $\nu$; and a level-two representative
  for $\chi_x$ and one for $\chi_{x'}$ with the same strict label are full together.
\end{enumerate}
\end{lemma}
% Lean: Moment.Cube.TableCount (B0199/Moment/Cube/Conditions.lean), Moment.Cube.TableDecidesCounts (B0199/Moment/Cube/LabelConditions.lean), Moment.Cube.sectionEntry, Moment.Cube.Shape.fixedPlaceTable, Moment.Cube.Shape.table (B0199/Moment/Cube/Records.lean), Moment.Cube.tableCount_of (B0199/Moment/Cube/TableCount.lean), Moment.Cube.tableDecidesCounts_of_column (B0199/Moment/Cube/TableDecides.lean), Moment.Cube.Shape.transferOne, Moment.Cube.Shape.labelSet_one_subset, Moment.Cube.Shape.allowedCount_eq (B0199/Moment/Cube/LevelOneTransfer.lean), Moment.Cube.Shape.transferTwo (B0199/Moment/Cube/LevelTwoTransfer.lean), Moment.Cube.Shape.transferTwo_mem, Moment.Cube.Shape.fullCount_eq, Moment.Cube.Shape.columnLabels_subset, Moment.Cube.Shape.isFull_of_strictLabel (B0199/Moment/Cube/LevelTwoCounts.lean), Moment.Cube.Shape.localAllowed_eq_of_table (B0199/Moment/Cube/TableAgreement.lean), Moment.Assembly.strictLabelFactsP (B0199/Moment/Assembly.lean)

\begin{proof}
(a) An entry consists of pair data (the five values at $\varphi_{\fq'}$, the two character values, the
value of the reference cocycle and the action on $M_2$), which lie in a set of size $A$ depending only
on $d$, and row data (the local restrictions and the values on $E$), which depend only on the source
prime and are fixed by the shape for an inactive source. For an active source the row data are, for
each family, a map from $U$ to the finitely many locally constant cocycles on $G_v$ at the old places,
a map $U\to U$ for each prime $\mathfrak r$ of $I$ (the value at $\varphi_{\mathfrak r}$, which determines
the restriction to $G_{\mathfrak r}$ as $R^U_\fq[u]$ vanishes on $I_{\mathfrak r}$) and a map $U\to U^E$;
as $\card E\le C(1+\card I)$ there are at most $A_1^{1+\card I}$ of them. A table is determined by the
pair data of the $(\card I+m)^2$ ordered pairs and the row data of the $m$ active sources, so there are
at most $A^{(\card I+m)^2}A_1^{m(1+\card I)}\le C^{(1+\card I)^2}$ tables.

(b) Write $\chi=\chi_x$ and $\chi'=\chi_{x'}$. The scalar entries and the values of $\chi_{\rm base}$ show that
$\chi$ and $\chi'$ agree on $G_v$ at the old places and the primes of $I$, and that $\chi$ at
$\varphi_{x_s}$ equals $\chi'$ at $\varphi_{x'_s}$ for every position. So the twisted actions, and with
them the allowed local classes, agree at the old places and the primes of $I$ at every level, and
$A_T(\chi)=A_T(\chi')$ will follow from the bijection on level-one representatives constructed now.

Level one. A level-one representative $\theta$ for $\chi$ is a cocycle for the untwisted action on $M_1$. Its value at $\tau_\fq$ for a position prime $\fq$ is fixed by $\varphi_\fq$, so
$\theta=\theta_0+\sum R^{M}_{\fq}(\theta(\tau_\fq))$, the sum over the primes $\fq$ of the positions of
$I\sqcup P$, with an unramified remainder $\theta_0$ that vanishes on inertia at every prime off $S'$.
Put $\theta'=\theta_0+\sum R^M_{\fq'}(\theta(\tau_\fq))$, where $\fq'$ is the prime of the same position
for $x'$. It is a locally constant cocycle with the same tame values at the positions, and by the table
its restrictions at the old places and the primes of $I$ and its values on $E$ are those of $\theta$.
At an active prime $\fq'$ the record splits in $K'_m$, so the unramified remainder vanishes at the
selected Frobenius and the untwisted action of that Frobenius is trivial on $M_2$; the Frobenius and tame
values of $\theta'$ therefore satisfy the same local coboundary test as those of $\theta$ at $\fq$. At a
prime of $x$ that is not a prime of $x'$ the cocycle $\theta'$ is unramified, and the no-root condition
of \cref{def:conditions} makes its restriction the coboundary of a rational point. So $\theta'$ is a
level-one representative for $\chi'$ with the strict label of $\theta$, and the construction from $x'$
back to $x$ inverts it. This gives the equality of the level-one label sets and of $A_T$.

Level two. A level-two representative $\theta$ with low column $\nu$ is determined by its
extended cocycle $z_\theta$ of \cref{sec:first}, with values in $\Mt$ and scalar coordinate
$\chi-\chi_*$. The same decomposition with the families $R^{\Mt}$, transported to $x'$ and lifted back to
level two, gives a level-two representative $\theta'$ for $\chi'$ with low column $\nu$ and the strict
label of $\theta$, by the same three local checks, and the construction is reversible; so the label sets
agree. Fullness depends only on the labels $s_\fq$ at the large primes, which are determined by the tame
values in the strict label and the inertia values of the character ($\gamma_s$ at the active positions,
equal by the table at the primes of $I$); so two representatives with one strict label are full
together, and as the label is injective on them, $F_d(\chi,H)=F_d(\chi',H)$.
\end{proof}

The level-one label of a position with coefficient $\gamma$ and level-two value $w$ is the
class of $y$ modulo $\lambda$ for $w=(Z^{\rep\gamma}-1)y$. A level-two label $\ell$ is
\emph{first eligible} if each prefix position $i$ has the least cell among the positions of
$I\sqcup P$ that are large, split in $K'_m$, of level-one label zero and in window $i$, and
$(A,B)$ is the pair of large split positions in the two last windows with
$b_T(\text{label of }A,\text{label of }B)\ne0$ for which $A$ has least cell and, given $A$, $B$
has least cell. For $\chi\in\Good_m$ and a full level-two representative $\tau$ for $\chi$ with
low column $\nu$ there is exactly one shape with the given $H,R$, table, label $\ell$ and
admissible tuple $x$ with $\chi_x=\chi$, $\ell$ the label of $\tau$ and $\ell$ first eligible.
Existence uses that $\Good_m$ supplies every level-one label in every window and that
$b_T\ne0$ (\cref{lem:residue-sign}(c)); the base character is $\chi$ minus the active sections,
and $\ell$ determines the choices.

A \emph{specification} is a table, a level-two label $\ell$ and a list of level-$(m-1)$ labels.
A tuple $x$ \emph{satisfies} it if $x$ is admissible, all records split in $K'_m$, the table of
$x$ is the given one, $\chi_x$ lies in the sample for $S'$ at $H$ and passes both regularity
tests of \cref{lem:regular-grid} (low fields and fields of level $m$), $\ell$ is first eligible,
$0<F_d(\chi_x)\le R$, $A_T(\chi_x)\le R$, the list is nonempty, and some full level-two
representative $\tau$ for $\chi_x$ with low column $\nu$ and label $\ell$ has, for each
listed label, a representative of level $m-1$ with that label reducing to $\tau$.

\subsection{Expansion of the lift indicator}\label{sec:cube-expansion}

By the unique first eligible choice, the sum over
$L_{m-1}(d,R,H)\cap\{\chi\in\Good_m\}$ is a sum over finitely many triples $j$ (shape, table,
label $\ell$) and admissible tuples $x$ of the phase of the representative with label $\ell$,
restricted to the tuples satisfying every condition of a specification except the list, whose
representative lifts to level $m-1$, and with $\chi_x\in\Good_m$. For fixed $j$ the table fixes the
local twist at every old and inactive place, so the strict labels of the level-$(m-1)$ lifts at all
tuples of $j$ lie in one set $T_j$ with $\card T_j\le B^{1+\card I}$ for an integer $B\ge1$ depending
only on $d$ and $m$; so
$\card T_j\le p^{D_j}$ with $D_j=B(1+\card I)$. At a tuple the number $n$ of realised labels is $0$ or
$p^i$, and $i\le D_j$. Since one factor vanishes when $n=p^i$,
\[
  \one_{n>0}=1-\prod_{i=0}^{D_j}\Bigl(1-\frac n{p^i}\Bigr),
\]
and expanding $n^k$ as the number of ordered lists, repetitions allowed, of $k$ realised labels gives
$\one_{n>0}=\sum_f w(f)\one[\text{every label of }f\text{ is realised}]$ over the maps
$f\colon\{0,\dots,D_j\}\to T_j\sqcup\{\varnothing\}$ other than the everywhere-empty map, with
$w(f)=-\prod_{f(i)\ne\varnothing}(-p^{-i})$; the everywhere-empty map cancels against $1$. Hence the
restricted sum equals $\sum_j\sum_fw(f)$ times the sum of $e(\rep a\Phi_m)$ over the tuples
satisfying the specification (table, $\ell$, list of $f$), up to the tuples with
$\chi_x\notin\Good_m$.

The candidates of a record of cell $k$ are listed once each on a padded axis of length
$\max(1,\lceil2[F:\Q]Z_0\theta^{k+1}\rceil)$, other entries being empty, and the phase term
on the product of the $m$ axes is zero off the specified tuples. Since $\lvert w(f)\rvert\le1$, the coefficients of $j$ have total size
at most $(\card T_j+1)^{D_j+1}$, and $\card I\le C(1+b)$ by regularity, so this is at most
$\exp(C(1+b)^2)$. The number of pairs (table, label) of a shape is at most
$C^{(1+\card I)^2+1+\card I}\le\exp(C(1+b)^3)$ by \cref{lem:table-transport}(a). The sum of the padded
volumes over the shapes is at most $C(Cb)^mH\exp(Cb^3)$: the padded length of a cell is a bounded
multiple of the norms in it, the base character has support of product at most $H$ divided by the active
norms, so these norms cancel, the fibres of characters with given support and inertia values are bounded
(\cref{lem:support-weights}), and the grid decomposition of \cref{lem:regular-grid} bounds the
choices of the $m$ cells. As $H\le s(H)$, the first step follows for the coefficients.

The tuples with $\chi_x\notin\Good_m$ are counted after recombining the identity. A character outside $\Good_m$ arises from at most
$(Cb)^{m}p^mR$ pairs $(j,x)$: the active primes lie in its support, which has at most $Cb$
elements, the coefficients lie in $\Fp^P$, and the label is that of one of at most $R$ full
representatives. By the first-moment bounds, at most $Cs(H)b^{-m-1}$ characters of the sample
lie outside $\Good_m$, so this error is $O(s(H)/b)=o(s(H))$. This proves the first step.

\subsection{The missing corner}\label{sec:cube-corner}

\begin{lemma}\label{lem:missing-corner}
Let $m\ge3$ and let a shape with a specification be given. Let $x,y$ be points of the padded prefix
axes with $x_i\ne y_i$ for every $i$, and let $a\ne r$ and $b'\ne s'$ be entries of the padded axes of
$A$ and $B$. If at every vertex of the cube with corners $(x,a,b')$ and $(y,r,s')$ other than
$(x,a,b')$ all entries are primes and the resulting tuple satisfies the specification, then the same
holds at $(x,a,b')$.
\end{lemma}
% Lean: Moment.Cube.MissingCornerClosureP (B0199/Moment/Cube/Conditions.lean), Moment.Cube.Shape.SatisfiesFixed, Moment.Cube.Shape.specifiedFixed (B0199/Moment/Cube/Records.lean), Moment.Assembly.missingCornerClosureP (B0199/Moment/Assembly.lean), Moment.Cube.missingCornerClosureP_of, Moment.Cube.Shape.lifts_top, Moment.Cube.Shape.satisfiesFixed_top (B0199/Moment/Cube/MissingCorner.lean), Moment.Cube.Shape.lift_top (B0199/Moment/Cube/MissingCornerLifts.lean), Moment.Cube.Shape.regular_level_top, Moment.Cube.Shape.regular_low_top (B0199/Moment/Cube/MissingCornerRegular.lean), Moment.Cube.missingCorner_cocycle (B0199/Moment/Cube/MissingCornerCocycle.lean), Moment.Algebra.BoxDivisibilityCore, Moment.Algebra.DefectDivisibility (B0199/Moment/Algebra/Conditions.lean), Moment.Algebra.boxDivisibilityCore, Moment.Algebra.defectDivisibility (B0199/Moment/Algebra/Divisibility.lean)

\begin{proof}
Reverse the axes so that the vertex $(x,a,b')$ becomes the last: there are tuples $t_0,t_1$ on the
positions, and the vertices are $t_\varepsilon(s)=t_{\varepsilon_s}(s)$ for $\varepsilon\in\{0,1\}^P$;
all $t_\varepsilon$ with $\varepsilon\ne\mathbf1$ satisfy the specification, and we show that
$t_{\mathbf1}=t_1$ does. Every entry of $t_1$ occurs at some vertex $\varepsilon\ne\mathbf1$, so it is a
prime, and as each candidate occupies one entry, $t_0(s)\ne t_1(s)$ for all $s$. Every entry of the
table and every condition of admissibility involves at most two positions, and since $m\ge3$ some
vertex $\varepsilon\ne\mathbf1$ agrees with $t_1$ on any two given positions; so $t_1$ is admissible
and has the specified table.

Regularity, for every $H$. The test of level $m$ depends on the support only through the common primes
of $I$ and the cells and splitting patterns of the active primes, fixed by the records; so it passes
from the vertex $\mathbf0$ to $t_1$. For the low test compare $t_1$ with the vertex $\varepsilon_1$ that
differs from $\mathbf1$ only at the prefix position $1$: every prime of the support of $\chi_{t_1}$ other
than $t_1(1)$ is a prime of the support at $\varepsilon_1$, with the same cell, and the level of $t_1(1)$
lies in $[b^{0.35},b^{0.45})$ and is at least $8\log b$, hence in neither low interval $[0.15b,0.25b)$,
$[0.6b,0.7b)$ (here $b>1$, as the windows of a first eligible label are nonempty); so the low test passes
from $\varepsilon_1$. Membership in the sample follows from the test of level $m$ and $\chi_{t_1}\ne0$.
First eligibility and the list do not depend on the tuple, and the conditions on $F_d$ and $A_T$ pass
from $\mathbf0$ by \cref{lem:table-transport}(b).

Lifts. Choose at each $\varepsilon\ne\mathbf1$ the level-two representative
$\tau_\varepsilon$ and, for a listed label $\ell'$, a level-$(m-1)$ representative
$c_\varepsilon$ with label $\ell'$ reducing to $\tau_\varepsilon$. For a function $X$ on the
cube put $\partial_JX=\sum_{K\subseteq J}(-1)^{\card J-\card K}X(\mathbf1_K)$, lift the
values of the $c_\varepsilon$ to $C_\varepsilon(g)\in T$ by a fixed set-theoretic section of
$T\to M_{m-1}$, put $C_{\mathbf1}(g)=C(\mathbf1)(g)-\partial_PC(g)$ for any value $C(\mathbf1)(g)$, so
that $\partial_PC=0$ in $T$, let $c_{\mathbf1}$ be its reduction, and define $\tau_{\mathbf1}$ by
$\partial_P\tau=0$. With $\eta_s=\gamma_s(\sigma_{t_1(s)}-\sigma_{t_0(s)})$ the twist at $\varepsilon$ is
$g\mapsto A_g\prod_{s:\varepsilon_s=1}(1+\lambda w_s)$, where $A_g$ is the twist at
$\mathbf0$ and $w_s\in\Z[Z]$ satisfies $1+\lambda w_s=Z^{\rep{\eta_s(g)}}$. Expanding the product,
\[
  \partial_J\bigl(A_g\textstyle\prod_{s\in\varepsilon}(1+\lambda w_s)X\bigr)
  =\sum_{K\cup K'=J}A_g\lambda^{\card K}\Bigl(\prod_{s\in K}w_s\Bigr)\partial_{K'}X .
\]
By induction on $J$ and on the power, $\partial_JC(g)\in\lambda^{\card J}T$ for $\card J\le m-1$.
All vertices reduce to $\nu$ modulo $\lambda$. If $\partial_JC\in\lambda^jT$ with $1\le j<\card J$,
the formula shows that $\lambda^{-j}\partial_JC$ modulo $\lambda$ satisfies the untwisted cocycle law,
since the terms with $K'\subsetneq J$ or $K\ne\varnothing$ carry more than $j$ factors $\lambda$ and
involve only vertices already specified. It vanishes on $E$, where the labels agree, and on inertia at
$\fq\notin S'\cup I$, since $c_\varepsilon(\tau_\fq)$ depends on at most one coordinate and
$\card J\ge2$; so it is zero by separation. In particular $\partial_{P\setminus\{s\}}c=0$ in
$M_{m-1}$ for each $s$. As $\partial_PC=0$, the top difference of the crossed-law defects lies in
$\lambda^mT$ and the defects at the other vertices in $\lambda^{m-1}T$, so $c_{\mathbf1}$ is a
cocycle for $\chi_{t_1}$ with values in $M_{m-1}$, locally constant as the section is fixed.

Local conditions. At old and inactive places all $c_\varepsilon$, $\varepsilon\ne\mathbf1$, have
one restriction, the label, so $c_{\mathbf1}$ has it too, and the allowed classes agree with
those at $\mathbf0$ by \cref{lem:table-transport}(b). At an active prime $t_1(s_0)$ the vertices with
$\varepsilon_{s_0}=1$ agree on its decomposition group: their restrictions are local coboundary points
with equal tame values, which differ by an element of $\lambda^{m-2}T$ as $Z^{\rep\gamma}-1$ is $\lambda$
times a unit, and at a split prime the local action minus the identity maps $T$ into $\lambda T$. The
twist of $\chi_{t_1}$ agrees with theirs there by the table, and $\partial_Pc=0$,
$\partial_{P\setminus\{s_0\}}c=0$ give the same restriction for $c_{\mathbf1}$. At a remaining prime $\fq\notin S'\cup I$ let $s_0$ be
the position with $t_0(s_0)=\fq$ if there is one, and any position otherwise; the vertices
$\varepsilon\ne\mathbf1$ with $\varepsilon_{s_0}=1$ vanish on inertia at $\fq$, so by the same two
identities $c_{\mathbf1}$ does. As $g_{\chi}(\varphi)-1$, $\chi=\chi_{t_1}$, is invertible for a
Frobenius $\varphi$ by the no-root condition of \cref{def:conditions}, the restriction is the
coboundary of a rational point. The same two identities give the label $\ell'$ of $c_{\mathbf1}$, and
reduction commutes with $\partial$, so $c_{\mathbf1}$ reduces to $\tau_{\mathbf1}$. The latter has
low column $\nu$, because $\partial_P$ of a constant vanishes, and label $\ell$; it is full by
\cref{lem:table-transport}(b), since the vertex $\mathbf0$ has the same table.
\end{proof}

\subsection{The prefix cocycle}\label{sec:cube-prefix}

For prefix tuples $t_0,t_1$ with $t_0(i)\ne t_1(i)$ for all $i$ and differences $\eta_i$, let $D_g$, for
$g\in G$, act on functions $X$ from subsets of $\{1,\dots,t\}$ to $M_1$ by
$(D_gX)(J)=\sum_{K\subseteq J}\prod_{i\in K}\eta_i(g)\,\rho(g)X(J\setminus K)$, that is by
$\rho(g)\prod_i(1+\eta_i(g)X_i)$ with square-zero variables $X_i$. The \emph{prefix problem} asks
for a locally constant $f$ with $f(gh)=f(g)+D_gf(h)$, $f(g)(\varnothing)=\nu(g)$, $f(g)(J)=0$ for
$g\in E$ and $J\ne\varnothing$, $f=0$ on inertia at every $\fq\notin S'$ different from the prefix
primes, and $f(\tau_\fq)(J)=0$ for $J\ne\varnothing$ at each prefix prime $\fq$. Its field $K_f$
is the fixed field of the elements that fix the residual field and satisfy $\eta_i(g)=0$ for all
$i$ and $f(g)=0$.

\begin{lemma}\label{lem:prefix}
Let $m\ge3$ and let a shape with a specification be given. Let $t_0,t_1$ be prefix tuples with
$t_0(i)\ne t_1(i)$ for every $i$, and let $A,B$ be primes such that for every $\varepsilon\in\{0,1\}^t$
the tuple with prefix entries $t_{\varepsilon_i}(i)$ and endpoints $A,B$ satisfies the specification.
Then the prefix problem for the pairs $(t_0(i),t_1(i))$ and the differences
$\eta_i=\gamma_i(\sigma_{t_1(i)}-\sigma_{t_0(i)})$ has exactly one solution, and $A$ and $B$ split in the
field of every solution.
\end{lemma}
% Lean: Moment.Cube.PrefixControlP (B0199/Moment/Cube/Conditions.lean), Moment.prefixActionP, Moment.PrefixProblemP, Moment.prefixFieldP (B0199/Moment/Defs.lean), Moment.Cube.prefixTuple (B0199/Moment/Cube/Records.lean), Moment.Assembly.prefixControlP (B0199/Moment/Assembly.lean), Moment.Cube.prefixProblem_exists (B0199/Moment/Cube/PrefixExistence.lean), Moment.Cube.prefixProblem_unique (B0199/Moment/Cube/PrefixUniqueness.lean), Moment.Cube.prefixControlP_of (B0199/Moment/Cube/PrefixControl.lean), Moment.Algebra.PrefixUniquenessAbstract (B0199/Moment/Algebra/Conditions.lean)

\begin{proof}
The vertices are indexed by $\varepsilon\in\{0,1\}^t$. Existence. Take at each vertex a
level-$(m-1)$ representative $c_\varepsilon$ with the first listed label, reducing to a level-two
representative with label $\ell$, and put $f(g)(J)=\lambda^{-\card J}\partial_JC(g)\bmod\lambda$.
Divisibility holds as in the proof of \cref{lem:missing-corner}, since $\card J\le t<m-1$, and reducing
the product formula modulo $\lambda$ gives the law of $D_g$, with $\eta_i(g)$ the reduction of $w_i(1)$.
The coefficient at $\varnothing$ is $\nu$, and on $E$ the labels agree. At a prime off $S'$ other than
the prefix primes the $c_\varepsilon$ agree on inertia (by the labels at inactive primes, by the
agreement proved below at $A$ and $B$, and as they vanish elsewhere), and $\nu$ vanishes on inertia, so $f=0$ there. At a prefix prime
$\fq=t_\mu(i)$, $c_\varepsilon(\tau_\fq)$ is $0$ if $\varepsilon_i\ne\mu$ and otherwise the label value,
which lies in $\lambda^2M_{m-1}$ as its level-one label is zero by first eligibility and $\nu$ vanishes on
inertia; so the first divided difference vanishes at $\tau_\fq$, and the higher ones because only the
coordinate $i$ varies.

Uniqueness. If two solutions first differ in degree $J$, their difference in that degree is a
cocycle for $\rho$ with values in $M_1$, since the lower terms of the law cancel; it vanishes on
$E$, on inertia off $S'\cup I$ and the prefix primes, and at the prefix tame generators, hence on
all inertia off $S'\cup I$, and it is zero by separation.

Splitting. The tables agree at all vertices, so the scalar sections at $t_0(i)$ and $t_1(i)$
agree on the decomposition group of $A$ and $\eta_i$ vanishes there. Then all vertices have the
same twist on that group and the same tame value at $A$; as $A$ splits in the residual field, the
argument for active primes in the proof of \cref{lem:missing-corner} shows that all $c_\varepsilon$
agree with $c_{\mathbf0}$ on that group, and $\nu$ vanishes on it. Thus every divided difference of
positive degree vanishes on the decomposition group, so does $f$, and $A$ splits in $K_f$. The same
holds for $B$.
\end{proof}

\section{The two endpoint contributions}\label{sec:ends}

% The two endpoint contributions

We prove \cref{lem:endpoint}: we interpolate the cube integrally, subtract a global primitive and
evaluate the rest place by place.

\subsection{Control conditions and the endpoint lemma}\label{sec:ends-identity}

Fix the datum $d$ of \cref{prop:cancellation}, with $T$, $M_j$, $b_T$, $\epsilon_T$, $S'$
and the low column as in \cref{sec:cube}, and the level pairing $\langle x,y\rangle$ of
\cref{prop:phase} on $M_{m+1}$. For its values killed by $p$ we write
$\res_p(\langle x,y\rangle)\in\Fp$, where $\res_p(\iota(u+\Zp))=pu\bmod p$; thus
$\langle x,y\rangle=\zeta_p^{\res_p(\langle x,y\rangle)}$. Let $m\ge3$ with $(-1)^m=\epsilon_T$, put
$t=m-2$, and let the positions be $P\sqcup\{A,B\}$ with $P=\{1,\dots,t\}$. A corner is a map
$\varepsilon$ from the positions to $\{0,1\}$, and $\abs\varepsilon$ is the number of positions with
value $1$.

Take a shape with base character $\chi_{\rm base}$ and a specification, and two tuples $x^0,x^1$ of
primes on the positions, as in \cref{sec:cube}, with $x^0_s\ne x^1_s$ for every position $s$, such that
every corner tuple $x^\varepsilon=(x^{\varepsilon(s)}_s)_s$ satisfies the specification. Write
$\fq_s^\nu=x^\nu_s$, $\varphi_\fq$ and $\tau_\fq$ for the chosen Frobenius and normalised tame generator at
a prime $\fq$, $\chi_\varepsilon$ for the twisting character at $x^\varepsilon$ and $\tau_\varepsilon$
for its level-two labelled representative with the specified column, and $\gamma_s\in\Fp^\times$,
$\eta_s=\gamma_s(\sigma_{\fq_s^1}-\sigma_{\fq_s^0})$ and $\ell_s\in M_1$ for the scalars, the
differences of section scalars and the level-one labels of the specification, so that
\[
\chi_{\mathbf0}=\chi_{\rm base}+\sum_s\gamma_s\sigma_{\fq_s^0},\qquad
\chi_\varepsilon=\chi_{\mathbf0}+\sum_{\varepsilon(s)=1}\eta_s,
\]
$\ell_i=0$ for $i\in P$ and $b_T(\ell_A,\ell_B)\ne0$.

Let $\cW$ be the set of maps $X\colon\{J\subseteq P\}\to M_1$, written $X=\sum_JX_J\xi^J$ in square-zero
variables $\xi_i$, so that $X_\varnothing$ is the coefficient of $\xi^\varnothing=1$. For $g\in G$ let
$D_g=g\prod_i(1+\eta_i(g)\xi_i)$ be the operator of \cref{sec:cube-prefix}, written in the variables
$\xi_i$, and put
\[
[X,Y]=\sum_{J\subseteq P}(-1)^{\abs{P\setminus J}}\,b_T(X_J,Y_{P\setminus J}),\qquad
\Xip\bigl((a,X,r),(a',Y,r')\bigr)=ar'+a'r+[X,Y]
\]
on $\cW$ and on triples in $\Fp\times \cW\times\Fp$. Put $z_A=(0,\rep{\gamma_A}\ell_A\xi^\varnothing,-\gamma_A)$
and $z_B=(0,\rep{\gamma_B}\ell_B\xi^\varnothing,-\gamma_B)$.

A \emph{control} consists of maps $f,Y,Z',W\colon G\to \cW$ and $\alpha,\alpha',u,v'\colon G\to\Fp$;
put $Z_A(g)=(\alpha(g),Y(g)-u(g)f(g),-u(g))$ and $Z_B(g)=(\alpha'(g),Z'(g)-v'(g)f(g),-v'(g))$. It
satisfies the \emph{control conditions} if, with $E$ the separating set of the shape:
\begin{enumerate}[label=(K\arabic*)]
\item $f$ solves the prefix problem of \cref{sec:cube-prefix} for the pairs $(\fq_i^0,\fq_i^1)_{i\in P}$
and the differences $\eta_i$;
\item $u$ and $v'$ are homomorphisms, $Y(gh)=Y(g)+D_gY(h)+u(g)D_gf(h)$, the same with $Z',v'$, and
\[
\alpha(gh)=\alpha(g)+\cycb(g)\alpha(h)-[f(g),D_gY(h)-u(h)D_gf(h)]+\tfrac12u(h)[f(g),f(g)],
\]
the same with $\alpha',Z',v'$;
\item $u=\eta_A$ and $v'=\eta_B$, and $\alpha,\alpha',Y,Z'$ are locally constant;
\item $Z_A$ and $Z_B$ vanish on $E$ and on $G_v$ for every place $v$ that is old for $S'$, inactive
or a prefix prime;
\item $Z_A=0$ on $I_\fq$ for $\fq\notin S'$ with $\fq\ne\fq_A^0,\fq_A^1$, and $Z_B=0$ on $I_\fq$ for
$\fq\notin S'$ with $\fq\ne\fq_B^0,\fq_B^1$;
\item $Z_A(\tau_{\fq_A^\nu})=(-1)^{\nu+1}z_A$ and $Z_B(\tau_{\fq_B^\nu})=(-1)^{\nu+1}z_B$ for
$\nu=0,1$.
\end{enumerate}
$W$ is unconstrained; controls are constructed in \cref{sec:cancel}.

\begin{lemma}\label{lem:endpoint}
In the situation above, let a control satisfy (K1)--(K6), and let $c\in\Fp^\times$ and a homomorphism
$F_0\colon H_{\rm rel}\to\Q/\Z$ satisfy the evaluation rule of \cref{prop:phase}(a) with $c$ in place of
$\cst$. Let $\Phi_m(\tau_\varepsilon)$ be the phase for $\chi_\varepsilon$ at level $m$ computed with
$F_0$. Then in $\Q/\Z$
\begin{equation}\label{eq:endpoint}
\sum_{\varepsilon}(-1)^{m-\abs\varepsilon}\,\Phi_m(\tau_\varepsilon)
=\frac1p\Bigl[-2c\bigl(\Xip(Z_A(\varphi_{\fq_B^1}),z_B)-\Xip(Z_A(\varphi_{\fq_B^0}),z_B)\bigr)\Bigr],
\end{equation}
where the bracket is the representative in $\{0,\dots,p-1\}$.
\end{lemma}
% Lean: Moment.Cube.CubePhaseP (B0199/Moment/Cube/Conditions.lean), Moment.Cube.ControlData.ZA, Moment.Cube.ControlData.ZB, Moment.Cube.ControlLaws, Moment.Cube.IsControlP, Moment.Cube.c₀, Moment.Cube.torsionValue, Moment.Cube.residueForm, Moment.Cube.prefixForm, Moment.Cube.xiForm (B0199/Moment/Cube/Defs.lean), Moment.Cube.cornerSign, Moment.Cube.Shape.cubeZB, Moment.Cube.Shape.IsCubeControl (B0199/Moment/Cube/Records.lean), Moment.Assembly.cubePhaseP, Moment.Assembly.localEntriesControlP (B0199/Moment/Assembly.lean), Moment.Cube.cube_phase_of_entries (B0199/Moment/Cube/CubePhaseSum.lean), Moment.Local.LocalEntriesControlP (B0199/Moment/Local/ControlConditions.lean), Moment.Algebra.xiAction, Moment.Algebra.xiForm (B0199/Moment/Algebra/Defs.lean), Moment.Local.dH_eq (B0199/Moment/Local/GlobalIdentity.lean), Moment.Local.jv_local (B0199/Moment/Local/LocalFormula.lean), Moment.Local.frobenius_exponent (B0199/Moment/Local/FrobeniusExponent.lean), Moment.Local.frobSum_period (B0199/Moment/Local/FrobeniusSums.lean)

The pairing $[\,,]$ is symmetric, as exchanging the arguments replaces $J$ by $P\setminus J$ at the
sign $\epsilon_T(-1)^t=1$, and $[D_gX,D_gY]=\cycb(g)[X,Y]$, as $g$ multiplies $b_T$ by $\cycb(g)$ and
the adjoint of multiplication by $1+\eta_i(g)\xi_i$ is multiplication by $1-\eta_i(g)\xi_i$. Hence
$g\cdot(a,X,r)=(\cycb(g)a-[f(g),D_gX]-\tfrac r2[f(g),f(g)],\ D_gX+rf(g),\ r)$ is an action of $G$
on triples which multiplies $\Xip$ by $\cycb$, and (K2) says that $Z_A$ and $Z_B$ are
$1$-cocycles for it.

\subsection{An integral interpolation of the cube}\label{sec:ends-interpolation}

For a map $X$ from corners to $T$ and a set $J$ of positions let
$\partial_JX=\sum_{\varepsilon\le\one_J}(-1)^{\abs J-\abs\varepsilon}X(\varepsilon)$ be the M\"obius
difference of \cref{sec:cube}. Call $X$ \emph{normalised} if $\partial_JX\in\lambda^{\abs J}T$ for
every $J$, and then write $X_J=\lambda^{-\abs J}\partial_JX\bmod\lambda\in M_1$ for its divided
coefficients. By \cref{sec:cube} the specification provides level-$(m-1)$ representatives $c_\varepsilon$ of
$\chi_\varepsilon$ with one common strict label in the specified list, reducing to $\tau_\varepsilon$ and
to the low column; the candidate primes split in $K'_m$, $\eta_{s'}=0$ on $G_{\fq_s^\nu}$ for
$s'\ne s$, $\eta_s(\tau_{\fq_s^\nu})=(-1)^{\nu+1}\gamma_s$, and $c_\varepsilon(\tau_{\fq_s^{\varepsilon(s)}})$
does not depend on $\varepsilon$ and reduces at level two to the class of $(Z^{\rep{\gamma_s}}-1)y$ for a
lift $y$ of $\ell_s$. Lifts from finite quotients of $T$ are chosen by fixed set-theoretic sections, so
that all lifted maps are locally constant.

\paragraph{Divisibility.} Let $\tilde c_\varepsilon(g)\in T$ lift $c_\varepsilon(g)$. The values
$c_\varepsilon(g)$, $g\in E$, do not depend on $\varepsilon$, the strict label being common, and for
$\fq\notin S'$ not inactive and $\abs J\ge2$ some $s\in J$ does not affect $c_\varepsilon(\tau_\fq)$
(any $s\ne s_0$ if $\fq=\fq_{s_0}^\nu$; otherwise $c_\varepsilon(\tau_\fq)=0$). So the divisibility in
the proof of \cref{lem:missing-corner} gives $\partial_J\tilde c(g)\in\lambda^{\abs J}T$ for
$\abs J\le m-1$. The recovery of that proof at the last vertex gives a representative with the chosen
label whose top difference vanishes in $M_{m-1}$; by injectivity of the strict label it is the
existing one, so $\partial_{P\cup\{A,B\}}\tilde c(g)\in\lambda^{m-1}T$.

\paragraph{The interpolation.} Put $\kappa_J(g)=\partial_J\tilde c(g)$ for $\abs J\le m-2$,
$\kappa_{P\cup\{A\}}(g)=\lambda^{m-1}\widetilde{Y(g)_P}$,
$\kappa_{P\cup\{B\}}(g)=\lambda^{m-1}\widetilde{Z'(g)_P}$ with tildes denoting lifts, and
$\kappa_J(g)=0$ for the remaining $J$, namely the full set and the sets missing one prefix position.
Define $C(g)(\varepsilon)=\sum_{J\le\varepsilon}\kappa_J(g)$. By M\"obius inversion $\partial_JC(g)=\kappa_J(g)$,
so $C(g)$ is normalised, its top difference and its differences on the sets missing one prefix
position vanish, and $C(g)(\varepsilon)\equiv\tilde c_\varepsilon(g)\pmod{\lambda^{m-1}T}$ since every
omitted or replaced coefficient lies in $\lambda^{m-1}T$. $C$ is locally constant, as $c$, $Y$, $Z'$ are.

\paragraph{Reading the coefficients.} Let $\mathrm{coeff}(g)_J$ be $f(g)_J$, $Y(g)_{J\cap P}$,
$Z'(g)_{J\cap P}$ or $W(g)_{J\cap P}$ according as $J$ contains neither, only $A$, only $B$ or both of
$A,B$. We claim $C(g)_J=\mathrm{coeff}(g)_J$ whenever $J$ does not contain both $A$ and $B$. For
$\abs J=m-1$ this is the construction. For $\abs J\le m-2$ we argue by induction along subsets. Since
$g_{\chi_\varepsilon}=g_{\chi_{\mathbf0}}\prod_{\varepsilon(s)=1}Z^{\rep{\eta_s(g)}}$ and
$Z^a=1+\lambda w_a(Z)$ with $w_a(1)=a$, the product rule for divided coefficients gives
$C(gh)_J=C(g)_J+\sum_{I\subseteq J}\rep{\prod_{s\in I}\eta_s(g)}\,g\,C(h)_{J\setminus I}$ for
$\abs J<m-1$, because $C(gh)-C(g)-g_\varepsilon C(h)\in\lambda^{m-1}T$; by (K1) and (K2) the control
coefficients obey the same law. If the claim holds on the proper subsets of $J$, the difference
$\theta=C(\cdot)_J-\mathrm{coeff}(\cdot)_J$ is therefore a locally constant cocycle for the residual
action. It vanishes on $E$ by (K1), (K4) and the common values of $c$ there, on $I_\fq$ for $\fq\notin S'$
neither inactive nor a candidate by (K1), (K5) and $c_\varepsilon(I_\fq)=0$, and at every
$\tau_{\fq_s^\nu}$ by (K1), (K6) and the recorded tame values. The separating property of $E$ forces
$\theta=0$. For $J=\varnothing$ both sides are the low column. Since neither (K1)--(K6) nor
\eqref{eq:endpoint} involves $W$, we may replace $W$ by $W(g)_I=C(g)_{I\cup\{A,B\}}$, so that $C(g)_J=\mathrm{coeff}(g)_J$ for every $J$.

Finally $C$, $Z_A$, $Z_B$, the $c_\varepsilon$ and the twisted actions on $M_{m+1}$ are locally
constant, hence constant on the cosets of $\Gal(L/N')$ for a finite Galois extension $N'/F$, which acts
through each $g_\varepsilon$ trivially modulo $\lambda^{m+1}$ and contains $I_\fq$ for every
$\fq\notin S'$ neither inactive nor a candidate: there all the maps of the control and the
$c_\varepsilon$ vanish on $I_\fq$ and $g_\varepsilon$, $D_g$, $\cycb$ are trivial, so by the cocycle laws
$C$, $Z_A$ and $Z_B$ take the same value at $xky$ as at $xy$ for $k\in I_\fq$.

\subsection{The global primitive}\label{sec:ends-primitive}

For every place $v$ we choose in \cref{sec:ends-local} a \emph{normalised local interpolant}: a locally
constant map $C_v$ from $G_v$ to normalised maps from corners to $T$ such that, for every corner,
$C_v(gh)(\varepsilon)-C_v(g)(\varepsilon)-g_\varepsilon C_v(h)(\varepsilon)\in\lambda^{m+1}T$, the
reduction of $C_v(\cdot)(\varepsilon)$ modulo $\lambda^{m+1}$ is allowed for $\chi_\varepsilon$ at $v$,
and $C_v(g)(\varepsilon)\equiv C(g)(\varepsilon)\pmod{\lambda^{m-1}T}$. Then $C(\cdot)(\varepsilon)$
with the local lifts $C_v(\cdot)(\varepsilon)$ is a lift of $c_\varepsilon$ of the kind used in
\cref{prop:phase}: its coboundary $dC(g,h)(\varepsilon)=C(g)(\varepsilon)+g_\varepsilon
C(h)(\varepsilon)-C(gh)(\varepsilon)$ lies in $\lambda^{m-1}T$ because it reduces to the coboundary of
$c_\varepsilon$. \Cref{prop:phase} therefore gives the relative cycle $z_\varepsilon=\pi(\mathbf a_\varepsilon)$ of this
lift $\mathbf a_\varepsilon$ (\cref{sec:phase-relative}), with $F_0(z_\varepsilon)=\Phi_m(\tau_\varepsilon)$
and values in $\mu_p$.

\paragraph{The expansion.} If $X$ and $Y$ are normalised and $X$ takes values in $\lambda^{m-1}T$, then
\[
\sum_\varepsilon(-1)^{m-\abs\varepsilon}\res_p\bigl\langle X(\varepsilon),Y(\varepsilon)\bigr\rangle
=\sum_{\abs J\ge m-1}(-1)^{m-\abs J}\,b_T\bigl(X_J,Y_{J^{\mathrm c}}\bigr),
\]
with $J^{\mathrm c}$ the complement in $P\cup\{A,B\}$. Indeed, write $X(\varepsilon)=\sum_{J\le\varepsilon}
\partial_JX$ and $Y(\varepsilon)=\sum_{K\le\varepsilon}\partial_KY$. The alternating sum over the corners
$\varepsilon\ge\one_{J\cup K}$ annihilates every pair $J,K$ with $J\cup K\ne P\cup\{A,B\}$. For the
remaining pairs an intersection gives total order at least $m+1$, hence zero, and so does a
complementary pair with $\abs J<m-1$, as then $\partial_JX\in\lambda^{m-1}T$ and $\abs K\ge2$. For
complementary pairs move $\lambda^{\abs K}$ from the second argument to the first. Its adjoint is
$(-Z^{-1}\lambda)^{\abs K}$, which gives the sign $(-1)^{\abs K}=(-1)^{m-\abs J}$ on reduction. The map
$\varepsilon\mapsto(gh)_\varepsilon C(k)(\varepsilon)$ is normalised with coefficients
$\sum_{I\subseteq J}\rep{\prod_{s\in I}\eta_s(gh)}\,gh\,C(k)_{J\setminus I}$, equal to $D_{gh}f(k)$ on
the subsets of $P$. The coefficients of $dC(g,h)$ are $\mathrm{coeff}(g)_J$ plus this action of $g$
on $\mathrm{coeff}(h)$ minus $\mathrm{coeff}(gh)_J$. On $P\cup\{A\}$ and $P\cup\{B\}$ they vanish by
(K2); on $I\cup\{A,B\}$ they equal $\mu(g,h)_I$, where
\[
\mu(g,h)=W(g)+D_gW(h)-W(gh)+u(g)D_gZ'(h)+v'(g)D_gY(h)+u(g)v'(g)D_gf(h);
\]
and they vanish in degrees below $m-1$ because $dC(g,h)$ takes values in $\lambda^{m-1}T$. Since
$[X,Y]=b_T(X_P,Y_\varnothing)-\sum_ib_T(X_{P\setminus\{i\}},Y_{\{i\}})$ when $X_J=0$ for $\abs J<t-1$,
the expansion gives
\[
\sum_\varepsilon(-1)^{m-\abs\varepsilon}\res_p\bigl\langle dC(g,h)(\varepsilon),(gh)_\varepsilon
C(k)(\varepsilon)\bigr\rangle=[\mu(g,h),D_{gh}f(k)].
\]

\begin{lemma}\label{lem:h0-identity}
Let $\Lambda$ be a commutative ring in which $2$ is invertible, $\mathcal M$ a $\Lambda$-module and $[\,,]$ a
symmetric $\Lambda$-bilinear form on $\mathcal M$. For $\delta_i=(f_i,Y_i,Z_i,\alpha_i,u_i,v_i)\in\mathcal M^3\times\Lambda^3$
put
\begin{align*}
H_0(\delta_0,\delta_1)={}&-[Z_0,Y_1]-2\alpha_0v_1-[Y_0,f_0]v_1-[Y_0,f_1](v_0+v_1)+[Y_1,f_0](v_0+v_1)\\
&-[Z_0,f_1]u_0+[f_0,f_0]u_0v_1+[f_0,f_1]u_0(v_0+v_1),
\end{align*}
and let $\delta_0*\delta_1$ have entries $f_0+f_1$, $Y_0+Y_1+u_0f_1$, $Z_0+Z_1+v_0f_1$,
$\alpha_0+\alpha_1-[f_0,Y_1-u_1f_1]+\frac12u_1[f_0,f_0]$, $u_0+u_1$ and $v_0+v_1$. Then
\[
H_0(\delta_1,\delta_2)-H_0(\delta_0*\delta_1,\delta_2)+H_0(\delta_0,\delta_1*\delta_2)-H_0(\delta_0,\delta_1)
=[u_0Z_1+v_0Y_1+u_0v_0f_1,f_2].
\]
\end{lemma}
% Lean: Moment.Algebra.CochainIdentity (B0199/Moment/Algebra/Conditions.lean), Moment.Algebra.CochainDatum, Moment.Algebra.merge, Moment.Algebra.H₀ (B0199/Moment/Algebra/Defs.lean), Moment.Algebra.cochainIdentity (B0199/Moment/Algebra/Cochain.lean)

\begin{proof}
Substitute the entries of the two products. The terms in $\alpha_0,\alpha_1$ cancel. The contribution
$u_1v_2[f_0,f_0]$ of the product law, coming from $-2\alpha v_2$ applied to $\frac12u_1[f_0,f_0]$, cancels
the remaining pure $f_0$-square term. Collecting the coefficients of $Z_1$, $Y_1$, $f_1$ against $f_2$
gives $u_0$, $v_0$, $u_0v_0$, respectively. All other terms cancel by the symmetry of $[\,,]$.
\end{proof}

\paragraph{The primitive.} We apply \cref{lem:h0-identity} with $\Lambda=\Fp$, $\mathcal M=\cW$ and the symmetric pairing $[\,,]$. Put
$\delta(g)=(f(g),Y(g),Z'(g),\alpha(g),u(g),v'(g))$ and $\delta(g,h)=(D_gf(h),D_gY(h),D_gZ'(h),
\cycb(g)\alpha(h),u(h),v'(h))$. By (K1) and (K2), $\delta(g)*\delta(g,h)=\delta(gh)$ and
$\delta(g,h)*\delta(gh,k)=\delta(g,hk)$, and $H_0(\delta(g,h),\delta(gh,k))=\cycb(g)H_0(\delta(h),
\delta(h,k))$ because $D_g$ multiplies $[\,,]$ by $\cycb(g)$. Let
\[
H(g,h)=H_0(\delta(g),\delta(g,h))+[W(g),D_gf(h)].
\]
The identity with $\delta_0=\delta(g)$, $\delta_1=\delta(g,h)$, $\delta_2=\delta(gh,k)$, together with
$D_gf(hk)=D_gf(h)+D_{gh}f(k)$, gives
\[
\cycb(g)H(h,k)-H(gh,k)+H(g,hk)-H(g,h)=[\mu(g,h),D_{gh}f(k)].
\]

Thus the signed sum of the global components of the $z_\varepsilon$ is the coboundary of
$(g,h)\mapsto\zeta_p^{H(g,h)}$, a locally constant $2$-cochain. Let $w$
be $\sum_\varepsilon(-1)^{m-\abs\varepsilon}z_\varepsilon$ minus the relative boundary of this
cochain. Then $w$ has global component $0$, $F_0(w)$ is the left side of \eqref{eq:endpoint}, and its
component at $v$ is $\zeta_p^{J_v}$ with
\[
J_v(g,h)=\sum_\varepsilon(-1)^{m-\abs\varepsilon}\res_p\bigl\langle C(g)(\varepsilon)-C_v(g)(\varepsilon),
g_\varepsilon C(h)(\varepsilon)\bigr\rangle-H(g,h)\qquad(g,h\in G_v).
\]

\subsection{Periodic interpolation}\label{sec:ends-periodic}

This subsection supplies the local interpolants at the primes $\fq\notin S'$ prime to $p$, neither
inactive nor candidates. Let $\varphi=\varphi_\fq$ and, by the last paragraph of
\cref{sec:ends-interpolation}, let $U$ be an open normal subgroup of $G$ containing $I_\fq$, fixing $\zeta_p$,
with $C$, $Z_A$, $Z_B$ invariant under right multiplication by $U$, every $\chi_\varepsilon$ trivial on
$U$ and $U$ acting through every $g_\varepsilon$ trivially modulo $\lambda^{m+1}$. With $r_0$ the order of
$\varphi$ in $G/U$ put $N_0=r_0p^{m+1}$, and let $j\colon G\to\{0,\dots,pN_0-1\}$ be locally constant with
$j(\varphi^b)\equiv b$, $j$ additive modulo $pN_0$ on $G_\fq$ and $g\in\varphi^{j(g)}U$ for $g\in G_\fq$. A sum of $N_0$ consecutive powers $\varphi_\varepsilon^{\,i}X$
splits modulo $\lambda^{m+1}$ into $p^{m+1}$ equal blocks, so it vanishes modulo $\lambda^{m+1}$ as
$p^{m+1}T\subseteq\lambda^{m+1}T$.

Put $C_v(g)(\varepsilon)=\sum_{i<j(g)}(\varphi)_\varepsilon^{\,i}C(\varphi)(\varepsilon)$ for
$g\in G_\fq$. By the block argument this is $N_0$-periodic in $j(g)$ modulo $\lambda^{m+1}$, the sums
satisfy $\sum_{i<a+b}=\sum_{i<a}+\varphi_\varepsilon^{\,a}\sum_{i<b}$, and $C_v$ is a normalised local
interpolant; its reduction is unramified, hence allowed by the no-root condition. Let $J_v$ be the
resulting local component. It depends only on $j(g),j(h)$, is $N_0$-periodic in the first, and is a
$2$-cocycle for $\cycb$ because $w$ is a relative cycle with global component $0$. Put
$\omega(a,b)=J_v(\varphi^a,\varphi^b)$, $F(0)=\omega(0,0)$ and $F(n+1)=F(n)-\omega(n,1)$. Induction on
$b$, using the cocycle identity at $(\varphi^a,\varphi^b,\varphi)$, gives
$\omega(a,b)=F(a)+\cycb(\varphi)^aF(b)-F(a+b)$, and
$\sum_{i<pN_0}\omega(n+i,1)=p\sum_{i<N_0}\omega(n+i,1)=0$ gives $F(n+pN_0)=F(n)$. Since
$\cycb(g)=\cycb(\varphi)^{j(g)}$, $J_v$ is the coboundary of the locally constant $F\circ j$.

\subsection{The local remainder}\label{sec:ends-local}

\paragraph{The local formula.} Let $C_v$ be a normalised local interpolant and $W_v(g)_I=C_v(g)_{I\cup\{A,B\}}$.
The coefficients $W(g)_I$ and $W_v(g)_I$ agree for $\abs I<t-1$, both being read off from the level-$(m-1)$
representatives. The expansion applied to $C(g)-C_v(g)$ and $\varepsilon\mapsto g_\varepsilon C(h)(\varepsilon)$, the
formula for $[\,,]$ used above, and cancellation of $[W(g),D_gf(h)]$ against $H$ give, for $g,h\in G_v$,
\begin{align*}
J_v(g,h)={}&-b_T\bigl(Z'(g)_P-C_v(g)_{P\cup\{B\}},\,(D_gY(h)+u(g)D_gf(h))_\varnothing\bigr)\\
&-b_T\bigl(Y(g)_P-C_v(g)_{P\cup\{A\}},\,(D_gZ'(h)+v'(g)D_gf(h))_\varnothing\bigr)
-H_0(\delta(g),\delta(g,h))-[W_v(g),D_gf(h)].
\end{align*}
Every place other than $\fq_B^0,\fq_B^1$ is old for $S'$ or inactive, a prefix prime $\fq_i^\nu$, a first
endpoint $\fq_A^\nu$, or another prime as in \cref{sec:ends-periodic}. At the first two kinds $Z_A=Z_B=0$ on
$G_v$ by (K4); at old and inactive places every $\eta_s$ vanishes on $G_v$ and the $c_\varepsilon$ agree
on $G_v$ by the common strict label; at the last kind $\chi_{\mathbf0}$ and every $\eta_s$ are trivial on
$I_\fq$. At $\fq_A^\nu$ and $\fq_B^\nu$
one has $f=0$ on $G_v$, because both endpoints split in the field of the prefix cocycle (\cref{lem:prefix}), and
$D_g$ is the identity for $g\in G_v$; at $\fq_B^\nu$ also $\alpha=0$ on $I_\fq$ by (K5). Let $E_\fq$ be as in
\cref{sec:phase-relative} and $N=\Nm\fq$. By \cref{lem:tame-invariant}(a), whose hypotheses hold for $\Gamma_\fq$ by \cref{lem:tame-invariant}(c), a locally constant $\Fp$-valued $2$-cocycle for the
trivial action on $G_\fq$, for $\fq\nmid p$ with $\Nm\fq\equiv1\pmod p$, that is inflated from the tame quotient is
the boundary of a locally constant cochain if $E_\fq$ vanishes on it.

\paragraph{Old and inactive places.} Lift the restriction of $c_\varepsilon$, $\varepsilon=\mathbf0$, to $G_v$ twice to an allowed class
modulo $\lambda^{m+1}$ (\cref{sec:columns}) and let $C_v(g)(\varepsilon)$ be a lift of its value at $g$, for
every $\varepsilon$. As the twists $g_\varepsilon$ agree on $G_v$, this is a normalised local interpolant all
of whose nonempty divided coefficients vanish. Since $\alpha,u,Y,\alpha',v',Z'$ vanish on $G_v$, every term of
$H_0(\delta(g),\delta(g,h))$ vanishes, and the local formula gives $J_v=0$.

\paragraph{Other primes.} By \cref{sec:ends-periodic}, $J_v$ is a boundary.

\paragraph{Candidate primes.} Let $\fq=\fq_s^\nu$ and let $\chi^*$ be the twisting character of a corner with
$\varepsilon(s)=\nu$; all of these agree on $G_\fq$. Since $Z^a-1=P_a(Z^{\rep{\gamma_s}}-1)$ with $P_a$
integral and commuting with $\lambda$, the recorded tame value gives $x_0\in V$ with $\lambda x_0\in T$ and
$c_\varepsilon(g)=g_{\chi^*}x_0-x_0\bmod\lambda^{m-1}$ for $g\in G_\fq$ and $\varepsilon(s)=\nu$; division by
$Z^{\rep{\gamma_s}}-1$ costs one level. For $\varepsilon(s)\ne\nu$ the character $\chi_\varepsilon$ is
unramified at $\fq$, and, $\fq$ being split in $K'_m$, there is, as in \cref{sec:ends-periodic}, a
locally constant $j\colon G\to\N$ with $j<p^{m+1}$,
$j(\varphi_\fq)=1$, $j=0$ on $I_\fq$, $j$ additive modulo $p^{m+1}$ on $G_\fq$ and
$g_\varepsilon\equiv Z^{a_\varepsilon j(g)}\pmod{\lambda^{m+3}}$ on $G_\fq$, where
$a_\varepsilon=\rep{\chi_\varepsilon(\varphi_\fq)}$. On the opposite face $\varepsilon(s)\ne\nu$ the exponent
$a_\varepsilon$ is constant, since all other character differences vanish on $G_\fq$. Let
$C_v(g)(\varepsilon)$ be a lift of $g_{\chi^*}x_0-x_0$ modulo $\lambda^{m+1}$ if $\varepsilon(s)=\nu$, and
$\sum_{i<j(g)}Z^{a_\varepsilon i}\Psi_\varepsilon$ otherwise, where $\Psi_\varepsilon$ lifts
$c_\varepsilon(\varphi_\fq)$, with one correction: write the initial top difference at $\varphi_\fq$ as
$\lambda^{m-1}y_0$, which is possible because $\partial_{P\cup\{A,B\}}C(\varphi_\fq)=0$ and
$C\equiv\tilde c\pmod{\lambda^{m-1}T}$, and at one opposite-face corner $\varepsilon_*$ subtract
$(-1)^{m-\abs{\varepsilon_*}}\lambda^{m-1}y_0$ from $\Psi_{\varepsilon_*}$. The values on the selected face
do not depend on $\varepsilon$, so the top difference of $C_v(g)$ is, up to sign, the difference over the
positions other than $s$ on the opposite face; as $a_\varepsilon$ is constant there, it equals
$\sum_{i<j(g)}Z^{a_\varepsilon i}$ applied to the corrected top difference at $\varphi_\fq$, which is zero. Lower
differences have the required divisibility because $C_v$ agrees with $C$ modulo $\lambda^{m-1}$. The sums
satisfy $\sum_{i<a+b}=\sum_{i<a}+Z^{a_\varepsilon a}\sum_{i<b}$, and $\sum_{i<p^{m+1}}Z^{a_\varepsilon i}\Psi
\in\lambda^{m+1}T$. Hence $C_v$ is a normalised local interpolant (on the opposite face its reduction is unramified, an
allowed rational coboundary by the no-root condition); it does not depend on $\varepsilon$ on the selected
face, vanishes at every $\tau_\fq^a$ on the opposite face, is invariant modulo $\lambda^{m+1}$ under the tame
kernel, and its top difference at $\varphi_\fq$ vanishes. So $C_v(\tau_\fq^a)_J=0$ whenever $J$ contains a
position other than $s$, and $C_v(\varphi_\fq)_{\{s\}^{\mathrm c}}=0$. In
each of the three cases below $J_v$ is locally constant, a cocycle for the trivial action ($\cycb=1$ on
$G_\fq$ as $\Nm\fq\equiv1$) and inflated from the tame quotient.

\paragraph{Prefix primes.} With $Z_A=Z_B=0$ on $G_\fq$ the local formula reduces to
$J_v(g,h)=-[W_v(g),D_gf(h)]$. Here $f(\tau_\fq)=0$: one has $f(g)_J=C_v(g)_J$ for $J\subseteq P$; for $\abs J\le1$ these vanish
because $C_v(\tau_\fq)$ takes values in $\lambda^2T$, the prefix label being $0$; for $\abs J\ge2$ they
vanish because $J$ contains a position other than $i$. Likewise $W_v(\tau_\fq^a)=0$, since every set
$I\cup\{A,B\}$ contains $A$. Every term of $E_\fq(J_v)$ has first argument a power of $\tau_\fq$ or second argument $\tau_\fq$,
so $E_\fq(J_v)=0$ and $J_v$ is a boundary.

\paragraph{The first end.} At $\fq=\fq_A^\nu$ we have $f=0$, $D_g=1$ and $v'=\eta_B=0$ on $G_\fq$, so
\[
J_v(g,h)=-b_T\bigl(Z'(g)_P-C_v(g)_{P\cup\{B\}},Y(h)_\varnothing\bigr)
-b_T\bigl(Y(g)_P-C_v(g)_{P\cup\{A\}},Z'(h)_\varnothing\bigr)+[Z'(g),Y(h)].
\]
On $G_\fq$ the maps $Y,Z'$ are homomorphisms by (K2); $Z'=0$ on $I_\fq$ by (K5); $Y(\tau_\fq)=y\xi^\varnothing$ with
$y=\pm\rep{\gamma_A}\ell_A$ by (K6); $C_v(\tau_\fq^a)_{P\cup\{A\}}=C_v(\tau_\fq^a)_{P\cup\{B\}}=0$; and
$C_v(\varphi_\fq)_{P\cup\{B\}}=0$. As $[X,y\xi^\varnothing]=b_T(X_P,y)$, the first term of $E_\fq(J_v)$ is
$-b_T(Z'(\varphi_\fq)_P,y)+b_T(Z'(\varphi_\fq)_P,y)=0$, and the others vanish because
$Y(\tau_\fq^a)_P=0$ and $Z'(\tau_\fq^a)=0$. So $J_v$ is a boundary.

\paragraph{The second end.} At $\fq=\fq_B^\nu$ we have $f=0$, $D_g=1$ and $u=\eta_A=0$ on $G_\fq$, and the
local formula gives the three terms above plus $2\alpha(g)v'(h)$. On $I_\fq$, $Y=0$ and $\alpha=0$; on
$G_\fq$, $Z'$ is a homomorphism with $Z'(\tau_\fq)=\varsigma\rep{\gamma_B}\ell_B\xi^\varnothing$ and
$v'(\tau_\fq)=\varsigma\gamma_B$, where $\varsigma=(-1)^{\nu+1}$, and $C_v(\varphi_\fq)_{P\cup\{A\}}=0$. The
terms of $E_\fq(J_v)$ at $(\tau_\fq^i,\tau_\fq)$ and $(1,\tau_\fq)$ vanish, and
\[
E_\fq(J_v)=-b_T(Y(\varphi_\fq)_P,\varsigma\gamma_B\ell_B)+2\varsigma\gamma_B\alpha(\varphi_\fq)
-N(-1)^t\,b_T(\varsigma\gamma_B\ell_B,Y(\varphi_\fq)_P).
\]
Since $N\equiv1\pmod p$, $b_T(y,x)=\epsilon_Tb_T(x,y)$ and $(-1)^t\epsilon_T=1$, the two transposed
terms are equal, and with $u(\varphi_\fq)=0$ and $f(\varphi_\fq)=0$
\[
E_\fq(J_v)=-2\varsigma\bigl(b_T(Y(\varphi_\fq)_P,\gamma_B\ell_B)-\gamma_B\alpha(\varphi_\fq)\bigr)
=-2\varsigma\,\Xip\bigl(Z_A(\varphi_\fq),z_B\bigr).
\]

\paragraph{Evaluation.} The cycle $w$ has global component $0$, boundaries as local components away
from $\fq_B^0,\fq_B^1$, and at these two primes (outside $S$, prime to $p$, of norm $\equiv1\pmod p$)
$\mu_p$-valued tame-inflated components with relation error $\zeta_p^{e_\nu}$,
$e_\nu=-2(-1)^{\nu+1}\Xip(Z_A(\varphi_{\fq_B^\nu}),z_B)$. The evaluation rule gives
$F_0(w)=\rep{c(e_1+e_0)}/p$ in $\Q/\Z$, which is \eqref{eq:endpoint}.

\section{Frobenius cancellation and the proof of Theorem~A}\label{sec:cancel}

% Frobenius cancellation and the proof of Theorem A

By \cref{sec:cube}, for fixed $d$, $R$ and $m$ the phase sum over $L_{m-1}(d,R,H)\cap\Good_m$ differs by
$o(s(H))$ from a finite combination $\sum_ic_i\sum_{x,a,b'}D_i(x,a,b')$ of specified phases
$D_i$ over padded boxes $\mathcal Q_i\times\mathcal A_i\times\mathcal B_i$, with $\mathcal Q_i$ the
product of the $t=m-2$ prefix axes, and
\begin{equation}\label{eq:cancel-volume}
\sum_i\abs{c_i}\,\card{\mathcal Q_i}\,\card{\mathcal A_i}\,\card{\mathcal B_i}
\le s(H)\exp\bigl(C(1+b)^3\bigr),\qquad b=b(H)=\log\log H,
\end{equation}
while every shape in the combination has at most $C_0(1+b)$ inactive primes. We construct the endpoint
controls of \cref{sec:ends} inside colours, so that \eqref{eq:endpoint} applies, and bound each
normalised box mean $\Ex_{x,a,b'}D(x,a,b')$ by
\begin{equation}\label{eq:cancel-mean}
\exp\bigl(-\exp(b^{0.35})/2^{2t+3}\bigr).
\end{equation}
Throughout,
$e_p(k)=\exp(2\pi i\rep{k}/p)$ for $k\in\Fp$, the frequency is the element $a_0=a\in\Fp^\times$ of \cref{prop:cancellation}, and
\[
w=(-1)^m a_0\,(-2\cst)\in\Fp^\times,
\]
which is nonzero because $p$ is odd and $\cst$ is a unit.

\subsection{Moving fields, colours and controls}\label{sec:cancel-controls}

Fix a shape with its specification (\cref{sec:cube}): prefix axes, the two endpoint axes $\mathcal A$
and $\mathcal B$, the inactive set $I$, the separating set $E$, the strict label and the coefficients
$\gamma_s$, all nonzero since a specified tuple exists. Let $S'$ be the enlarged set of
\cref{lem:sections}. Two points $x,y\in\mathcal Q$ whose entries are primes give prefix tuples
$P_0=(P_0(i))_{1\le i\le t}$ and $P_1=(P_1(i))_{1\le i\le t}$ and the additive characters
$\eta_i=\gamma_i(\sigma_{P_1(i)}-\sigma_{P_0(i)})$. For such a pair choose a solution $f$ of the prefix
problem of \cref{sec:cube} when one exists, and let $K=K(P_0,P_1)$ be the field cut out by $\eta$ and $f$
over the residual field $K_0$ of the lattice. Call the pair \emph{admissible for control}, or a
\emph{control configuration}, when the prefix primes lie outside $S'$, the solution exists, $K/F$ has the
properties of the next paragraph and the triple action of $(\eta,f)$ is distributive and trivial on
$\Gal(L/K)$. For every other pair, including pairs in which a padded entry is not a prime, the endpoint
cutoff below is zero and every cell receives one dummy colour. The prefix lemma (\cref{lem:prefix}) supplies
admissibility whenever the differencing argument requires it.

\paragraph{The moving field.} There are $J\in\N$ and $C>0$, depending only on $d$ and $t$, with the
following properties. For all admissible prefix data, $K/F$ is finite and Galois, contains $K_0$ and
$\mu_p$, has degree $p^{a}[K_0:F]$ with $a\le t+2^tn$, and every inertia group at a prime
$\fq\notin S'$ different from the prefix primes fixes $K$. If $K^\sharp$ is the compositum of a nonempty
family of at most $2^t$ such fields whose prefix primes lie in a set $R_0$ of at most $3t$ primes, then the
group of characters $\Gal(L/K^\sharp)\to\Fp$ unramified outside $S'\cup R_0$ and the quotient of the class group
of $\cO_{K^\sharp}$ by $p$-th powers both have at most $J$ elements, and
$\log\abs{d_{K^\sharp}}\le C\bigl(1+\sum_{\fq\in R_0}\log\Nm\fq\bigr)$. The degree bound counts the $\eta_i$ and the
values of $f$ in the successive quotients of the residual module, each of exponent $p$; $\eta$ and $f$
vanish on the inertia groups named; the discriminant bound is the tower bound at the primes above $p$ and
the tame bound elsewhere. Each prefix extension is a $p$-extension of $K_0$, so every cyclic extension of
degree $p$ of the compositum with the indicated ramification lies, with its conjugates, in the maximal
pro-$p$ extension of $K_0$ with that ramification restriction; Kummer theory bounds its generator rank
uniformly, as at most $3t[K_0:F]$ primes are added, Schreier's inequality passes to the subgroup of the
compositum, and the unramified characters bound the class group modulo $p$-th powers.

\paragraph{Controls.} Call $e$ an endpoint prime for $(P_0,P_1)$ if $e\notin S'$, $e$ is not a
prefix prime and $e$ splits in $K$. Let $\mathfrak A_e$ be the prime of $K$ below the fixed prime of
$L$ above $e$. For a cell of an endpoint axis, the reference prime $e_0$ of $e$ is the first entry of the
padded axis that is an endpoint prime with the same class as $e$ in the class group of $\cO_K$ modulo
$p$-th powers. If $e\ne e_0$ there is $\alpha_e\in K^\times$ with
$(\alpha_e)=\mathfrak A_e\mathfrak A_{e_0}^{-1}\mathfrak b^p$ for an ideal $\mathfrak b$; put
$\alpha_{e_0}=1$. For every prime $\mathfrak w$ of $K$,
\[
\ord_{\mathfrak w}(\alpha_e)\equiv\one_{\mathfrak w=\mathfrak A_e}-\one_{\mathfrak w=\mathfrak A_{e_0}}\pmod p .
\]
For $z$ in the triple module of \cref{sec:ends}, the control
$\vartheta_e=\vartheta_{x,y,e}\colon G\to\Fp\times\cW\times\Fp$ is the transfer from $\Gal(L/K)$ to $G$, along a
transversal and for the triple action of $(\eta,f)$, of the cochain $h\mapsto\Kumm_{\alpha_e}(h)\,z$; the
triple action is trivial on $\Gal(L/K)$. Then $\vartheta_e$ is a locally constant cocycle for the triple
action, and by the congruence, since $e$ and $e_0$ split in $K$, its values at the normalised tame
generators of the endpoint primes $\fq$ are $\vartheta_e(\tau_\fq)=(\one_{\fq=e}-\one_{\fq=e_0})z$; in
particular $\vartheta_{e_0}=0$. It vanishes on inertia at every prime outside $S'$, the prefix primes, $e$
and $e_0$. We use $z=z_A=(0,\rep{\gamma_A}\ell_A\xi^\varnothing,-\gamma_A)$ on $\mathcal A$ and
$z=z_B=(0,\rep{\gamma_B}\ell_B\xi^\varnothing,-\gamma_B)$ on $\mathcal B$, as in \cref{sec:ends}.

\paragraph{Colours.} The colour of $e$ (for $x$, $y$ and the axis) records: the class of
$\mathfrak A_e$ modulo $p$-th powers; the values of $\vartheta_e$ on $E$; at each place of $S'$ and at
infinity where all $\eta_i$ vanish on the decomposition group, the restriction of $\vartheta_e$ to it; the
values of $\vartheta_e$ at Frobenius elements at the inactive primes; and for each prefix position and each of
its two choices, the values of $\vartheta_e$ at the tame generator and at Frobenius there. The old
restrictions range over a finite set by local finiteness of cocycles; let $N_{\rm old}$ be the product, over
the old places, of one plus the number of possible old restrictions for the fixed data. By the construction
of separating sets $\card{E}\le C_s(1+\card I)$. With $X=\card(\Fp\times\cW\times\Fp)$ and
$A'=(J+1)N_{\rm old}$ the number of
colours is at most $A'X^{\card E+\card I+4t}+1$, hence the number of pairs of colours on
$\mathcal A\times\mathcal B$ is at most $\exp(C_1(1+b))$ whenever $\card I\le C_0(1+b)$.

\paragraph{Controls inside a colour.} Let $e,e'$ be endpoint primes of the same colour on one endpoint
axis, with endpoint vector $z$, and $\Delta=\vartheta_{e'}-\vartheta_e$. Equal classes give the same reference
prime, which cancels, so $\Delta$ is the transfer of the Kummer cocycle of an element whose valuation is
congruent modulo $p$ to $1$ at $\mathfrak A_{e'}$, to $-1$ at $\mathfrak A_e$ and to $0$ elsewhere. Hence
$\Delta$ is a locally constant cocycle for the triple action with inertia values $\Delta(\tau_{e'})=z$ and
$\Delta(\tau_e)=-z$, and $\Delta$ vanishes on inertia at every prime outside $S'$ other than $e,e'$.
Suppose moreover that $e,e'$ are the entries at the endpoint position $s$ of two tuples that differ in
every coordinate and span a cube specified at every vertex. In such a cube the table ensures the vanishing
of the prefix character differences at the old and inactive places, so equal colours give equal old
restrictions and $\Delta=0$ on $E$ and on the decomposition groups of the old places. At the inactive
primes $\Delta$ vanishes on inertia and, by equality of the recorded values, at Frobenius; at the prefix
primes equality at the tame generator and at Frobenius gives $\Delta=0$ on the decomposition group. The
common table gives equality on $E$ of the scalar sections, and with it the separation of \cref{sec:cube}
identifies the scalar coordinate of $\Delta$ with $-\eta_s$. These are the control conditions of
\cref{sec:ends}. In
particular, if $x,y$ are apart, $a\ne r$ in $\mathcal A$ and $b'\ne s'$ in $\mathcal B$ have equal colours in
pairs and the cube with corners $(x,a,b')$ and $(y,r,s')$ is specified at every vertex, then the four endpoint
cutoffs hold and \eqref{eq:endpoint} applies with first endpoint control $\vartheta_{x,y,r}-\vartheta_{x,y,a}$.

\subsection{Two differencing steps}\label{sec:cancel-differencing}

For a finite product $\mathcal Q=\prod_{i<l}\mathcal Q_i$ call $x,y\in\mathcal Q$ \emph{apart} if
$x_i\ne y_i$ for every $i$. For $F\colon\mathcal Q\times\mathcal A\times\mathcal B\to\C$ the prefix
derivative is $\partial_{x,y}F(a,b')=\prod_{\varepsilon\in\{0,1\}^l}\mathrm{conj}^{\abs\varepsilon}
F(v_\varepsilon(x,y),a,b')$, where $v_\varepsilon(x,y)$ takes the coordinate $y_i$ where $\varepsilon_i=1$
and $x_i$ otherwise, and $\mathrm{conj}$ is complex conjugation. For $g\colon\mathcal A\times\mathcal B\to\C$
put $\square g(a,r,b',s')=g(a,b')\overline{g(r,b')}\,\overline{g(a,s')}g(r,s')$, and say that $K\ge0$ is a
majorant of $g$ if $\abs{\Ex_{a,b'}u(a)v(b')g(a,b')}\le K$ for all $u,v$ bounded by $1$. Let
$\iota=\sum_i\card{\mathcal Q_i}^{-1}$.

The first step is the coloured cube inequality, in the form with coefficient $1$ proved as
\path{B0198.Sums.coloured_cubes_bound} (B0198/Sums/Cubes.lean, line 102). Let
$D$ be bounded by $1$ and vanish outside a set $\mathcal P$; let $\col(x,y,\cdot)\colon\mathcal A\to\Gamma_1$ and
$\col'(x,y,\cdot)\colon\mathcal B\to\Gamma_2$ be colourings with finite $\Gamma_1,\Gamma_2$; let $H(y,x,a,b')$, $u$ and $v$ be
bounded by $1$. Suppose that for apart $x,y$, $a\ne r$ and $b'\ne s'$ with $\col(x,y,a)=\col(x,y,r)$ and
$\col'(x,y,b')=\col'(x,y,s')$ for which every vertex of the cube with corners $(x,a,b')$ and $(y,r,s')$ other than
$(x,a,b')$ lies in $\mathcal P$, the vertex $(x,a,b')$ lies in $\mathcal P$ as well and
$\square\,\partial_{x,y}D(a,r,b',s')=u(y,x,r,s',a)\,v(y,x,r,s',b')\,H(y,x,a,b')$. Suppose finally that
$K\ge0$ everywhere and that $K(y,x,z)$ is a majorant of $\partial_{x,z}H(y,\cdot)$ whenever $x,y,z$ are
pairwise apart. Then
there is $T_0\ge0$ with
\begin{equation}\label{eq:cancel-cubes}
\abs{\Ex D}^{2^{l+2}}\le\card{(\Gamma_1\times\Gamma_2)}^3\bigl(T_0+\iota+\card{\mathcal A}^{-1}+\card{\mathcal B}^{-1}\bigr),
\qquad
T_0^{2^l}\le\Ex_{y,x,z}K(y,x,z)+\iota .
\end{equation}

We apply this with $l=t$, $D$ the specified phase of one shape, $\mathcal P$ the set of specified
tuples, the colourings of \cref{sec:cancel-controls}, and, for the component restrictions,
\[
H(y,x,a,b')=\one_{G(x,y,a,b')}\,S(x,y,a,b'),\qquad
S(x,y,a,b')=e_p\bigl(w\,\Xip(\vartheta_{x,y,a}(\varphi_{\fq_{b'}}),z_B)\bigr),
\]
where $\vartheta_{x,y,a}$ is the control of the prime at $a$ for $z_A$, $\fq_{b'}$ is the prime at $b'$, $\varphi_{\fq_{b'}}$ its selected Frobenius, and $G(x,y,a,b')$ is the endpoint
cutoff: $x$ and $y$ carry prime tuples forming a control configuration and the primes at $a$ and $b'$ are
endpoint primes for it. The closure hypothesis is the recovery of the missing vertex of
\cref{sec:cube}. For a cube as in the hypothesis, \cref{sec:cancel-controls} supplies the four cutoffs and
controls with $Z_A=\vartheta_{x,y,r}-\vartheta_{x,y,a}$. Since $\Xip$ is additive in its first argument,
\eqref{eq:endpoint} gives
\begin{align*}
\square\,\partial_{x,y}D(a,r,b',s')
&=e_p\Bigl(w\bigl(\Xip(Z_A(\varphi_{\fq_{s'}}),z_B)-\Xip(Z_A(\varphi_{\fq_{b'}}),z_B)\bigr)\Bigr)\\
&=S(x,y,a,b')\overline{S(x,y,r,b')}\,\overline{S(x,y,a,s')}S(x,y,r,s'),
\end{align*}
and the four cutoffs make $S$ equal to $H$ at the four corners. Thus \eqref{eq:cancel-cubes} holds with
$u(y,x,r,s',a)=\overline{H(y,x,a,s')}H(y,x,r,s')$ and $v(y,x,r,s',b')=\overline{H(y,x,r,b')}$.

Suppose now that $\Ex_{y,x,z}K\le e^{-\varpi}$ with $\varpi=\exp(b^{0.35})$
(\cref{sec:cancel-rows,sec:cancel-rectangle}). Every cell lies in its window, whose lower end is at least
$b^{0.35}$, so every padded axis has length at least $\exp(\exp(b^{0.35}))$ and
$\iota+\card{\mathcal A}^{-1}+\card{\mathcal B}^{-1}\le m e^{-\varpi}$. With $\alpha=3m$ and
$\card{(\Gamma_1\times\Gamma_2)}\le e^{\beta}$, $\beta=C_1(1+b)$, taking roots in \eqref{eq:cancel-cubes}
and using $(T_0+\delta)^{\theta}\le T_0^{\theta}+\delta^{\theta}$ for $0\le\theta\le1$ gives
$\abs{\Ex D}\le 2\alpha e^{3\beta}\exp(-\varpi/2^{2t+2})$, which is eventually at most
\eqref{eq:cancel-mean}. If the shape has no specified tuple, the mean is zero.

\subsection{Separation of rows by conjugated inertia}\label{sec:cancel-rows}

Fix pairwise apart $x,z,y\in\mathcal Q$ and write $v_\varepsilon=v_\varepsilon(x,z)$. Call $a\in\mathcal A$
a \emph{row} if for every $\varepsilon$ the tuples at $v_\varepsilon$ and $y$ form a control
configuration for which the prime at $a$ is an endpoint prime, and define the column condition on
$\mathcal B$ in the same way. Unwinding the derivative and the cutoffs,
\begin{equation}\label{eq:cancel-row}
\partial_{x,z}H(y,\cdot)(a,b')=e_p\bigl(\psi_a(\varphi_{\fq_{b'}})\bigr),\qquad
\psi_a(h)=\sum_{\varepsilon}(-1)^{\abs\varepsilon}\,w\,\Xip\bigl(\vartheta_{v_\varepsilon,y,a}(h),z_B\bigr),
\end{equation}
when $a$ is a row and $b'$ a column, and the derivative vanishes otherwise. If there is no row or no column,
the derivative is identically zero. Otherwise the cutoffs give a control configuration at every vertex
of the second prefix cube; distinct cells and injectivity of the padding on primes give the distinctness,
and the candidates of the records the norm condition, required in \cref{lem:row-separation}. Let $K^\sharp$ be the compositum of
the $2^t$ control fields $K(v_\varepsilon,y)$. The triple actions are trivial on $\Gal(L/K^\sharp)$, so each
control restricts to a homomorphism there and $\psi_a$ restricts to a character $\psi_a\colon\Gal(L/K^\sharp)\to\Fp$.

\begin{lemma}\label{lem:row-separation}
Let $m\ge3$, fix a shape with a specification whose level-two label is first eligible (\cref{sec:cube}), with the endpoint pair that this label selects, a nonzero $w\in\Fp$ and
nonzero coefficients $\gamma_s$. Let $x,z,y\in\mathcal Q$ carry prefix tuples $P_x,P_z,P_y$ of primes of
norm $\equiv1\pmod p$ with $P_x(i)\ne P_y(j)$ and $P_x(i)\ne P_z(j)$ for all $i,j\le t$ and $P_x(i)\ne P_x(j)$
for $i\ne j$. Let $a,a'$ be rows with primes $e\ne e'$, and suppose that $e$ is not the reference prime of
any cell for any pair $(v_\varepsilon,y)$ and not a prefix prime of $x$, $z$ or $y$. Then
$\psi_a\ne\psi_{a'}$ on $\Gal(L/K^\sharp)$.
\end{lemma}
% Lean: Moment.Means.rowCharacter_ne (B0199/Moment/Means/RowDistinct.lean), Moment.Means.sum_foldr_eq_zero, Moment.Means.vertexAct, Moment.Means.prefixXiAct_tau (B0199/Moment/Means/RowSeparation.lean), Moment.Means.IsRow, Moment.Means.basePoint, Moment.Means.pointPrimes, Moment.Means.rowCharacter, Moment.Means.rowPhase_eq_zero, Moment.Means.rowPhase_conj (B0199/Moment/Means/MajorantCharacter.lean), Moment.Means.prefixCompositum (B0199/Moment/Means/MajorantCompositum.lean), Moment.Means.rowPhase (B0199/Moment/Means/MajorantProduct.lean)

\begin{proof}
Suppose that $\psi_a=\psi_{a'}$ and let $\tau=\tau_e$. As $e$ splits in every vertex field, each conjugate
$\sigma\tau\sigma^{-1}$ lies in $\Gal(L/K^\sharp)$ and in an inertia group at which $\psi_{a'}$ is unramified, so
$\psi_a(\sigma\tau\sigma^{-1})=0$; since $e$ is not a reference prime, the cocycle law gives
$\vartheta_{v_\varepsilon,y,a}(\sigma\tau\sigma^{-1})=\sigma_\varepsilon z_A$, with $\sigma_\varepsilon$ the triple
action of $(v_\varepsilon,y)$, hence $\sum_\varepsilon(-1)^{\abs\varepsilon}w\,\Xip(\sigma_\varepsilon z_A,z_B)=0$
for every $\sigma\in G$. By distributivity and additivity of $\Xip$ this passes to
$\sum_\varepsilon(-1)^{\abs\varepsilon}w\,\Xip\bigl(\prod_{1\le i\le t}((\tau_i)_\varepsilon-1)z_A,z_B\bigr)=0$ with
$\tau_i=\tau_{P_x(i)}$. A term with $\varepsilon_k=1$ vanishes, as $\tau_k$ then acts trivially; for
$\varepsilon=\mathbf0$, $\tau_i$ multiplies the middle coordinate by $1-\gamma_i\xi_i$, and only the monomial $\xi^P$
pairs with $\xi^\varnothing$, which leaves
\begin{equation}\label{eq:cancel-separation}
w\Bigl(\prod_{1\le i\le t}-\gamma_i\Bigr)\gamma_A\gamma_B\,b_T(\ell_A,\ell_B)=0 .
\end{equation}
This is false, as $w$, every $\gamma_s$ and $b_T(\ell_A,\ell_B)$ (by the choice of the endpoint pair in
\cref{sec:cube}) are nonzero.
\end{proof}

\subsection{The uniform rectangle and the final losses}\label{sec:cancel-rectangle}

Keep $x,z,y$ pairwise apart and let $A\ge2$, $B\ge2$ and $1\le Y\le A$ be such that
$\Nm(p\cO_F)^2\prod_{\fq\in S'}\Nm\fq\le A$, the prefix cells have norms at most $Y$, the cell of $\mathcal A$
has norms at most $2A$ and the cell of $\mathcal B$ has norms in $[B,2B]$. Suppose also
$A\le\card{\mathcal A}\le(4[F:\Q]+1)A$ and $B\le\card{\mathcal B}\le(4[F:\Q]+1)B$.

Rows whose prime is the reference prime of some pair $(v_\varepsilon,y)$ number at most $2^tJ$, one for
each pair and class, and we bound their contribution to a majorant trivially by $2^tJ/\card{\mathcal A}$.
Row primes are not prefix primes, as the cells are distinct, and by \cref{lem:row-separation} the
remaining rows carry pairwise distinct characters $\psi_a$ of $\Gal(L/K^\sharp)$.
Every column prime splits in each vertex field, hence in $K^\sharp$; for each column choose the prime of $K^\sharp$ below
the fixed prime above $\fq_{b'}$, at which $\varphi_{\fq_{b'}}$ is a Frobenius element. The ramification of $\psi_a$
lies above $S'$, the $3t$ prefix primes of $x,z,y$, the row prime and the at most $2^t$ reference primes.
Let $n$ bound $[K^\sharp:\Q]$. The ray modulus has exponent $p\ord_{\mathfrak w}(p)/(p-1)+1\le2\ord_{\mathfrak w}(p)+1$
at a prime $\mathfrak w$ above $p$ and exponent $1$ elsewhere, so the primes of $S'$ and above $p$ contribute at
most $A^n$, and each of the at most $3t+1+2^t$ remaining base primes, of norm at most $2A\le A^2$, at most
$A^{2n}$. Hence the norm of the ray modulus of $\psi_a$ is at most $A^{N_0}$ with $N_0=n(1+2(3t+1+2^t))$. The field $K^\sharp$ contains $\mu_p$ and, by the moving field bounds,
$\abs{d_{K^\sharp}}\le\Delta$ with $\Delta=\exp(C_d(1+3t\log Y))$. The rectangle estimate of \cref{lem:rectangles},
applied over $K^\sharp$ to these rows and columns, shows by \eqref{eq:cancel-row} that
\begin{equation}\label{eq:cancel-majorant}
K(y,x,z)=\frac{K_0AB}{\card{\mathcal A}\card{\mathcal B}}\Bigl(\frac{(1+\log B)^n}{\sqrt A}
+\frac{(\Delta A)^{20(n+1)(1+N_0)}}{B^{1/4}}\Bigr)+\frac{2^tJ}{\card{\mathcal A}}
\end{equation}
is a majorant of $\partial_{x,z}H(y,\cdot)$, with $K_0$, $n$, $C_d$ and $J$ depending only on $d$ and $m$; put
$K(y,x,z)=0$ on triples that are not pairwise apart.

Now take $A$, $B$, $Y$ from the cells of the shape; then $AB\le\card{\mathcal A}\card{\mathcal B}$, and
the windows of $\Good_m$ give, up to bounded factors, $\log Y\le\exp(b^{0.45})$,
$\exp(b^{0.72})\le\log A\le\exp(b^{0.76})$ and $\exp(b^{0.84})\le\log B\le\exp(b^{0.9})$. The three terms of
\eqref{eq:cancel-majorant} are then at most constant multiples of $\exp(nb^{0.9}-\frac12\exp(b^{0.72}))$,
$\exp(M'C'(1+\exp(b^{0.45})+\exp(b^{0.76}))-\frac14\exp(b^{0.84}))$ with $M'=20(n+1)(1+N_0)$ and a
constant $C'$ depending only on $d$ and $m$, and $1/A$, so
eventually $\Ex_{y,x,z}K\le e^{-\varpi}$, uniformly in the shape, its specification, $w$ and $x,z,y$.

\paragraph{Assembly.} Write $e(u)=\exp(2\pi iu)$ for $u\in\Q/\Z$. By the decomposition at the start of
this section, the sum of $e(\rep{a_0}\Phi_m)$ over $L_{m-1}(d,R,H)\cap\Good_m$ differs by $o(s(H))$ from
$\sum_ic_i\card{\mathcal Q_i}\card{\mathcal A_i}\card{\mathcal B_i}\,\Ex D_i$, and by \eqref{eq:cancel-volume}
and \eqref{eq:cancel-mean} this combination is at most
$s(H)\exp\bigl(C(1+b)^3-\exp(b^{0.35})/2^{2t+3}\bigr)$, and the exponent tends to $-\infty$. The pairs of
$L_{m-1}(d,R,H)$ whose character is not in $\Good_m$ are at most $R^2$ per character by \cref{trunc:lists}, and
the characters of $\cX_{S'}(H)$ outside $\Good_m$ number at most $Cs(H)/b(H)$ by \cref{trunc:good}; each term
has modulus one. The normalised absolute sum tends to zero. This completes the proof of
\cref{prop:cancellation}.

\subsection{Descent and the proof of Theorem~A}\label{sec:cancel-descent}

\paragraph{Truncation.} For a datum $d$ and real $H$ let $N_d(H)$ be the number of low good
$\chi\in\cX_{S'}(H)$ with a generating class and a full level-two representative reducing to $\nu$ that lifts
to every level $j\ge2$. With the sets $L_j(d,R,H)$ of the end of \cref{sec:first}, the descent uses the
following four facts.
% Lean: Moment.Main.FirstMomentBoundsP (B0199/Moment/Conditions.lean), Moment.Assembly.firstMomentBoundsP (B0199/Moment/Assembly.lean), Moment.liftSet, Moment.liftableGenerating, Moment.Good (B0199/Moment/DetectionDefs.lean), Moment.HasLift (B0199/Moment/Defs.lean), Moment.Main.firstMomentBounds_of_parts (B0199/Moment/Main/FirstMomentReduction.lean), Moment.Main.firstMomentBounds_of_core (B0199/Moment/Main/FirstMomentCore.lean), Moment.Main.GeneratingColumnsP, Moment.Main.liftable_le, Moment.Main.truncation_of_lemmas, Moment.Main.goodComplement_of_lemmas, Moment.Main.exponentialMoment_of_lemmas (B0199/Moment/Main/FirstMomentLemmas.lean), Moment.liftSet_finite, Moment.liftSet_ncard_real, Moment.liftSet_succ_subset, Moment.liftSet_fibre_ncard (B0199/Moment/Main/LiftSets.lean), Moment.allowedCountBound (B0199/Moment/Main/RankCounts.lean)
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{trunc:lists} For every datum $d$: each $L_j(d,R,H)$ is finite; $\card L_2(d,R,H)\le R^2\card\cX_{S'}(H)$
for $R\ge1$; $L_{j+1}(d,R,H)\subseteq L_j(d,R,H)$ for $j\ge2$; each $\chi$ occurs in at most $R^2$ pairs of
$L_j(d,R,H)$; and there is a real $C$ such that for all $R\ge1$, $j\ge2$ and $\varepsilon>0$, eventually
$(N_d(H)-\card L_j(d,R,H))/s(H)\le C/R+\varepsilon$, the difference taken in $\R$.
\item\label{trunc:good} For every $m\ge3$, $\Good_m(H)$ consists of low good characters, and for every $k\in\N$
there is a real $C$ with $b^k\card\{\chi\in\cX_{S'}(H):\chi\notin\Good_m(H)\}\le C\,s(H)$ eventually.
\item\label{trunc:sum} There is a real $C$ with
$\finsum_{\chi\in\cX_{S'}(H),\ \chi\text{ low good},\ \Gen(\chi)}p^{r_\chi/(p-1)}\le C\,s(H)$ eventually.
\item\label{trunc:lift} Eventually every low good character with a generating class has, for some datum $d$, a
full level-two representative reducing to $\nu$ that lifts to every level $j\ge2$.
\end{enumerate}
A lift to level $j+1$ reduces to one at level $j$, and the pairs over $\chi$ inject into the $F_d(\chi)\le R$
full columns over $\nu$; this gives the first four assertions of (a). A character counted by $N_d(H)$ without a
pair in $L_j(d,R,H)$ has $F_d(\chi)>0$ and $F_d(\chi)>R$ or $A_T(\chi)>R$, and $A_T\le p^NF_d$ with
$N=\card M\cdot\card M\cdot p$ by \cref{prop:full-columns}(c), so $1\le(1+p^N)F_d(\chi)/R$;
\cref{prop:first-moment}(a) bounds the loss by $(1+p^N)C\,s(H)/R$ for every $j$. A character outside
$\Good_m(H)$ is not low good, not regular for the $K'_m(d)$, or excluded in \cref{prop:first-moment}(c), which
gives (b). Assertion (d) is \cref{prop:full-columns}(a), and (b), (c) of that proposition give
$p^{r_\chi/(p-1)}\le A_T(\chi)\le p^NF_d(\chi)$; summing over the finite list of data and using
\cref{prop:first-moment}(a) gives (c).

\begin{proof}[Proof of \cref{thm:generating}]
Fix the data of \cref{thm:generating} and a datum $d$ of the finite list of \cref{lem:sections}, with
lattice $T$ and sign $\epsilon_T$ of \cref{lem:residue-sign}. Put $m_0=3$ if $\epsilon_T=-1$ and $m_0=4$
if $\epsilon_T=1$; then $m_0\ge3$ and $(-1)^{m_0+2l}=\epsilon_T$ for every $l\ge0$, so
\cref{prop:cancellation} applies at every level $m_0+2l$.

\paragraph{Descent at fixed truncation.} For $R\ge1$ and $l\ge0$ let
$s_{R,l}(H)=L_{m_0-1+2l}(d,R,H)$. These sets are finite and decrease in $l$ by \cref{trunc:lists}.
For $c\in\Fp$ put $z_c=\exp(2\pi i\rep c\,\Phi_{m_0+2l})$ on $s_{R,l}(H)$. Since $p\Phi_{m_0+2l}=0$ by
\cref{prop:phase}, $z_c=\omega^{\rep c}$ for a $p$-th root of unity $\omega$, and $z_c=1$ on
$s_{R,l+1}(H)$: a pair there has a lift to level $m_0+2l+1$, so its phase vanishes by \cref{prop:phase}.
As $\sum_{c\in\Fp}\omega^{\rep c}$ is $p$ if $\omega=1$ and $0$ otherwise,
\[
p\,\card{s_{R,l+1}(H)}\le\card{s_{R,l}(H)}+\sum_{c\ne0}\Bigl\lvert\sum_{s_{R,l}(H)}z_c\Bigr\rvert .
\]
By \cref{prop:cancellation} every inner sum is $o(s(H))$, so for every $\varepsilon>0$, eventually
$\card{s_{R,l+1}}/s(H)\le\card{s_{R,l}}/(p\,s(H))+\varepsilon$. Also
$\card{s_{R,0}}\le\card{L_2(d,R,H)}\le R^2\card{\cX_{S'}(H)}\le C_fR^2s(H)$ by \cref{trunc:lists} and
\cref{lem:support-weights}. Induction on $l$, with the previous inequality applied at each step for the
error $(1-p^{-1})\varepsilon$, gives $\card{s_{R,l}}/s(H)\le C_fR^2p^{-l}+\varepsilon$ eventually, and with
the last assertion of \cref{trunc:lists} at level $j=m_0-1+2l$, eventually $N_d/s(H)\le C/R+C_fR^2p^{-l}+2\varepsilon$; choosing first $R$ and then $l$ shows $N_d(H)=o(s(H))$.

\paragraph{The generating count.} A character of $\cX_S(H)$ lies in $\cX_{S'}(H)$, since deleting the
primes of $S'\setminus S$ from its support can only decrease the norm. Eventually every low good generating
character is counted by some $N_d$ (\cref{trunc:lift}), and the characters of $\cX_{S'}(H)$ that are not
low good number at most $Cs(H)/b(H)^k$ for every $k$, by \cref{trunc:good} at $m=3$, because $\Good_3$
consists of low good characters.
Summing over the finite list, $\card{\{\chi\in\cX_S(H):\Gen(\chi)\}}=o(s(H))$.

\paragraph{Moments and the weighted count.} By \cref{lem:support-weights}, $S_\chi$ is finite-dimensional,
$\cX_S(H)$ is finite, $r_\chi\le C(1+\card{h_S(\chi)})$ and, eventually,
$\sum_{\cX_S(H)}(1+r_\chi)^{2h}\le C_2(1+b)^{2h}s(H)$. Let $\cG(H)$ be the set of supports $\mathfrak h$ with
$\mathfrak h\setminus S'$ a low good support. The characters with $h_S(\chi)\notin\cG(H)$ are those that are
not low good, so $b^k$ times their number is at most $C_1s(H)$; the nonnegative sum of \cref{trunc:sum} runs
over the larger sample $\cX_{S'}(H)$ with the original local conditions, so eventually
$\sum_{h_S(\chi)\in\cG(H)}\one_{\Gen(\chi)}p^{r_\chi/(p-1)}\le Ks(H)$. Let $h\in\N$. On the characters with
$h_S(\chi)\notin\cG(H)$ the Cauchy--Schwarz inequality gives
\[
\Bigl(\sum\one_{\Gen(\chi)}(1+r_\chi)^h\Bigr)^2\le\frac{C_1s(H)}{b^{2h+1}}\cdot C_2(1+b)^{2h}s(H)
=o\bigl(s(H)^2\bigr).
\]
With $\lambda_p=p^{1/(p-1)}>1$ there is $L_h$ with $(1+r)^{2h}\le L_h\lambda_p^{r}$ for all $r\in\N$, so on
the characters with $h_S(\chi)\in\cG(H)$
\[
\Bigl(\sum\one_{\Gen(\chi)}(1+r_\chi)^h\Bigr)^2\le\card{\{\chi\in\cX_S(H):\Gen(\chi)\}}\cdot L_hKs(H)
=o\bigl(s(H)^2\bigr).
\]
Hence $s(H)^{-1}\sum_{\cX_S(H)}\one_{\Gen(\chi)}(1+r_\chi)^h\to0$, and with the estimates above this proves
\cref{thm:generating}.
\end{proof}

\section{Realisations and arithmetic hypotheses}\label{sec:realizations}

\subsection{Realisations and the column model}\label{sec:defs-records}

\begin{definition}\label{def:columns}
For $m\in\N$ we identify $\Qp^{m(p-1)}$ with $(\Qp^m)^{p-1}$ by $x\mapsto(x_j)_{0\le j<p-1}$,
$x_j(i)=x((p-1)i+j)$, the \emph{columns} of $x$. For $f\in\End_{\Qp}(\Qp^m)$ let $f\otimes1$ apply $f$
to every column, and for a representation $\rho$ of a group on $\Qp^m$ put
$(\rho\otimes1)(g)=\rho(g)\otimes1$. Let $J$ be the matrix with rows and columns indexed by
$0\le k,j<p-1$ and entries $J_{kj}=\one[k=j+1]-\one[j=p-2]$. For a matrix $A$ of this size, $1\otimes A$ sends $x$ to the vector with
columns $\sum_jA_{kj}x_j$, and $Z=1\otimes J$. Put $D_J=((J-J^{p-1})^{p-2})^{-1}$, the inverse
being $0$ for a singular matrix, and $w_{jk}=\tr(D_JJ^jJ^{(p-1)k})$. For a bilinear form $e$ on
$\Qp^m$ let $\eD(x,y)=\sum_{j,k}w_{jk}\,e(x_j,y_k)$. For a representation $\rho$ of a group on
$\Qp^n$ and $Z\in\End_{\Qp}(\Qp^n)$, the \emph{constituent count} $c(\rho,Z)$ is the supremum in $\N$,
taken to be $0$ for an unbounded set, of the $k$ for which there are nonzero subspaces
$W_0,\dots,W_{k-1}$ stable under $Z$ and every $\rho(g)$, independent and with sum $\Qp^n$.
\end{definition}
% Lean: Cyclic.tensorColumns, Cyclic.tensorMap, Cyclic.tensorD, Cyclic.companionP, Cyclic.coefficientMap, Cyclic.zetaOp, Cyclic.deltaP, Cyclic.traceWeight, Cyclic.weilD, Cyclic.constituentCount (B0199/Statements/Realizations.lean)

\begin{definition}\label{def:realization}
A \emph{cyclic realisation} $A$ at $(p,F,L)$ consists of $g=\dim A\in\N$; a representation $\rho_A$
of $G$ on $W=\Qp^{2g}$; an additive subgroup $T_0\subseteq W$; a finite set $S_A$ of primes; a ring
$E$ with a $\Q$-algebra structure, a ring homomorphism $a\mapsto a_W$ from $E$ to $\End_{\Qp}(W)$ and a
map $a\mapsto a^*$ of $E$ to itself; a bilinear form $e_A$ on $W$; an abelian group $\Geo$ with a
distributive action of $G$; a function $\corank_A$ from intermediate fields to $\N$; local conditions
$\Kum_v(\psi)$ for $(\rho_A\otimes1,Z)$ on $V=\Qp^{2g(p-1)}$ in the sense of \cref{def:selmer}; for
every $n\in\N$, place $v$ and homomorphism $\psi\colon G_v\to\Fp$ two sets of maps $G_v\to V$, the
\emph{Kummer} and \emph{dual Kummer sets} at level $n$; and a ring homomorphism $a\mapsto a_{\rm Lie}$
from $E$ to $\End_F(F^g)$. A \emph{curve realisation} $X$ at $(p,F,L)$ consists of a cyclic
realisation $J_X$, its \emph{Jacobian}; a set $\Pts$ with an action of $G$; sets $\Picone$ and
$\Picp$ with actions of $G$, each with the structure of a torsor under the group $\Geo$ of $J_X$; and
maps $\mathrm{abel}\colon\Pts\to\Picone$ and $\mathrm{sum}\colon\Picone^p\to\Picp$. A \emph{cyclic}
(respectively \emph{curve}) \emph{realisation class} assigns to every prime $p$, number field $F$ and
algebraic closure $L$ of $F$ a set of cyclic (respectively curve) realisations at $(p,F,L)$, possibly
empty.
\end{definition}
% Lean: Cyclic.CyclicRealization, Cyclic.CurveRealization, Cyclic.CyclicRealizationClass, Cyclic.CurveRealizationClass (B0199/Statements/Realizations.lean)

\begin{definition}\label{def:realization-objects}
Let $A$ be a cyclic realisation, $V=\Qp^{2g(p-1)}$, $\rho=\rho_A\otimes1$ and $\eD$ the form of
\cref{def:columns} for $e=e_A$. For an intermediate field $K$, $A(K)$ is the subgroup of elements of
$\Geo$ fixed by $\Gal(L/K)$ and $\rank A(K)=\dim_\Q(\Q\otimes_\Z A(K))$; for a curve realisation $X$,
$X(K)$ is the set of elements of $\Pts$ fixed by $\Gal(L/K)$. For a character $\chi$, $S_\chi(A)$ is
the Selmer space of $(\rho,Z,S_A,\Kum)$ at $\chi$, and $\rho_{v,\psi}$ is the local twist. The
realisation $A$ has \emph{self-dual constituents} if for every nonzero subspace $U\subseteq V$ stable
under $Z$ and every $\rho(g)$ whose only such subspaces are $0$ and $U$, there are
$f\in\End_{\Qp}(V)$ commuting with $Z$ and every $\rho(g)$ and $x,y\in U$ with $\eD(x,fy)\ne0$. Put
$T=\{x\in V:x_j\in T_0\text{ for all }j\}$ and $T^*=\{x\in V:\eD(y,x)\in\Zp\text{ for all }y\in T\}$.
For a place $v$, a homomorphism $\psi\colon G_v\to\Fp$, $U\in\{T,T^*\}$ and $n\in\N$, a \emph{level-$n$
cocycle} on $U$ is a locally constant $u\colon G_v\to V$ with values in $U$ and
$u(gh)-u(g)-\rho_{v,\psi}(g)u(h)\in p^nU$ for all $g,h$; maps $u,w\colon G_v\to V$ have \emph{cup
vanishing modulo} $p^n$ if there is a locally constant $b\colon G_v\to\Zm{p^n}$ with
$\red_n(\eD(u(g),\rho_{v,\psi}(g)w(h)))=b(g)+\cyc(g)b(h)-b(gh)$ for all $g,h$, with $\cyc(g)$ read
modulo $p^n$. For an intermediate field $B$ choose a character $\chi_B$ with $B_{\chi_B}=B$ whenever
one exists, and an arbitrary character otherwise. Only fields
admitting such a character enter the averages.
\end{definition}
% Lean: Cyclic.CyclicRealization.pointsOver, Cyclic.CyclicRealization.rankOver, Cyclic.CyclicRealization.selmerTwist, Cyclic.CyclicRealization.twistAt, Cyclic.CyclicRealization.SelfDualConstituents, Cyclic.CyclicRealization.latticeO, Cyclic.CyclicRealization.dualLatticeO, Cyclic.CyclicRealization.IsLevelCocycle, Cyclic.CyclicRealization.CupVanishesMod, Cyclic.CyclicRealization.supportOfField (B0199/Statements/Realizations.lean)

\begin{definition}\label{def:finite-modules}
A \emph{finite Galois module} is a finite abelian group $X$ with a distributive action of $G$ such
that $g\mapsto gx$ is locally constant for every $x\in X$. For a subgroup $H\le G$, $\Zone(H,X)$ is the
group of locally constant $u\colon H\to X$ with $u(gh)=u(g)+g\,u(h)$, $\Bone(H,X)$ its subgroup of
maps $g\mapsto gx-x$, $\Hone(H,X)$ the quotient and $X^H$ the set of elements fixed by $H$. For subsets
$C_v\subseteq\Hone(G_v,X)$, one for each place $v$, the \emph{Selmer group} $\Sel_C(X)$ is the set of
$c\in\Hone(G,X)$ such that every cocycle representing $c$ restricts into $C_v$ at every place $v$. For
a prime $\fq$, $\Hone_{\rm ur}(G_\fq,X)$ is the set of classes every representative $u$ of which
satisfies $u(g)=gx-x$ for some $x\in X$ and all $g\in G_\fq\cap I_\fq$. For $n\in\N$, a finite Galois
module $Y$, a biadditive $e\colon X\times Y\to\Zm{p^n}$, a place $v$ and $C\subseteq\Hone(G_v,X)$, the
\emph{orthogonal} $C^\perp\subseteq\Hone(G_v,Y)$ is the set of classes $c$ such that for all
$u\in\Zone(G_v,X)$ with class in $C$ and all $w$ representing $c$ there is a locally constant
$b\colon G_v\to\Zm{p^n}$ with $e(u(g),g\,w(h))=b(g)+\cyc(g)b(h)-b(gh)$ for all $g,h$, with $\cyc(g)$
read modulo $p^n$.
\end{definition}
% Lean: Cyclic.FiniteGaloisModule, Cyclic.FiniteGaloisModule.cocycles, Cyclic.FiniteGaloisModule.coboundaries, Cyclic.FiniteGaloisModule.H1, Cyclic.FiniteGaloisModule.restrictCocycle, Cyclic.FiniteGaloisModule.invariants, Cyclic.FiniteGaloisModule.finiteSelmer, Cyclic.FiniteGaloisModule.unramifiedClasses, Cyclic.FiniteGaloisModule.orthogonalClasses (B0199/Statements/Realizations.lean)

\subsection{Arithmetic hypotheses}\label{sec:defs-hypotheses}

In the fields below that concern a realisation, the field quantifies over every prime $p$
(including $2$), every number field $F$, every algebraic closure $L$ of $F$ and every member
$A\in\cA(p,F,L)$, and uses the notation of \cref{def:realization,def:realization-objects}.

\begin{definition}\label{def:selmer-hypotheses}
A cyclic realisation class $\cA$ satisfies the \emph{Selmer hypotheses} if:
\begin{enumerate}[label=(\arabic*)]
\item B1 holds for every odd prime $p$;
\item B0 holds;
\end{enumerate}
fields (3)--(10), on the representation $\rho_A$, the endomorphisms $a_W$, the form $e_A$ and the
lattice $T_0$:
\begin{enumerate}[label=(\arabic*),start=3]
\item $(s,x)\mapsto\rho_A(s)x$ is jointly continuous on $G\times W$ \cite[IV~\S3, p.~141]{AV};
\item $a_W\rho_A(s)=\rho_A(s)a_W$ for all $a\in E$ and $s\in G$ \cite[I, Remark~10.17]{AV};
\item $(\rho_A,1)$ is semisimple, every endomorphism of $W$ commuting with every $\rho_A(s)$ lies in
the $\Qp$-span of the $a_W$, and for every $k\in\N$ the images of $\Q$-linearly independent
$a_0,\dots,a_{k-1}\in E$ are $\Qp$-linearly independent (\cite{GLN}, \path{PeriodTheorem.faltings},
for the first two clauses; \cite[IV, Theorems~1.2 and 1.3; I, Theorem~10.15]{AV});
\item $e_A(x,x)=0$ for all $x$, $e_A$ has zero left kernel and is cyclotomic for $\rho_A$,
$e_A(T_0,T_0)\subseteq\Zp$, and $e_A(a_Wx,y)=e_A(x,(a^*)_Wy)$ for all $a,x,y$ (\cite{OAIMath},
\path{AV.exists_isPolarization}; \cite[I, \S13, Proposition~13.2, \S14]{AV});
\item $S_A$ contains every prime above $p$ and $\rho_A$ is unramified outside $S_A$ (\cite{OAIMath},
\path{AV.goodAt_iff_inertia}; \cite[IV, Theorem~3.5]{AV});
\item for every prime $\fq\notin S_A$, every prime $\fP$ of $\cO_L$ above $\fq$ and every Frobenius
$\varphi$ at $\fP$, the characteristic polynomial of $\rho_A(\varphi)$ is the image of some $f\in\Z[X]$
all of whose complex roots have absolute value $\sqrt{\Nm\fq}$ (\cite{OAIMath},
\path{GS.pureAt_tateRep} and \path{GS.roots_tateRep}, the comparison with the Euler polynomial;
\cite[IV, \S3; II, Theorem~1.1]{AV});
\item $T_0$ is a full lattice in $W$ stable for $(\rho_A,1)$ \cite[I, Remark~7.3]{AV};
\item for $f=a_W\otimes1$ with $a\in E$ and for $f=Z$, every place $v$, every $\psi$ and all
$u,w\in\Zone(G_v,\rho_{v,\psi})$ with $w=f\circ u$, the class of $w$ lies in $\Kum_v(\psi)$ whenever
that of $u$ does \cite[Theorem~5.5(iv)]{MRS}, \cite[I, \S6]{ADT};
\end{enumerate}
and fields (11)--(13):
\begin{enumerate}[label=(\arabic*),start=11]
\item for every place $v$, every locally constant $\psi$ and every $n\ge1$, the Kummer set consists of
level-$n$ cocycles on $T$ and the dual Kummer set of level-$n$ cocycles on $T^*$; a level-$n$ cocycle
$u$ on $T$ lies in the Kummer set if and only if $u,w$ have cup vanishing modulo $p^n$ for every $w$ in
the dual Kummer set; and a level-$n$ cocycle $w$ on $T^*$ lies in the dual Kummer set if and only if
$u,w$ have cup vanishing modulo $p^n$ for every $u$ in the Kummer set \cite[I, Corollary~3.4 and
Remark~3.7]{ADT} (\cite{OAIMath}, \path{Biext.IsDuality.ann_kummer});
\item there is $N\in\N$ such that for every place $v$, every locally constant $\psi$, every $n\ge1$,
and $U=T$ with the Kummer set or $U=T^*$ with the dual Kummer set: for every
$z\in\Zone(G_v,\rho_{v,\psi})$ with class in $\Kum_v(\psi)$ and values in $U$ there is $u$ in the set
with $p^Nz(d)-u(d)\in p^nU$ for all $d$; and for every $u$ in the set there are such a $z$ and $m\in U$
with $u(d)-z(d)-(\rho_{v,\psi}(d)m-m)\in p^nU$ for all $d$ \cite[I, Lemma~3.3 and Remark~3.7]{ADT};
\item for every prime $p$, number field $F$ and algebraic closure $L$ there is $c>0$ with
$c\,X^{1/(p-1)}(\log X)^{\kappa-1}\le\card\cB(X)$ eventually; \cite[Theorem~1.7, p.~5]{FLN} counts
$\Gamma$-extensions for a finite abelian group $\Gamma$, that is surjective continuous homomorphisms from
the absolute Galois group onto $\Gamma$, equivalently fields with an isomorphism of their Galois group onto
$\Gamma$, by the norm of the relative
discriminant.
\end{enumerate}
\end{definition}
% Lean: Cyclic.SelmerHypotheses (B0199/Statements/Main.lean), Cyclic.ContinuityP, Cyclic.EquivarianceP, Cyclic.FaltingsP, Cyclic.PolarisationP, Cyclic.NeronOggShafarevichP, Cyclic.WeilBoundP, Cyclic.TorsionP, Cyclic.TwistKummerEndP, Cyclic.TateDualityP, Cyclic.KummerLevelsP, Cyclic.CyclicFieldsLowerBound (B0199/Statements/Realizations.lean)

Fields (14), (16) and (17) quantify over every prime $p$, number field $F$ with algebraic closure
$L$, $n\in\N$, and finite Galois modules $X$, $Y$ with a biadditive $e\colon X\times Y\to\Zm{p^n}$
with zero left and right kernels and $e(gx,gy)=\cyc(g)e(x,y)$, $\cyc(g)$ read modulo $p^n$.

\begin{definition}\label{def:general-hypotheses}
A cyclic realisation class $\cA$ satisfies the \emph{general Selmer hypotheses} if it satisfies the
Selmer hypotheses and:
\begin{enumerate}[label=(\arabic*),start=14]
\item for every finite set $S'$ of primes containing the primes above $p$ such that $I_\fq$ acts
trivially on $X$ for $\fq\notin S'$, and all subgroups $C_v\subseteq\Hone(G_v,X)$ with
$C_\fq=\Hone_{\rm ur}(G_\fq,X)$ for $\fq\notin S'$, the groups $\Sel_C(X)$ and $\Sel_{C^\perp}(Y)$ are
finite and
\[
\card\Sel_C(X)\,\card Y^G\prod_{v\in S'\cup\infty}\card X^{G_v}
=\card\Sel_{C^\perp}(Y)\,\card X^G\prod_{v\in S'\cup\infty}\card C_v
\]
\cite[Theorem~2.19]{DDT};
\item $x=0$ for every prime $\fq$, every locally constant homomorphism $\psi\colon G_\fq\to\Fp$ and
every $x\in V$ fixed by $\rho_{\fq,\psi}(G_\fq)$ \cite[I, Lemma~3.3]{ADT}, \cite[Theorems~2.2(iii)
and 5.5(i)]{MRS}; in \cite[Theorem~2.2(iii), p.~5]{MRS} the module $I$ carries a right action of the
absolute Galois group of the base field $k$, so that $\gamma$ acts on $I$ tensored with the Tate
module as $\gamma^{-1}\otimes\gamma$;
\item $\card\Hone(G_\fq,X)=\card X^{G_\fq}\,\card Y^{G_\fq}\,\Nm(\fq^{k})$ for every prime $\fq$, where
$\fq^{k}$ is the largest power of $\fq$ dividing $\card X\cdot\cO_F$ \cite{NSW} (\cite{OAIMath}, \path{CRep.Pair.euler_cup});
\item $\Hone_{\rm ur}(G_\fq,X)^\perp=\Hone_{\rm ur}(G_\fq,Y)$ for every prime $\fq\nmid p$ such that
$I_\fq$ acts trivially on $X$ and on $Y$ \cite{NSW};
\item for every family of locally constant homomorphisms $\psi_\fq\colon G_\fq\to\Fp$, one for each
prime $\fq$, every $a\in E$ and every $k\in\N$,
\[
\sum_{\fq\in S_A,\ \fq\mid p}\tr_{\fq}\bigl((a_W\otimes1)Z^k\bigr)=
\Tr_{F/\Q}\bigl(\tr_F a_{\rm Lie}\bigr)\tr(J^k),
\]
where $\tr_\fq(f)$ is the trace of the map that $f$ induces on $\Kum_\fq(\psi_\fq)$ if $f$ commutes
with every $\rho_{\fq,\psi_\fq}(d)$ and maps $\Kum_\fq(\psi_\fq)$ into itself, and $0$ otherwise; the
trace is taken to be zero on an infinite-dimensional space \cite[I, Lemma~3.3]{ADT}, \cite[Theorem~5.5(iii),(iv)]{MRS};
\item for all $c_v\in G_v$ at the infinite places $v$ with $c_v^2=1$ and $G_v\subseteq\{1,c_v\}$, and
every $a\in E$, $\sum_{v\mid\infty}\frac12\tr\bigl(a_W(1+\rho_A(c_v))\bigr)=\Tr_{F/\Q}(\tr_Fa_{\rm Lie})$
\cite[I, Proposition~2.1 and Remark~7.3]{AV}.
\end{enumerate}
\end{definition}
% Lean: Cyclic.GeneralSelmerHypotheses (B0199/Statements/Main.lean), Cyclic.GreenbergWilesFormula (B0199/Statements/Realizations.lean), Cyclic.LocalTorsionFiniteP, Cyclic.LocalEulerCharacteristicFormula, Cyclic.UnramifiedOrthogonalFormula, Cyclic.kummerTrace, Cyclic.LieComparisonP, Cyclic.LieComparisonInfinityP (B0199/Statements/Formulas.lean), Cyclic.h1MapP (B0199/Cohomology/Maps.lean)

\begin{definition}\label{def:stability-hypotheses}
A cyclic realisation class $\cA$ satisfies the \emph{moment hypotheses} if it satisfies the Selmer
hypotheses and:
\begin{enumerate}[label=(\arabic*),start=20]
\item $\corank_A(B_\chi)=\corank_A(F)+\dim_{\Qp}S_\chi(A)$ for every character $\chi\ne0$
\cite[Theorems~5.2 and 2.2(iii)]{MRS}, \cite{NSW}.
\end{enumerate}
With a curve realisation class $\cC$ it satisfies the \emph{stability hypotheses} if it satisfies the
moment hypotheses and:
\begin{enumerate}[label=(\arabic*),start=21]
\item $A(K)$ is finitely generated for every intermediate field $K$ finite over $F$ (\cite{GDM},
\path{mordellWeil_fg});
\item every element of $\Geo$ has open stabiliser in $G$; for an abelian variety over a number field and
a prime $\ell$, \cite[IV, Theorem~3.5, p.~141]{AV} states that the representation on its rational
$\ell$-adic Tate module is continuous and that, at a finite prime not above $\ell$, it is unramified if
and only if the reduction there is good;
\item $\{x\in\Geo:Nx=0\}$ is finite for every integer $N\ge1$ \cite[I, Remark~7.3]{AV};
\item there is an integer $N\ge1$ with $Nx=0$ for every torsion element $x\in A(K)$ and every
intermediate field $K$ finite over $F$ with $[K:F]\le p$ \cite[IV, proof of Theorem~3.5; II, Theorem~1.1]{AV};
\item $\rank A(B_\chi)\le\rank A(F)+\dim_{\Qp}S_\chi(A)$ for every character $\chi\ne0$
\cite[Theorem~5.2]{MRS}, \cite[I, Proposition~6.4]{ADT};
\item for every prime $p$, number field $F$, algebraic closure $L$ and $X\in\cC(p,F,L)$: $J_X\in
\cA(p,F,L)$, the map $\mathrm{abel}$ is injective and $G$-equivariant, $g(a+y)=ga+gy$ for $g\in G$,
$a\in\Geo$ and $y$ in $\Picone$ or in $\Picp$, the map $\mathrm{sum}$ is $G$-equivariant and invariant
under permutations of the $p$ entries with $\mathrm{sum}((a_i+y_i)_i)=\sum_ia_i+\mathrm{sum}((y_i)_i)$,
and every element of $\Pts$ has open stabiliser in $G$ \cite[III, Theorem~1.6]{AV}, \cite[III,
Proposition~2.3, p.~92]{AV}, the latter stated for the map $f^P$ defined by a base point $P$.
\end{enumerate}
The class $\cA$ satisfies the \emph{general moment hypotheses} if it satisfies the general Selmer and
the moment hypotheses, and with $\cC$ the \emph{general stability hypotheses} if it satisfies the
general moment and the stability hypotheses.
\end{definition}
% Lean: Cyclic.MomentHypotheses, Cyclic.StabilityHypotheses, Cyclic.GeneralMomentHypotheses, Cyclic.GeneralStabilityHypotheses (B0199/Statements/Main.lean), Cyclic.SelmerShapiroP, Cyclic.MordellWeilP, Cyclic.GeoDiscreteP, Cyclic.TorsionFiniteP, Cyclic.TorsionBoundedDegreeP, Cyclic.RankShapiroP, Cyclic.AbelJacobiP (B0199/Statements/Realizations.lean)

The main theorems use the following fields; their self-dual versions also require self-dual
constituents.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Theorem & general version & self-dual version\\
\midrule
\ref{thm:generating} & \multicolumn{2}{l}{B0, and B1 and the conditions of \cref{thm:generating} at the odd prime $p$}\\
\ref{thm:vanishing} & (1)--(19) & (1)--(13)\\
\ref{thm:stability} & (1)--(26) & (1)--(13), (20)--(26)\\
\ref{thm:moments} & (1)--(20) & (1)--(13), (20)\\
\bottomrule
\end{tabular}
\end{center}

\section{Selmer conditions on a summand}\label{sec:parts}

% Selmer conditions on a summand

Let $A$ be a cyclic realisation at $(p,F,L)$, with $V$, $\rho=\rho_A\otimes1$, $Z$, $\eD$, $T$
and $T^*$ as in \cref{def:realization-objects}. A \emph{piece} of $A$ is a pair $(Q,\pi)$ of a
subspace $Q\subseteq V$ and a linear $\pi\colon V\to V$ commuting with $Z$ and every $\rho(g)$ with
$\pi(V)\subseteq Q$ and $\pi x=x$ for $x\in Q$; then $Q$ is stable under $Z$ and every $\rho(g)$.
For every subspace $Q$ of dimension $d$ a linear isomorphism $\phi_Q\colon Q\to\Qp^d$ is fixed. Put $\iota_Q=\phi_Q^{-1}$ and $r_Q=\phi_Q\circ\pi$, so that $r_Q\iota_Q=1$
and $\iota_Qr_Q=\pi$, and $\rho_Q(g)=r_Q\rho(g)\iota_Q$, $Z_Q=r_QZ\iota_Q$. Then $r_Q$ and
$\iota_Q$ intertwine $(\rho,Z)$ with $(\rho_Q,Z_Q)$, hence every twist $\rho_{v,\psi}$ with
$(\rho_Q)_{v,\psi}$, and $C^Q_v(\psi)$ denotes the image of $\Kum_v(\psi)$ under the map
$\Hone(G_v,\rho_{v,\psi})\to\Hone(G_v,(\rho_Q)_{v,\psi})$ induced by $r_Q$ (the projection $\pi$
is understood). A \emph{decomposition} of $V$ consists of $k\in\N$, subspaces $U_0,\dots,U_{k-1}$
and linear maps $\pi_i$ commuting with $Z$ and every $\rho(g)$, such that each $U_i$ is
\emph{simple} (nonzero, stable under $Z$ and every $\rho(g)$, with no such subspaces other than $0$
and $U_i$), $\pi_i(V)\subseteq U_i$, $\pi_i=1$ on $U_i$, $\pi_i=0$ on $U_j$ for $j\ne i$, and
$\sum_i\pi_i=1$. The piece $(U_i,\pi_i)$ is the $i$-th \emph{part}.

\begin{proposition}\label{prop:realization-algebra}
Let $\cA$ be a cyclic realisation class satisfying the Selmer hypotheses, $p$ a prime, $F$ a number
field, $L$ an algebraic closure of $F$ and $A\in\cA(p,F,L)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every subspace of $V$ stable under $Z$ and every $\rho(g)$ has a complement stable under $Z$
and every $\rho(g)$, and $V$ has a decomposition.
\item Let $p$ be odd and $(Q,\pi)$ a piece of $A$ for which there are $f\in\End_{\Qp}(V)$
commuting with $Z$ and every $\rho(g)$ and $x,y\in Q$ with $\eD(x,fy)\ne0$. Then the conclusions
of \cref{thm:generating} hold for $(\rho_Q,Z_Q,S_A,C^Q)$.
\item Let $p$ be odd and let $A$ have self-dual constituents. Then for every decomposition of $V$
and every part $U_i$ the conclusions of \cref{thm:generating} hold for
$(\rho_{U_i},Z_{U_i},S_A,C^{U_i})$.
\end{enumerate}
\end{proposition}
% Lean: Cyclic.isSemisimpleUnder_tensorD, Cyclic.partRep, Cyclic.partOp, Cyclic.partRetraction, Cyclic.partInclusion, Cyclic.partConditions (B0199/Realizations/Parts.lean), Cyclic.IsSemisimpleUnder, Cyclic.IsSimpleUnder, Cyclic.Decomposition, Cyclic.nonempty_decomposition (B0199/Algebra/Decomposition.lean), Cyclic.coordinateEquiv, Cyclic.inclusionP, Cyclic.retractionP, Cyclic.restrictRep, Cyclic.restrictOp (B0199/Algebra/Coordinates.lean), Cyclic.Piece, Cyclic.pieceRep, Cyclic.pieceOp, Cyclic.pieceRetraction, Cyclic.pieceInclusion, Cyclic.pieceConditions (B0199/Pieces/Basic.lean), Cyclic.semisimpleP_piece, Cyclic.exists_piece_form, Cyclic.piece_coreConclusion (B0199/Pieces/Core.lean), Cyclic.CoreConclusion, Cyclic.exists_part_form, Cyclic.part_coreConclusion (B0199/Realizations/Core.lean), Cyclic.localMap_of_equivariant, Cyclic.noRootFrobenius_part, Cyclic.stableP_part, Cyclic.semisimpleP_part (B0199/Realizations/Hypotheses.lean), Cyclic.eq_sum_of_commute_zetaOp (B0199/Galois/Centralizer.lean), Cyclic.eq_zero_of_tensorMap_eq_zetaOp_pow (B0199/Galois/Frobenius.lean), Cyclic.traceWeight_identity, Cyclic.weilD_zetaOp (B0199/Galois/TensorD.lean), Cyclic.partForm_cup, Cyclic.isStableLatticeP_part (B0199/Realizations/Forms.lean), Cyclic.cupConditionP_flip, Cyclic.cupConditionP_add (B0199/Realizations/Cup.lean), Cyclic.cup_vanishes_of_kummer (B0199/Realizations/Kummer.lean), Cyclic.cocycle_eq_zero_of_not_isLocallyConstant (B0199/Realizations/Isotropy.lean), generating_classes (B0199/Main.lean)

\begin{proof}
Column $j$ of $J$ is the standard basis vector $e_{j+1}$ for $j<p-2$ and the last column is $-\sum_ke_k$. Hence
$J^je_0=e_j$ for $j<p-1$, $\Phi_p(J)=0$, $J^p=1$, and $\sum_kJ_{kb}M^k=M^{b+1}$ for $b<p-1$ and
every $M$ with $\Phi_p(M)=0$ in a $\Qp$-algebra.

\paragraph{Part (a).} By field~(5), $W$ is a sum of simple $\rho_A$-stable subspaces $W_j$, and the vectors
of $V$ with column $c$ in $W_j$ and other columns $0$ form simple $\rho$-stable subspaces spanning $V$; a
space spanned by simple stable subspaces is semisimple, so every $\rho$-stable $Y$ has a $\rho$-stable
complement. If $Y$ is also $Z$-stable and $P$ projects onto $Y$ along such a complement, the average
$p^{-1}\sum_{i<p}Z^iPZ^{-i}$ is a projection onto $Y$ commuting with $Z$ and $\rho$. Induction on the
dimension gives a decomposition.

\paragraph{Hypotheses except the form.} Let $p$ be odd and $(Q,\pi)$ a piece.
B0 and B1 at $p$ are fields~(2) and~(1). Field~(3) gives joint continuity of $\rho_Q$, and the
injective intertwiner $\iota_Q$ gives $Z_Q\rho_Q(g)=\rho_Q(g)Z_Q$ and $\Phi_p(Z_Q)=0$. Field~(7)
puts the primes above $p$ into $S_A$ and makes $\rho_Q$ unramified outside $S_A$. For a stable
$Y\subseteq\Qp^d$, the $\iota_Q$-preimage of a stable complement of $\iota_Q(Y)$ given by (a) is a
stable complement of $Y$.

Let $\fq\notin S_A$, $\varphi$ a Frobenius above $\fq$ and $\rho_Q(\varphi)y=Z_Q^ky$. Then
$x=\iota_Qy$ satisfies $(\rho_A(\varphi)\otimes1)x=Z^kx$. By field~(8) the characteristic
polynomial of $\rho_A(\varphi)$ is the image of $R\in\Z[X]$ with complex roots of absolute value
$\sqrt{\Nm\fq}\ne1$, so $\Phi_p$ is prime to $R(X^k)$, say $aR(X^k)+b\Phi_p=1$. Cayley--Hamilton gives
$R(Z^k)x=R(\rho_A(\varphi)\otimes1)x=0$, hence $x=a(Z)R(Z^k)x+b(Z)\Phi_p(Z)x=0$.

Every $\Theta\in\End_{\Qp}(V)$ commuting with $Z$ and every $\rho(g)$ satisfies
$[\Theta\circ z]\in\Kum_v(\psi)$ whenever $[z]\in\Kum_v(\psi)$. Indeed, let $c_k\in\End(W)$ send $y$ to
column $k$ of $\Theta$ applied to the vector with column $0$ equal to $y$ and other columns $0$. By
$J^ke_0=e_k$, the maps $\Theta$ and $\sum_{k<p-1}(c_k\otimes1)Z^k$ commute with $Z$ and agree on these
vectors, whose $Z$-translates span $V$; so they are equal. Each $c_k$ commutes with $\rho_A$,
hence lies in the span of the $a_W$ by field~(5); each $a_W\otimes1$ commutes with $Z$ and, by field~(4), with $\rho$, so field~(10) for $a_W\otimes1$ and $Z$ passes to linear combinations and products. Now if $e$ is an automorphism of $\Qp^d$ commuting with $Z_Q$
and $\rho_Q$, and $w=e\circ u$ with $[u]=[r_Q\circ z]$, $[z]\in\Kum_v(\psi)$, then
$\Theta=\iota_Qer_Q$ commutes with $Z$ and $\rho$, and $r_Q\circ \Theta\circ z=e\circ r_Q\circ z$ gives
$[w]\in C^Q_v(\psi)$. So $C^Q$ is stable.

\paragraph{The form.} Let $f,x,y$ be as in (b) and $B_f(x',y')=\eD(\iota_Qx',f\iota_Qy')$; then
$B_f\ne0$. The weights are $w_{jk}=\tr(D_JJ^jJ^{(p-1)k})$, and $\sum_kJ_{kb}M^k=M^{b+1}$ for the roots
$M=J$ and $M=J^{p-1}=J^{-1}$ of $\Phi_p$, with $J^p=1$ and the cyclicity of the trace, give
$\sum_{j,k}J_{ja}J_{kb}w_{jk}=w_{ab}$; as the columns of $Zx$ are $\sum_aJ_{ja}x_a$, $\eD$ is $Z$-invariant
and $B_f$ is $Z_Q$-invariant. Field~(6) makes $\eD$ and $B_f$ cyclotomic. By field~(9),
$T=(M\otimes1)(\Zp^{2g(p-1)})$ for $T_0=M(\Zp^{2g})$ is a full lattice stable under $\rho$ and the
integral $Z$, and $T^*$ is stable under every $g_\psi$ as $\cyc(g)\in\Zp^\times$. The image $T_Q=r_Q(T)$ is a full lattice stable under $\rho_Q$ and $Z_Q$. Bounding denominators on a
basis gives $m_1,m_2\in\N$ with $p^{m_1}\pi(T)\subseteq T$ and $p^{m_2}f\pi(T)\subseteq T^*$. With
$N$ from field~(12) and $c=p^{2N+m_1+m_2}$,
$cB_f(r_Qt,r_Qt')=p^{2N}\eD(p^{m_1}\pi t,p^{m_2}f\pi t')\in\Zp$ for
$t,t'\in T$.

Let $v$ be old, $\psi\colon G_v\to\Fp$ a homomorphism, $u,w\in\Zone(G_v,(\rho_Q)_{v,\psi})$ with values in $T_Q$ and classes in
$C^Q_v(\psi)$, and $n\ge1$. If $\psi$ is locally constant, $z_1=p^{m_1}\iota_Q\circ u$ and
$z_2=p^{m_2}f\iota_Q\circ w$ are cocycles for $\rho_{v,\psi}$ with values in $T$ and $T^*$. If
$[u]=[r_Q\circ z]$, then $z_1$ differs by a coboundary from $p^{m_1}\pi\circ z$; as $p^{m_1}\pi$ and
$p^{m_2}f\pi$ commute with $Z$ and $\rho$, $[z_1],[z_2]\in\Kum_v(\psi)$. Field~(12) gives $u_1$ in the
Kummer set and $w_1$ in the dual Kummer set with $p^Nz_1-u_1\in p^nT$ and $p^Nz_2-w_1\in p^nT^*$,
and field~(11) a primitive $b_1$ of $\red_n\eD(u_1(g),g_\psi w_1(h))$. Since
$\eD(T,T^*)\subseteq\Zp$ and $g_\psi$ preserves both lattices, $b_1$ is also a primitive of
$\red_n\bigl(cB_f(u(g),(\rho_Q)_{v,\psi}(g)w(h))\bigr)=\red_n\bigl(p^{2N}\eD(z_1(g),g_\psi
z_2(h))\bigr)$. If $\psi$ is not locally constant, then $u=0$ and $b=0$ works: if $u(k')\ne0$,
then $u(hk')-u(h)=Z_Q^{\rep{\psi(h)}}\rho_Q(h)u(k')$, and for $a'\ne0$ the closed set of $h$ with
$u(hk')-u(h)=Z_Q^{\rep{a'}}\rho_Q(h)u(k')$ misses $1$, as $u(1)=0$ and $X^{\rep{a'}}-1$ is prime
to $\Phi_p$; the complement of these sets is an open neighbourhood of $1$ contained in $\ker\psi$, so the subgroup $\ker\psi$ is open and $\psi$ is locally constant, a contradiction.

For $B_f^t(x',y')=B_f(y',x')$ put $\Psi(g)=cB_f(w(g),u(g))\in\Zp$, and write $(g_Q)_\psi=(\rho_Q)_{v,\psi}(g)$
for the action on the coordinates of the piece. The cocycle relations give
\[
cB_f^t(u(g),(g_Q)_\psi w(h))=-cB_f(w(g),(g_Q)_\psi u(h))-\bigl(\Psi(g)+\cyc(g)\Psi(h)-\Psi(gh)\bigr),
\]
so $-b_1'-\red_n\Psi$ is a primitive, $b_1'$ being one for $u,w$ interchanged. Adding primitives,
$\beta_s=B_f+sB_f^t$ ($s=\pm1$) is isotropic with $T_Q$ and $c$, $Z_Q$-invariant and cyclotomic,
symmetric for $s=1$ and with $\beta_s(x',y')=-\beta_s(y',x')$ for $s=-1$. As
$\beta_1+\beta_{-1}=2B_f\ne0$, one is nonzero, and \cref{thm:generating} gives (b).

\paragraph{Part (c).} Self-dual constituents give $f,x,y$ as in (b) for the piece $(U_i,\pi_i)$.
\end{proof}

\section{Dual constituents and rational Selmer dimensions}\label{sec:dual}

% Dual constituents and rational Selmer dimensions

Throughout, $p$ is an odd prime, $A$ a cyclic realisation at $(p,F,L)$, and $V$, $\rho=\rho_A\otimes1$,
$Z$, $\eD$, $T$, $T^*$, pieces $(Q,\pi)$ with $\iota_Q$, $r_Q$, $\rho_Q$, $Z_Q$, $C^Q$, and
decompositions $(U_i,\pi_i)_{i<k}$ are as in \cref{sec:parts}; \emph{commuting} means commuting with
$Z$ and every $\rho(g)$. We write $S_\chi(Q)$, $r_\chi(Q)$ and $\Gen_Q(\chi)$ for the Selmer space, its
dimension and the generating event of $(\rho_Q,Z_Q,S_A,C^Q)$ (\cref{def:selmer}), and $\rho_i$, $Z_i$,
$C_{i,v}$, $\iota_i$, $r_i$ for the part $(U_i,\pi_i)$.
The part $U_i$ is \emph{self-dual} if $\eD(x,fy)\ne0$ for some commuting $f$ and $x,y\in U_i$.

\paragraph{Nondegeneracy of $\eD$.} If a bilinear form $e$ on $\Qp^m$ has zero left kernel, then so has the
form on $\Qp^{m(p-1)}$ built from $e$ with the weights $w_{jk}$; by field~(6), $\eD$ has zero left kernel. Indeed,
identify the coefficient space with $D=\Qp(\zeta_p)$, with $J$ acting as multiplication by $\zeta_p$. The matrix
of weights is the matrix of $(x,y)\mapsto\Tr_{D/\Qp}\bigl((\zeta_p-\zeta_p^{-1})^{-(p-2)}x\bar y\bigr)$ in the power
basis; the trace pairing is nondegenerate, conjugation is invertible and the multiplier is nonzero, so this
matrix is invertible, and its tensor product with the nondegenerate form $e$ is nondegenerate.
% Lean: Cyclic.weilD_left_nondegenerate, Cyclic.det_traceWeight_ne_zero, Cyclic.eq_zero_of_traceWeight_sum' (B0199/Galois/Nondegenerate.lean)

\begin{proposition}\label{prop:equal-dimensions}
Let $\cA$ satisfy the general Selmer hypotheses, let $p$ be an odd prime, $A\in\cA(p,F,L)$ and
$(U_i,\pi_i)_{i<k}$ a decomposition of $V$. Let $i,j<k$ be such that $\eD(x,y)\ne0$ for some $x\in U_i$
and $y\in U_j$. Then for every character $\chi$, including $\chi=0$, the spaces $S_\chi(U_i)$ and
$S_\chi(U_j)$ are finite-dimensional and $\dim S_\chi(U_i)=\dim S_\chi(U_j)$.
\end{proposition}

\begin{proof}
If $i=j$, then $\eD(x,y)\ne0$ with $x,y\in U_i$, so \cref{prop:realization-algebra}(b) with $f=1$ makes
$S_\chi(U_i)$ finite-dimensional, and the equality is trivial. Let $i\ne j$.
For each infinite place $v$ fix $c_v\in G_v$ with $c_v^2=1$ and $G_v\subseteq\{1,c_v\}$. As $p$ is odd,
$\chi(c_v)=0$ for every character $\chi$. We first show that $S_\chi(U_i)$ and $S_\chi(U_j)$ are
finite-dimensional and
\begin{equation}\label{eq:dimension-formula}
\dim S_\chi(U_i)+\sum_{v\mid\infty}\dim\ker(\rho_i(c_v)-1)
=\dim S_\chi(U_j)+\sum_{\fq\in S_A,\ \fq\mid p}\dim C_{i,\fq}(\chi|_{G_\fq}),
\end{equation}
and then that its two sums are equal.

\paragraph{Paired integral coordinates.} The left kernel of $\eD$ on $U_i\times U_j$ is a stable proper subspace
of the simple $U_i$, as $\eD(Zx,Zy)=\eD(x,y)$ and $\eD$ is cyclotomic by field (6); hence it is $0$, and so is the right kernel. Thus $\dim U_i=\dim U_j=d$. Let $P_i$ be the
projection onto $U_i$ with $\eD(P_ix,y)=\eD(x,y)$ for $y\in U_j$, and $P_j$ the projection onto $U_j$
with $\eD(x,P_jy)=\eD(x,y)$ for $x\in U_i$; both are commuting, by the two invariances of $\eD$ and
the stability of $U_i$ and $U_j$. The set $r_iP_i(T)$ is a stable full lattice $M_i(\Zp^d)$,
and there is $M_j$ with $\eD(\iota_iM_ix,\iota_jM_jy)=\sum_kx_ky_k$; then $M_j(\Zp^d)$ is the dual
lattice of $r_iP_i(T)$ and is stable. Put
$\sigma(g)=M_i^{-1}Z_i^{\rep{\chi(g)}}\rho_i(g)M_i$ and $\tau(g)=M_j^{-1}Z_j^{\rep{\chi(g)}}\rho_j(g)M_j$.
Both preserve $\Zp^d$, are continuous by field (3), and the dot product is perfect with $\sigma(g)x\cdot\tau(g)y=\cyc(g)\,x\cdot y$. Let $R_v=M_i^{-1}C_{i,v}(\chi|_{G_v})$
at old places and $R_v=0$ elsewhere, and $R'_v$ likewise for $j$. Then $M_i$ identifies the space
$S(\sigma,R)$ of classes restricting into $R_v$ at every place with $S_\chi(U_i)$, and likewise
$S(\tau,R')$ with $S_\chi(U_j)$. Put $S^+=S_A\cup h_{S_A}(\chi)$. Outside $S^+$, inertia acts
trivially through $\sigma$ and $\tau$ by field (7), and by field (15) no nonzero vector is fixed by
$\sigma(G_\fq)$ or $\tau(G_\fq)$ at any prime $\fq$.

\paragraph{Finite levels.} Let $X_n$ and $Y_n$ be $(\Zm{p^n})^d$ with the actions of $\sigma$ and $\tau$;
the dot product induces a cyclotomic pairing $X_n\times Y_n\to\Zm{p^n}$ with zero kernels. For a subgroup
$H$ and $W\subseteq\Hone(H,\sigma)$ let $W_n\subseteq\Hone(H,X_n)$ consist of the classes of reductions of
$\Zp^d$-valued cocycles with class in $W$. Put $C_{n,\fq}=(R_\fq)_n$ for $\fq\in S^+$,
$C_{n,\fq}=\Hone_{\rm ur}(G_\fq,X_n)$ for $\fq\notin S^+$, $C_{n,v}=(R_v)_n$ at infinite places,
$S_n=\Sel_{C_n}(X_n)$, and define $C'_n$ and $S'_n$ from $\tau$ and $R'$. Orthogonals $C_n^\perp$ are those
of \cref{def:finite-modules}.

\paragraph{Dual conditions.} There is $k_0$ such that for all $n$ and $\fq\in S^+$,
$p^{k_0} C_{n,\fq}^\perp\subseteq C'_{n,\fq}$ and $p^{k_0} C'_{n,\fq}\subseteq C_{n,\fq}^\perp$. For
$\fq\in S^+\setminus S_A$ we have $\fq\nmid p$, and both inclusions hold because a fixed power of $p$
kills $\Hone(G_\fq,Y_n)$ (Step~1). For $\fq\in S_A$ consider the embeddings $E_i=\iota_iM_i$, $E_j=\iota_jM_j$ and the
restrictions $\theta_i=M_i^{-1}r_iP_i$, $\theta_j=M_j^{-1}r_jP_j$. Here $E_j(\Zp^d)\subseteq T^*$,
$\theta_i(T)\subseteq\Zp^d$, and there is $a$ with $p^aE_i(\Zp^d)\subseteq T$ and $p^a\theta_j(T^*)\subseteq\Zp^d$;
moreover $\eD(E_ix,w)=x\cdot\theta_jw$, $\eD(w,E_jy)=\theta_iw\cdot y$ and $\theta_jE_j=1$. The commuting maps $\pi_i,\pi_j,P_i,P_j$ preserve
$\Kum_\fq$ by fields (4), (5) and (10), so $\iota_i,\iota_j$ carry $C_{i,\fq},C_{j,\fq}$ into $\Kum_\fq$,
and $\theta_i,\theta_j$ carry integral cocycles with class in $\Kum_\fq$ to cocycles with class in
$R_\fq$, $R'_\fq$. For
integral $z,z'$ with classes in $R_\fq,R'_\fq$, the cocycles $p^aE_iz$ and $E_jz'$ have classes in
$\Kum_\fq$ and values in $T$, $T^*$; field (12), with its $N$, approximates $p^N$ times each by Kummer members, and field
(11) makes their cup vanish modulo $p^n$. So $p^{a+2N}$ times the cup of $z,z'$ vanishes modulo $p^n$: the
second inclusion. Conversely, let $n\ge1$ (for $n=0$ there is nothing to prove) and let $w$ represent a class of
$C_{n,\fq}^\perp$, with a locally constant integral lift $\widetilde w$; then $E_j\widetilde w$ is a level-$n$
cocycle with values in $T^*$. Every member $u$ of the Kummer set is $z+dm$ modulo $p^nT$ with $z$
integral of class in $\Kum_\fq$ by field (12), and $\theta_iz$ has class in $R_\fq$; since $u$ differs from $z$
by a coboundary and a $p^nT$-valued map, the cup of $u$ with $E_j\widetilde w$ vanishes modulo $p^n$. By field
(11), $E_j\widetilde w$ is a member of the dual Kummer set, hence $z^*+dm^*$ modulo $p^nT^*$ with $z^*$ of class
in $\Kum_\fq$ by field (12), and $p^aw$, the reduction of $p^a\theta_jE_j\widetilde w$, is congruent to the
reduction of $p^a\theta_jz^*$, of class in $R'_\fq$, plus a coboundary. Thus $k_0=a+2N$ serves at $S_A$.

\paragraph{Step 1.} Let $H$ be $G$ or some $G_\fq$ (for $H=G$ use a prime above $p$). Finitely many
$\sigma(g)-1$, $g\in H$, have common kernel $0$, so $\nrm x\le C\max_k\nrm{(\sigma(g_k)-1)x}$; a lift $x$ of
an $H$-fixed point of $X_n$ has $\nrm x\le Cp^{-n}$, hence $\card X_n^H\le p^{bd}$ for $p^b\ge C$. Field (16)
bounds $\card\Hone(G_\fq,X_n)$ by a constant times $\Nm\fq^{\,nd\ord_\fq(p)}$, where $\ord_\fq(p)$ is the
exponent of $\fq$ in $p\cO_F$ and is $0$ for $\fq\nmid p$; so, by the
lower count of Step~2, $\Hone(G_\fq,\sigma)$ is finite-dimensional; for $\fq\nmid p$ a fixed power of $p$ kills every $\Hone(G_\fq,X_n)$ and
$\Hone(G_\fq,\sigma)=0$. At an infinite place every cocycle $u$, rational or of level
$n$, is the coboundary of $-u(c_v)/2$, and the projector $(1+\sigma(c_v))/2$, integral as $p$ is odd, gives
$\card X_n^{G_v}=p^{nr_v}$, $r_v=\dim\ker(\sigma(c_v)-1)$. The same holds for $\tau$.

\paragraph{Step 2.} Let $H$ be compact with no nonzero fixed vector and $W\subseteq\Hone(H,\sigma)$ of
dimension $w<\infty$. Then $p^{(n-b)w}\le\card W_n\le p^{nw+c}$ for some $b,c$ and $n\ge b$. Let
$u_1,\dots,u_w$ be $\Zp^d$-valued cocycles with classes $p^a$ times a basis of $W$; $\sum_kl_ku_k$ is a
coboundary only for $l=0$. Finitely many evaluations separate the span of the $u_k$ and the maps
$\sigma(\cdot)y-y$, so there is $C$ with $\nrm l\le C$ whenever $\sum_kl_ku_k+(\sigma(\cdot)y-y)$ is
$\Zp^d$-valued, and then $\nrm y\le C'$ by Step~1. Every class of $W_n$ reduces from such a cocycle
with $l\in p^{-b}\Zp^w$, $y\in p^{-b'}\Zp^d$, and depends only on $l$ modulo $p^n$ and $y$ modulo $\Zp^d$:
at most $p^{(n+b)w+b'd}$ classes. If $l,l'\in\Zp^w$ give the same class modulo $p^n$, the bound applied to
$p^{-n}\bigl(\sum_k(l_k-l'_k)u_k-(\sigma(\cdot)y-y)\bigr)$ gives $l\equiv l'\pmod{p^{n-b}}$, $p^b\ge C$; so
there are at least $p^{(n-b)w}$ classes. For $W=R_\fq$, $\fq\in S^+$:
$p^{(n-b)d_\fq}\le\card C_{n,\fq}\le p^{nd_\fq+c_\fq}$, $d_\fq=\dim R_\fq$.

\paragraph{Step 3.} Field (14), applied to $X_n$, $Y_n$, $S'=S^+$ and $C_n$, shows that $S_n$ and
$\Sel_{C_n^\perp}(Y_n)$ are finite and
\begin{equation}\label{eq:dual-gw}
\card S_n\,\card Y_n^G\prod_{\fq\in S^+}\card X_n^{G_\fq}\prod_{v\mid\infty}\card X_n^{G_v}
=\card\Sel_{C_n^\perp}(Y_n)\,\card X_n^G\prod_{\fq\in S^+}\card C_{n,\fq}\prod_{v\mid\infty}\card C_{n,v},
\end{equation}
and likewise for $\tau$. For finite-dimensional $W\subseteq S(\sigma,R)$, Step~2 with global evaluations
gives $p^{(n-b)\dim W}\le\card S_n$. For $0\le j\le n$ the kernel of reduction $S_n\to S_j$ lies in the image
of $S_{n-j}$ under $x\mapsto p^jx$: subtract lifted global and local coboundaries from a representative
reducing to zero and divide by $p^j$; the rational local conditions are subspaces, and unramifiedness
outside $S^+$ survives division. Hence $\card S_n\le\card S_1^{\,n}$, so
$S(\sigma,R)$ has finite dimension $s\le\log_p\card S_1$ and $p^{(n-b)s}\le\card S_n$; likewise $s'$.

\paragraph{Step 4.} For every $\eta>0$ there is $K_\eta$ with $\card S_n\le K_\eta p^{n(s+\eta)}$ for all
$n$. The stable image $I_N\subseteq S_N$ consists of the reductions of elements of $S_l$ for every
$l\ge N$; as $S_N$ is finite, the image of $S_l$ is $I_N$ for $l\ge l_0(N)$. Every $c\in I_N$ is the class of the reduction of an integral cocycle $U$ with
class in $S(\sigma,R)$: by finite branching $c$ extends to compatible classes $c_l\in I_l$, $l\ge N$, whose
representatives, adjusted by lifts of coboundaries, converge to a continuous $\Zp^d$-valued cocycle $U$. At
$\fq\in S^+$, integral local witnesses agreeing with $U$ modulo $p^n$ have coefficients and boundary points
in fixed compact sets by Step~2, and a convergent subsequence puts the class of $U|_{G_\fq}$ in $R_\fq$; at
the other places rational local cohomology vanishes by Step~1, as $S^+$ contains the primes above $p$. With integral $U_1,\dots,U_s$ whose classes are $p^a$ times a basis of $S(\sigma,R)$,
every such $U$ is $\sum_kl_kU_k+(\sigma(\cdot)y-y)$ with $\nrm l$ and $\nrm y$ bounded as in Step~2,
since $\sigma$ has no fixed vector; its class at level $N$ depends on $l$ modulo $p^N$ and $y$ modulo
$\Zp^d$, so $\card I_N\le p^{Ns+c}$ with $c$ independent of $N$. Take an integer $\ell>c/\eta$. For
$n\ge\max(\ell,l_0(\ell))$ the image of $S_n$ in $S_\ell$ is $I_\ell$, and the kernel argument of Step~3 gives
$\card S_n\le p^{\ell s+c}\card S_{n-\ell}$. Iterating, $\card S_n\le K'_0p^{\lfloor n/\ell\rfloor(\ell s+c)}\le
K_\eta p^{n(s+\eta)}$ for a constant $K'_0$ independent of $n$. The same holds for $S'_n$ and $s'$.

\paragraph{Step 5.} By the dual conditions, multiplication by $p^{k_0}$ maps $\Sel_{C_n^\perp}(Y_n)$ into
$S'_n$ and $S'_n$ into $\Sel_{C_n^\perp}(Y_n)$; outside $S^+$ the two families agree by field (17), and at
infinity both are $0$ by Step~1. The $p^{k_0}$-torsion of the classes of $\Hone(G,Y_n)$ unramified outside $S^+$ is bounded
independently of $n$: for $n\ge k_0$ the sequence with $Y_{n-k_0}\xrightarrow{p^{k_0}}Y_n$ bounds it by
$p^{k_0 d}$ times the number of classes of level $k_0$ unramified outside $S^+$, finite by field (14)
with unrestricted conditions there, and the levels $n<k_0$ go into the constant. So there is $K$ with $\card\Sel_{C_n^\perp}(Y_n)\le K\card S'_n$ and
$\card S'_n\le K\card\Sel_{C_n^\perp}(Y_n)$ for all $n$. Put $r=\sum_vr_v$ and $e=\sum_{\fq\in S^+}d_\fq$, and
take $n=B+t$ with $B$ beyond all the thresholds $b$. In \eqref{eq:dual-gw} use $p^{ts}\le\card S_n$,
$p^{tr_v}\le\card X_n^{G_v}$ and $\card Y_n^G,\card X_n^{G_\fq}\ge1$ on the left, and
$\card\Sel_{C_n^\perp}(Y_n)\le K\card S'_n$, $\card X_n^G\le p^{bd}$, $\card C_{n,\fq}\le p^{nd_\fq+c_\fq}$,
$\card C_{n,v}=1$ on the right. With Step~4 for $S'_n$ this gives
$p^{t(s+r)}\le K'p^{(B+t)(s'+\eta)+te}$ for all $t$, hence $s+r\le s'+e+\eta$. In the other direction,
$p^{ts'}\le\card S'_n\le K\card\Sel_{C_n^\perp}(Y_n)$, $p^{td_\fq}\le\card C_{n,\fq}$, the upper bounds of
Step~1 for $\card Y_n^G$, $\card X_n^{G_\fq}$ and $\card X_n^{G_v}$ and Step~4 for $S_n$ give $s'+e\le s+r+\eta$. Letting
$\eta\to0$, $s+r=s'+e$. Finally $R_\fq=0$ unless $\fq\in S_A$ and $\fq\mid p$ (Step~1), where
$\dim R_\fq=\dim C_{i,\fq}(\chi|_{G_\fq})$, and $\sigma(c_v)=M_i^{-1}\rho_i(c_v)M_i$ as $\chi(c_v)=0$. This is \eqref{eq:dimension-formula}.

\paragraph{Traces.} Call an endomorphism $f$ of $V$ \emph{good} if it commutes and preserves every
$\Kum_v(\psi)$ in the sense of field (10). With $\tr_\fq$ as in field (18) for $\psi_\fq=\chi|_{G_\fq}$, put
\[
\Phi(f)=\sum_{\fq\in S_A,\ \fq\mid p}\tr_\fq(f),\qquad
\Psi(f)=\sum_{v\mid\infty}\tr\Bigl(f\,\frac{1+\rho(c_v)}2\Bigr).
\]
On good maps $\tr_\fq$ is the trace on $\Kum_\fq(\psi_\fq)$, so $\Phi$ and $\Psi$ are linear there. The maps $f_{a,k}=(a_W\otimes1)Z^k$, $a\in E$, $k\in\N$, are good by
fields (4) and (10); $\Phi(f_{a,k})=\Tr_{F/\Q}(\tr_Fa_{\rm Lie})\tr(J^k)$ by field (18), while
$\tr\bigl(f_{a,k}(1+\rho(c))/2\bigr)=\frac12\tr\bigl(a_W(1+\rho_A(c))\bigr)\tr(J^k)$, so that field (19) gives
$\Psi(f_{a,k})=\Phi(f_{a,k})$; by linearity every $f$ in their span is good with $\Phi(f)=\Psi(f)$, and
$\pi_i$ lies in this span by field (5), as in the proof of \cref{prop:realization-algebra}. Each $\Kum_\fq(\psi_\fq)$ is finite-dimensional: it lies in
the sum of the images $\iota_l(C_{l,\fq}(\psi_\fq))$, $l<k$, and each
$C_{l,\fq}(\psi_\fq)$ is finite-dimensional by Step~1 in the paired coordinates of $U_l$ and a part pairing
with it, which exists because $\eD$ has zero left kernel. As $\iota_ir_i=\pi_i$, the idempotent induced by $\pi_i$
on $\Kum_\fq(\psi_\fq)$ has image $\iota_i(C_{i,\fq}(\psi_\fq))$, with $\iota_i$ injective; hence $\tr_\fq(\pi_i)=\dim C_{i,\fq}(\psi_\fq)$. At an
infinite place $\pi_i(1+\rho(c_v))/2$ is an idempotent with image $\iota_i\ker(\rho_i(c_v)-1)$, as
$\rho(c_v)^2=1$ commutes with $\pi_i$. So $\Phi(\pi_i)=\Psi(\pi_i)$ equates the two sums
of \eqref{eq:dimension-formula} in $\Qp$, hence in $\N$, and $\dim S_\chi(U_i)=\dim S_\chi(U_j)$.
\end{proof}

For a decomposition $(U_i,\pi_i)_{i<k}$ and $I\subseteq\{0,\dots,k-1\}$ put $\pi_I=\sum_{a\in I}\pi_a$, a
commuting idempotent, and $Q_I=\pi_I(V)$. Call $I$ a \emph{good block} for $i$ if either $I=\{i\}$ and
$U_i$ is self-dual, or $I=\{i,j\}$ with $j\ne i$, $U_i$ not self-dual and $\eD(x,y)\ne0$ for some
$x\in U_i$, $y\in U_j$.

\begin{proposition}\label{prop:blocks}
Let $\cA$ satisfy the Selmer hypotheses, let $p$ be an odd prime, $A\in\cA(p,F,L)$ and
$(U_i,\pi_i)_{i<k}$ a decomposition of $V$.
\begin{enumerate}[label=(\alph*)]
\item Every $i<k$ has a good block. If $I$ is a good block for $i$, then $U_i\subseteq Q_I$, there are a
commuting $f$ and $x,y\in Q_I$ with $\eD(x,fy)\ne0$, and $\pi_a\Theta=0$ on $U_b$ for all distinct $a,b\in I$
and every commuting $\Theta$.
\item Assume the conclusion of \cref{prop:equal-dimensions} for $A$, for every decomposition, every such
pair $i,j$ and every character. If $I$ is a good block for $i$ and $\chi$ a character, then
$\Gen_{Q_I}(\chi)$ holds if
$r_\chi(Q_I)>0$, and also if some $u\in\Zone(G,\rho_\chi)$ with class in $S_\chi(A)$ has
$\pi_a\circ u\notin\Bone(G,\rho_\chi)$ for some $a\in I$.
\item Suppose that $A$ has self-dual constituents, or that the conclusion of \cref{prop:equal-dimensions}
holds for $A$ as in (b); the latter is the case whenever $\cA$ satisfies the general Selmer hypotheses. Then
for every real $H$ the set of $\chi\in\cX_{S_A}(H)$ with $S_\chi(A)\ne0$ is finite, and its cardinality
divided by $s(H)$ tends to $0$ as $H\to\infty$.
\end{enumerate}
\end{proposition}
% Lean: Cyclic.GoodBlock, Cyclic.exists_goodBlock, Cyclic.mem_blockPiece, Cyclic.goodBlock_form, Cyclic.goodBlock_cross, Cyclic.selmer_part_ne_bot, Cyclic.goodBlock_generating, Cyclic.selmerSparse_of_dualSelmer (B0199/Theorems/DualSelmer.lean), Cyclic.goodBlock_mem, Cyclic.goodBlock_generating_of_mem, Cyclic.isGenerating_of_blockRank_pos (B0199/Theorems/DualMoments.lean), Cyclic.blockProj, Cyclic.blockProj_of_mem, Cyclic.blockPiece, Cyclic.SelfDualPart, Cyclic.exists_dual_part, Cyclic.proj_apply_eq_zero_of_not_selfDual, Cyclic.proj_apply_eq_zero_of_not_selfDual' (B0199/Pieces/Blocks.lean), Cyclic.proj_dichotomy, Cyclic.isGenerating_of_block, Cyclic.exists_cocycle_of_selmer_part (B0199/Pieces/Generating.lean), Cyclic.Piece, Cyclic.pieceConditions, Cyclic.localMap_pieceRetraction (B0199/Pieces/Basic.lean), Cyclic.piece_coreConclusion (B0199/Pieces/Core.lean), Cyclic.localMap_of_equivariant (B0199/Realizations/Hypotheses.lean), Cyclic.weilD_left_nondegenerate (B0199/Galois/Nondegenerate.lean), Cyclic.mk_eq_zero_of_sum, Cyclic.mem_selmerP_of_map (B0199/Cohomology/Maps.lean), Cyclic.nonempty_decomposition (B0199/Algebra/Decomposition.lean), Cyclic.isSemisimpleUnder_tensorD, Cyclic.exists_generating, Cyclic.partIdempotent_eq_one, Cyclic.partRep_simple (B0199/Realizations/Parts.lean), Cyclic.SelmerSparse, Cyclic.selmer_bad, Cyclic.finsum_mem_indicator, Cyclic.scale_pos (B0199/Theorems/Selmer.lean), Cyclic.part_coreConclusion (B0199/Realizations/Core.lean), generating_classes (B0199/Main.lean), cor_sparse_self_dual, cor_sparse_general (P0076/Corollaries.lean)

\begin{proof}
(a) If $U_i$ is self-dual, $\{i\}$ is a good block. Otherwise take $x\in U_i$ nonzero; as $\eD$ has zero left
kernel, $\eD(x,y)\ne0$ for some $y$, and writing $y=\sum_j\pi_jy$ gives $j$ with
$\eD(x,\pi_jy)\ne0$; here $j\ne i$, since otherwise $f=\pi_i$ would make $U_i$ self-dual. As $\pi_I=1$ on
$U_a$ for $a\in I$, $U_i\subseteq Q_I$; take $f$ the self-duality witness for $I=\{i\}$, and $f=1$ for
$I=\{i,j\}$. For $I=\{i,j\}$ and a commuting $\Theta$, the subspace $\pi_j\Theta(U_i)\subseteq U_j$ is
stable, hence $0$ or $U_j$; in the second case the $y\in U_j$ with $\eD(x,y)\ne0$ is $\pi_jEx'$ with
$x'\in U_i$, and $\pi_j\Theta$ would make $U_i$ self-dual. Similarly, if $\pi_i\Theta\ne0$ on $U_j$, then by
simplicity $\pi_i\Theta$ maps $U_j$ isomorphically onto $U_i$, and $f=\iota\circ(\pi_i\Theta|_{U_j})^{-1}\circ\pi_i$,
with $\iota$ the inclusion of $U_j$, is commuting with $\eD(x,f(\pi_iEy))=\eD(x,y)\ne0$, a contradiction.

(b) If $u\in\Zone(G,\rho_\chi)$ has class in $S_\chi(A)$ and $\pi_a\circ u\notin\Bone(G,\rho_\chi)$
for every $a\in I$, then $\Gen_{Q_I}(\chi)$: the cocycle $w=r_{Q_I}\circ u$ has class in $S_\chi(Q_I)$,
since $r_{Q_I}$ carries $\Kum_v$ into $C^{Q_I}_v$. Let $e$ be a commuting idempotent on the
coordinates of $Q_I$ with $e\circ w\in\Bone$, and $\Theta=\iota_{Q_I}er_{Q_I}$, so that $\Theta\pi_I=\Theta=\pi_I\Theta$ and
$\Theta\circ u\in\Bone$. By (a), $\pi_a\Theta=\pi_a\Theta\pi_a$ for $a\in I$, so $\pi_a\Theta$ restricts to a commuting
idempotent of the simple $U_a$, which is $0$ or $1$ since its image is stable. If it is $1$ for some $a$,
then $\pi_a\circ u=\pi_a\Theta\circ u\in\Bone$, a contradiction. So it is $0$ for all $a$, whence
$\Theta=\sum_{a\in I}\pi_a\Theta\pi_a=0$ and $e=0$. Now let $u$ be as in
(b) and $I=\{i,j\}$, say $\pi_i\circ u\notin\Bone$ (the case $a=j$ is symmetric). If
$\pi_j\circ u\notin\Bone$, the criterion applies. Otherwise $r_i\circ u$ gives a nonzero class of
$S_\chi(U_i)$, so $S_\chi(U_j)\ne0$ by the assumed equality; including a nonzero class of $S_\chi(U_j)$ by
$\iota_j$, which preserves local conditions as $\pi_j$ preserves $\Kum_v$ (fields (4), (5), (10)), gives $t$
with class in $S_\chi(A)$, values in $U_j$ and $\pi_j\circ t\notin\Bone$. The criterion applies to
$u+t$, as $\pi_i\circ(u+t)=\pi_i\circ u$ and $\pi_j\circ(u+t)\in\pi_j\circ t+\Bone$. For $I=\{i\}$ the criterion applies
directly. If $r_\chi(Q_I)>0$, include a nonzero class of $S_\chi(Q_I)$ by $\iota_{Q_I}$, which preserves local
conditions as $\pi_I$ preserves $\Kum_v$; some $\pi_a$,
$a\in I$, gives a non-coboundary, since otherwise the class, which is the sum of the retractions of the
$\pi_a$-projections, would vanish, and the previous case applies.

(c) By field (5) and \cref{prop:realization-algebra} $V$ has a decomposition; choose a good block $I(i)$
for each $i$, with $I(i)=\{i\}$ if $A$ has self-dual constituents, since every part is then self-dual as in
the proof of \cref{prop:realization-algebra}(c). If $S_\chi(A)\ne0$, a nonzero class $u$
has $\pi_i\circ u\notin\Bone$ for some $i$, since $u=\sum_i\pi_i\circ u$, so $\Gen_{Q_{I(i)}}(\chi)$: by (b),
or in the self-dual case by the criterion at the start of (b), which does not use its assumption. By (a), \cref{prop:realization-algebra} and
\cref{thm:generating} at $h=0$, $\cX_{S_A}(H)$ is finite and the number of its $\chi$ with
$\Gen_{Q_{I(i)}}(\chi)$ is $o(s(H))$; the set in (c) lies in the union of these $k$ sets. Under the general Selmer hypotheses the assumption of
(b) is \cref{prop:equal-dimensions}.
\end{proof}

\section{The two orders and simultaneous stability}\label{sec:fields}

% The two orders and simultaneous stability

\begin{lemma}\label{lem:fields}
Let $p$ be a prime, $F$ a number field, $L$ an algebraic closure of $F$ and $S$ a finite set of
primes of $F$.
\begin{enumerate}[label=(\alph*)]
\item For every character $\chi$ the field $B_\chi$ is finite and Galois over $F$, and
$[B_\chi:F]=p$ if $\chi\ne0$. Every intermediate field $B$ finite and Galois over $F$ with $[B:F]=p$ equals
$B_\chi$ for some character $\chi\ne0$.
\item For every character $\chi\ne0$ the support $h_S(\chi)$ is finite and
$\dF^p\,(\Nm h_S(\chi))^{p-1}\le\abs{d_{B_\chi}}$.
\item $\cD(X)\subseteq\cX_S(H_X)$ for every real $X$.
\item For $B\in\cB(X)$ the character $\chi_B$ of \cref{def:realization-objects} satisfies
$\chi_B\ne0$, $B_{\chi_B}=B$ and $\chi_B\in\cD(X)$; the map $B\mapsto\chi_B$ is injective on
$\cB(X)$, and $\card\cB(X)\le\card T$ for every finite set $T$ of characters containing $\cD(X)$.
Moreover $\card\cD(X)=(p-1)\card\cB(X)$ for every real $X$.
\item If field~(13) of \cref{def:selmer-hypotheses} holds, there is $c>0$ with
$c\,s(H_X)\le\card\cB(X)$ eventually, and there is $c>0$ such that eventually in $H$, if $\cX_S(H)$
is finite then $c\,s(H)\le\card\cX_S(H)$.
\item If $c_0\ge0$ and $c_0X^{1/(p-1)}(\log X)^{\kappa-1}\le\card\cB(X)$ eventually, then eventually
$c_1s(H_X)\le\card\cB(X)$ and $(p-1)c_1s(H_X)\le\card\cD(X)$, where
$c_1=c_0\dF^{p/(p-1)}(p-1)^{\kappa-1}$.
\end{enumerate}
\end{lemma}
% Lean: Cyclic.finiteDimensional_fieldOf, Cyclic.isGalois_fieldOf, Cyclic.finrank_fieldOf, Cyclic.exists_character_of_field (B0199/Densities/Fields.lean), Cyclic.supportNorm_bound, Cyclic.ramificationIdxIn_eq_of_inertia, Cyclic.pow_dvd_differentIdeal_of_inertia (B0199/Densities/Discriminant.lean), Cyclic.supportNorm_le_supportBound, Cyclic.discSample_subset, Cyclic.fieldCharacter, Cyclic.fieldCharacter_spec, Cyclic.fieldCharacter_mem_discSample, Cyclic.fieldCharacter_injOn, Cyclic.ncard_cyclicFields_le, Cyclic.eventually_scale_le_cyclicFields, Cyclic.eventually_scale_le_charSample (B0199/Densities/Counting.lean), ncard_discSample, eventually_cyclicFields_ge (P0076/Counting.lean)

\begin{proof}
(a) As $\ker\chi$ is open and normal, $B_\chi$ is finite
Galois over $F$ and $\Gal(B_\chi/F)\cong G/\ker\chi$; a nonzero $\chi$ is onto $\Fp$, so $[B_\chi:F]=p$. Conversely an isomorphism $\Gal(B/F)\cong\Fp$ composed with
restriction has kernel $\Gal(L/B)$, which is open, so it is a character; it is nonzero as $B\ne F$,
and its fixed field is $B$.
(b) Let $\fq\in h_S(\chi)$ and $g\in I_\fq$ with $\chi(g)\ne0$. The restriction of $g$ to $B=B_\chi$
is nontrivial inertia at $\fP_\fq\cap\cO_B$, so $e(B/F,\fq)\ge2$, and $e(B/F,\fq)f(B/F,\fq)r=p$, with $r$ the
number of primes above $\fq$, gives $e(B/F,\fq)=p$ and residue degree $f(B/F,\fq)=1$. Hence $(\fP_\fq\cap\cO_B)^{p-1}$,
of norm $\Nm\fq^{p-1}$, divides the different $\mathfrak D_{B/F}$; these ideals are pairwise coprime, so $\prod_{\fq\in T}\Nm\fq^{p-1}$ divides $\Nm\mathfrak D_{B/F}\ne0$ for every finite
$T\subseteq h_S(\chi)$. As $\Nm\fq\ge2$, this bounds $\card T$, so $h_S(\chi)$ is finite; with
$T=h_S(\chi)$ the tower formula $\abs{d_B}=\Nm\mathfrak D_{B/F}\,\dF^{p}$ gives the inequality.
(c) If $\abs{d_{B_\chi}}\le X$, divide (b) by $\dF^p$ and take $(p-1)$-st roots.
(d) By (a) some character cuts out $B$, so $B_{\chi_B}=B$, and $\chi_B\ne0$ as $B\ne F$; thus
$\chi_B\in\cD(X)$, and $B=B_{\chi_B}$ gives injectivity, hence $\card\cB(X)\le\card T$. For the count,
$(B,u)\mapsto u\chi_B$ is a bijection from $\cB(X)\times\Fp^\times$ onto $\cD(X)$, since two nonzero
characters with the same kernel differ by a unit; both sides are $0$ when $\cB(X)$ is infinite.
(e) For the first constant apply (f) with the constant $c_0>0$ of field~(13); then $c_1>0$. For the
second put $X=\dF^pH^{p-1}$, so that $H_X=H$ for $H\ge0$, and apply (c) and (d) with $T=\cX_S(H)$ when
it is finite.
(f) Eventually $X\ge\dF^p$, so $H_X\ge1$, $X^{1/(p-1)}=\dF^{p/(p-1)}H_X$ and
$0\le(p-1)\log H_X=\log X-p\log\dF\le\log X$ as $\dF\ge1$. As $\kappa\ge1$, this gives
$(p-1)^{\kappa-1}(\log H_X)^{\kappa-1}\le(\log X)^{\kappa-1}$, hence $c_1s(H_X)\le
c_0X^{1/(p-1)}(\log X)^{\kappa-1}\le\card\cB(X)$; the second bound follows by (d).
\end{proof}

\begin{proof}[Proof of \cref{thm:vanishing}]
Let $A\in\cA(p,F,L)$, $S=S_A$ and $\mathrm{Bad}(H)=\{\chi\in\cX_S(H):S_\chi(A)\ne0\}$.
\Cref{prop:blocks}(c), in its self-dual case for the self-dual version and in its general case for the
general version, shows that $\mathrm{Bad}(H)$ is finite for every $H$ and $\card\mathrm{Bad}(H)/s(H)\to0$;
both versions contain field~(13). By \cref{lem:support-weights}, $\cX_S(H)$ is finite for every $H$, and by
\cref{lem:fields}(c), (d) so are $\cD(X)$ and $\cB(X)$; all the sums compared below are finite. Let $\cY$ be one of the two samples and $U$ of positive lower density
$c_U$ in $\cY$. As this density quotient is eventually at least $c_U$, eventually $\cY(x)$ and $\cY(x)\cap U$ are finite with
$\card(\cY(x)\cap U)\ge c_U\card\cY(x)>0$; splitting $\cY(x)\cap U$ by the event $S_\chi(A)=0$ gives
\[
1-m_\cY(U,S_\chi(A)=0)(x)\le c_U^{-1}\,
\frac{\card\{\chi\in\cY(x):S_\chi(A)\ne0\}}{\card\cY(x)},
\]
so it suffices that the right-hand quotient tends to $0$. Let $c$ be the smaller constant of \cref{lem:fields}(e) and
$H>1$ large, so that $s(H)>0$. For $\cY=\cX_S$ the quotient is at most $c^{-1}\card\mathrm{Bad}(H)/s(H)$.
For $\cY=\cD$ the numerator is at most $\card\mathrm{Bad}(H_X)$ by \cref{lem:fields}(c), and
$\card\cD(X)\ge\card\cB(X)\ge c\,s(H_X)$ by \cref{lem:fields}(d), (e); as $H_X\to\infty$, the quotient is
eventually at most $c^{-1}\card\mathrm{Bad}(H_X)/s(H_X)\to0$.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Let $(\cA,\cC)$ satisfy the stability hypotheses, $p$ a prime, $F$ a number field, $L$ an algebraic closure
of $F$ and $A\in\cA(p,F,L)$. There is a finite set $E_A$ of intermediate fields such that for every real $X$
every $B\in\cB(X)$ with $S_{\chi_B}(A)=0$ and $B\notin E_A$ has $A(B)=A(F)$ and $\corank_A(B)=\corank_A(F)$.
\end{lemma}
% Lean: Cyclic.exists_exceptional_fields (B0199/Theorems/Stability.lean), Cyclic.exists_nsmul_mem_bot, Cyclic.nsmul_mem_bot, Cyclic.exists_finite_representatives, Cyclic.eq_fixedField_stabilizer (B0199/Theorems/Points.lean), Cyclic.fieldCharacter_spec (B0199/Densities/Counting.lean)

\begin{proof}
Let $N$ be as in field~(24). By \cref{lem:fields}(d), $\chi_B\ne0$ and $B_{\chi_B}=B$, so field~(20) at
$\chi_B$ gives the equality of coranks. For the points we use three facts.

First, since $A(F)$ is finitely generated by field~(21) and field~(23) holds, there is a
finite $R\subseteq\Geo$ such that for every $y$ with $Ny\in A(F)$ some $r\in R$ has $y-r\in A(F)$: take
generators $v_1,\dots,v_k$ of $A(F)$ and let $R$ be the union over $e\in\{0,\dots,N-1\}^k$ of the finite
sets $\{z:Nz=\sum_ie_iv_i\}$, and reduce the coefficients of $Ny$ modulo $N$.

Second, field~(25) gives $\rank A(B)\le\rank A(F)$, and $A(F)\subseteq A(B)$ are finitely generated by
field~(21). As $\Q$ is flat, $\Q\otimes A(F)\to\Q\otimes A(B)$ is injective, hence bijective; writing
$1\otimes x=d^{-1}\otimes a$ with $d\ge1$ and $a\in A(F)$, some $n\ge1$ has $ndx=na$, so every $x\in A(B)$ has a
positive multiple in $A(F)$.

Third, if $x\in A(B)$ and $nx\in A(F)$ with $n\ge1$, then for $g\in G$ and $h\in\Gal(L/B)$ we have
$g^{-1}hg\in\Gal(L/B)$, as $B/F$ is Galois, so $gx-x\in A(B)$, and $n(gx-x)=0$. Since $[B:F]=p$, field~(24)
gives $N(gx-x)=0$, that is $Nx\in A(F)$.

Let $E_A=\{L^{\Stab(r)}:r\in R\}$, a finite set. For $x\in A(B)$ the second and third facts give $Nx\in A(F)$, so
$x-r\in A(F)$ for some $r\in R$. Then $r\in A(B)$, and $x\in A(F)$ if $r\in A(F)$. Otherwise
$K=L^{\Stab(r)}$, with $\Stab(r)$ open by field~(22), satisfies $\Gal(L/K)=\Stab(r)\supseteq\Gal(L/B)$, so
$K\subseteq B$, and $K\ne F$ as $r\notin A(F)$; since $[K:F]$ divides $p$, $K=B$ and $B\in E_A$.
\end{proof}

\begin{proof}[Proof of \cref{thm:stability}]
Both versions contain fields~(20)--(26), and \cref{lem:exceptional} gives the finite sets $E_{A_i}$.

\paragraph{Finite exceptional fields for a curve.} Let $X\in\cC(p,F,L)$, so that $J=J_X\in\cA(p,F,L)$
by field~(26). For $y,z\in\Picone$ let $y-z\in\Geo$ be the element $a$ with $a+z=y$; field~(26) gives
$g(y-z)=gy-gz$. There is a finite set $E_X$ such that every $B\in\cB(Y)$, $Y$ real, with $J(B)=J(F)$ and
$B\notin E_X$ has $X(B)=X(F)$. First, if $y\in\Picone$ is fixed by $\Gal(L/B)$, then for every
$g\in G$
\[
gy-y\in J(F)\quad\text{and}\quad p(gy-y)=0. \tag{$\ast$}
\]
Indeed, for $h\in\Gal(L/B)$, $h(gy-y)=g(g^{-1}hg)y-y=gy-y$, so $gy-y\in J(B)=J(F)$; hence
$(gg')y-gy=g(g'y-y)=g'y-y$, so $(gg')y-y=(g'y-y)+(gy-y)$ and $g^ny-y=n(gy-y)$; finally
$g^p\in\ker\chi_B=\Gal(L/B)$, so $p(gy-y)=g^py-y=0$. Second, if $y$ and $y_0$ satisfy $(\ast)$, then
$g(y-y_0)=(gy-y)-(gy_0-y_0)+(y-y_0)$ shows $p(y-y_0)\in J(F)$. Let $R$ be the finite set given by
the first fact in the proof of \cref{lem:exceptional} for $J$ and $N=p$. If no $x_0\in\Pts$ has $\mathrm{abel}(x_0)$ satisfying $(\ast)$, put $E_X=\emptyset$:
for $x\in X(B)$ the point $\mathrm{abel}(x)$ is fixed by $\Gal(L/B)$, so $X(B)$ is empty. Otherwise
fix such an $x_0$, put $y_0=\mathrm{abel}(x_0)$ and $O_r=\Stab(r)\cap\Stab(x_0)$, open by fields~(22)
and~(26), and let $E_X$ be the set of $L^{H}$ for subgroups $H\supseteq O_r$ with $r\in R$. It is
finite: $O_r$ has finite index, and on subgroups $H\supseteq O_r$ the map sending $H$ to its image in the finite
coset set $G/O_r$ is injective. Let $x\in X(B)\setminus X(F)$
and $y=\mathrm{abel}(x)$. By $(\ast)$ and the second step $p(y-y_0)\in J(F)$, so $y-y_0-r\in J(F)$ for
some $r\in R$. Every $g\in O_r$ fixes $y-y_0=(y-y_0-r)+r$ and $y_0$, hence $y$, hence $x$, as $\mathrm{abel}$ is
injective and equivariant. So $O_r\subseteq\Stab(x)$, which is open, proper and contains
$\Gal(L/B)$; as for $A$, $B=L^{\Stab(x)}\in E_X$.

\paragraph{Counting.} As in the proof of \cref{thm:vanishing}, \cref{prop:blocks}(c) applies to every
$A_i$ and every Jacobian $J_{X_j}$, which lies in $\cA(p,F,L)$ by field~(26): for each of these $A'$ the set
$\mathrm{Bad}_{A'}(H)=\{\chi\in\cX_{S_{A'}}(H):S_\chi(A')\ne0\}$ is finite and
$\card\mathrm{Bad}_{A'}(H)/s(H)\to0$. With $c$ the first constant of \cref{lem:fields}(e), eventually
$\card\cB(X)\ge c\,s(H_X)>0$, $\cB(X)$ is finite and $s(H_X)\ge H_X^{1/2}\to\infty$. A field of
$\cB(X)$ at which the assertion for $(A_i)$ fails lies, by \cref{lem:exceptional}, in the union over $i$ of $E_{A_i}$
and of $\{B\in\cB(X):S_{\chi_B}(A_i)\ne0\}$, and $B\mapsto\chi_B$ maps the latter set injectively into
$\mathrm{Bad}_{A_i}(H_X)$ by \cref{lem:fields}(c), (d). Their proportion is at most
$c^{-1}\sum_i(\card\mathrm{Bad}_{A_i}(H_X)+\card E_{A_i})/s(H_X)\to0$. The same holds for the list of
Jacobians. A field at which the assertion of \cref{thm:stability} fails either fails for $(A_i)$,
or fails for the Jacobians, or lies in $\bigcup_jE_{X_j}$, whose proportion is at most
$c^{-1}\card\bigcup_jE_{X_j}/s(H_X)\to0$. As $m_\cB(P)(X)$ is $1$ minus the proportion of failures
once $\card\cB(X)>0$, the theorem follows.

The argument for the list $(A_i)$ alone proves the assertion for abelian lists from their sparse
counts under the stability hypotheses. \Cref{thm:stability} with $k=0$ is the statement for curves
alone, and with $(k,l)=(1,0)$ the statement for one realisation.
% Lean: Cyclic.diophantineStability_of_sparse (B0199/Theorems/Stability.lean), cor_single_stability_self_dual, cor_single_stability_general, cor_curve_stability_self_dual, cor_curve_stability_general (P0076/Corollaries.lean)
\end{proof}

A \emph{reduced curve record} $X$ at
$(p,F,L)$ consists of a cyclic realisation $J_X$, a set $\Pts$ with an action of $G$, a set $\Picone$
with an action of $G$ and the structure of a torsor under the group $\Geo$ of $J_X$, and a map
$\mathrm{abel}\colon\Pts\to\Picone$; $X(K)$ is defined as in \cref{def:realization-objects}.

\begin{corollary}\label{cor:reduced-stability}
Let $\cA$ be a cyclic and $\cC$ a curve realisation class, $p$ an odd prime, $F$ a number field with
algebraic closure $L$, $k,l\in\N$, $A_1,\dots,A_k\in\cA(p,F,L)$ and $X_1,\dots,X_l$ reduced curve records
at $(p,F,L)$ such that for every $j$: $J_{X_j}\in\cA(p,F,L)$, the map $\mathrm{abel}$ is injective and
$G$-equivariant, $g(a+y)=ga+gy$ for $g\in G$, $a\in\Geo$ and $y\in\Picone$, and every element of $\Pts$ has
open stabiliser in $G$. Suppose that either $(\cA,\cC)$ satisfies the general stability hypotheses, or
$(\cA,\cC)$ satisfies the stability hypotheses and every $A_i$ and every $J_{X_j}$ has self-dual
constituents. Then $m_\cB(P)(X)\to1$ as $X\to\infty$, with $P$ as in \cref{thm:stability}.
\end{corollary}
% Lean: ReducedCurve, ReducedCurve.AbelJacobi, ReducedCurve.PicP, ReducedCurve.complete, ReducedCurve.abelJacobi_complete, reduced_stability_self_dual, reduced_stability_general (P0076/Reduced.lean)

\begin{proof}
For a record $X$ as in the statement let $\Picp$ be the quotient of $\Picone^p$ by $y\sim y'$ if
$\sum_i(y_i-y'_i)=0$, with $a\in\Geo$ acting on the entry $0$, $G$ acting on every entry and
$\mathrm{sum}$ the quotient map. This is a torsor under $\Geo$ with an action of $G$, and $\mathrm{sum}$ is
$G$-equivariant, invariant under permutations and satisfies $\mathrm{sum}((a_i+y_i)_i)=\sum_ia_i+
\mathrm{sum}((y_i)_i)$; so $X$ completes to a curve realisation with the same $\Pts$ that satisfies the
conditions of field~(26). Let $\cC'$ assign to $(p,F,L)$ the curve realisations with these properties
whose Jacobian lies in $\cA(p,F,L)$. Fields (1)--(25) do not involve the curve class, so $(\cA,\cC')$
satisfies the hypotheses that $(\cA,\cC)$ satisfies, and \cref{thm:stability} for $(\cA,\cC')$ and the
completions gives the assertion.
\end{proof}

\section{Moments of new corank}\label{sec:moments}

% Moments of new corank

This section proves \cref{prop:corank-bounds} and then \cref{thm:moments}. Throughout, $p$ is odd, $A\in\cA(p,F,L)$, $S=S_A$, and $V$, $\rho=\rho_A\otimes1$ and
$Z$ are as in \cref{def:realization-objects}; $c=c(\rho,Z)$ is the constituent count,
$\Delta(B)=\corank_A(B)-\corank_A(F)$ read in $\R$, $b(x)=\log\log x$, and $\chi_B$ is the character of $B$
fixed in \cref{def:realization-objects}.

\begin{proposition}\label{prop:corank-bounds}
Let $\cA$ be a cyclic realisation class, $p$ an odd prime, $F$ a number field with algebraic closure $L$
and $A\in\cA(p,F,L)$ with $0<\dim A$. Suppose that $\cA$ satisfies the moment hypotheses and $A$ has
self-dual constituents, or that $\cA$ satisfies the general moment hypotheses. Then there are a real $C$
and a family $\cG(H)$ of sets of supports with the following properties, where averages over an infinite
sample are $0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $M\in\N$ there is a real $C_1$ with $m_\cB\bigl(h_S(\chi_B)\notin\cG(H_X)\bigr)(X)\,b(X)^M\le C_1$
eventually in $X$, and a real $C_1'$ with
$\card\{\chi\in\cX_S(H):h_S(\chi)\notin\cG(H)\}\,b(H)^M/\card\cX_S(H)\le C_1'$ eventually in $H$.
\item Eventually in $X$ and in $H$ respectively,
\begin{gather*}
\Ex_\cB\bigl(\one[h_S(\chi_B)\in\cG(H_X)]\,p^{\Delta/((p-1)c)}\bigr)(X)\le C,\\
\frac1{\card\cX_S(H)}\finsum_{\chi\in\cX_S(H)}\one[h_S(\chi)\in\cG(H)]\,p^{\Delta(B_\chi)/((p-1)c)}\le C.
\end{gather*}
\item For every integer $t\ge1$, eventually in $X$ and in $H$ respectively,
$m_\cB(\Delta\ge t(p-1))(X)\le Cp^{-t/c}$ and
$\card\{\chi\in\cX_S(H):\Delta(B_\chi)\ge t(p-1)\}/\card\cX_S(H)\le Cp^{-t/c}$.
\item For every $h\in\N$ there are reals $C_2$ and $C_2'$ with $\Ex_\cB(\Delta^h)(X)\le C_2$ eventually
in $X$ and $\finsum_{\chi\in\cX_S(H)}\Delta(B_\chi)^h/\card\cX_S(H)\le C_2'$ eventually in $H$.
\end{enumerate}
\end{proposition}
% Lean: Cyclic.NewCorankMomentsP, Cyclic.newCorankMoments (B0199/Theorems/CorankMoments.lean), Cyclic.CyclicRealization.NewCorankMomentsBounded, Cyclic.boundedNewRankMoments_of_family, Cyclic.newCorankMomentsBounded_of_selfDual (B0199/Theorems/Moments.lean), Cyclic.boundedNewRankMoments_of_dualSelmer (B0199/Theorems/DualMoments.lean), thm_new_corank_moments (P0076/Theorems.lean)

\begin{proof}[Proof of \cref{prop:corank-bounds}]
We prove (a)--(d) without using $0<\dim A$.

\paragraph{Pieces.} By field (5) and \cref{prop:realization-algebra}, $V$ has a decomposition
$(U_i,\pi_i)_{i<k}$ (\cref{sec:parts}). In the self-dual case put $Q_i=U_i$; in general let $Q_i\supseteq U_i$ be the
blocks of \cref{prop:blocks}. By \cref{prop:realization-algebra} the conclusions of
\cref{thm:generating} hold for each $Q_i$, with the retracted local conditions and $S$; let
$r_i(\chi)$ and $\Gen_i(\chi)$ be its Selmer dimension and generating event, and $\cG_i$, $K_i$ the
support family and constant of its exponential bound. Let $N(H)$ be the set of $\chi\in\cX_S(H)$
with $S_\chi(A)\ne0$. By \cref{prop:blocks}(c), in its self-dual case, respectively its general case,
$N(H)$ is finite and $\card N(H)/s(H)\to0$.

\paragraph{Pointwise bounds.} Let $\chi\ne0$. Let $f_i$ be the retraction onto $Q_i$ and $e_i$ the
inclusion of $Q_i$ followed by $\pi_i$. Both commute with $Z$ and every $\rho(g)$, $f_i$ maps allowed
local classes to allowed ones, and $\sum_ie_if_i=\sum_i\pi_i=1$. Hence
$u\mapsto(f_i\circ u)_i$ induces an injection $S_\chi(A)\to\bigoplus_iS_\chi(Q_i)$: if each
$f_i\circ u$ is the coboundary of $y_i$, then $u=\sum_ie_if_iu$ is the coboundary of $\sum_ie_iy_i$.
The spaces $S_\chi(Q_i)$ are finite-dimensional by \cref{thm:generating}, so field (20) gives
\[
0\le\Delta(B_\chi)=\dim_{\Qp}S_\chi(A)\le\textstyle\sum_ir_i(\chi).
\]
The $U_i$ are nonzero, stable, independent and span $V$, so $k\le c$. If $r_i(\chi)>0$ then
$\Gen_i(\chi)$: for $Q_i=U_i$ because a nonzero commuting idempotent on a simple part is the identity,
and in general by \cref{prop:blocks}. If $n\in\N$, $0<n\le\sum_ir_i$ and $k\le c'$, some $j$ has
$n\le c'r_j$, for otherwise $c'\sum_ir_i<kn\le c'n\le c'\sum_ir_i$ ($k\ge1$ as $\sum_ir_i>0$); then $r_j>0$ and $\Gen_j(\chi)$. For
$n=\Delta(B_\chi)$, taking $c'=c$ gives $p^{n/((p-1)c)}\le p^{r_j/(p-1)}$ and taking $c'=k$ gives
$n^h\le k^h(1+r_j)^h$. Hence, with
\[
T_i(H,\chi)=\one[h_S(\chi)\in\cG_i(H),\ \Gen_i(\chi)]\,p^{r_i(\chi)/(p-1)},\qquad
R_{h,i}(\chi)=\one[\Gen_i(\chi)]\,(1+r_i(\chi))^h
\]
and $\cG(H)=\bigcap_i\cG_i(H)$, we have, for $h\ge1$,
\[
p^{\Delta(B_\chi)/((p-1)c)}\le1+\textstyle\sum_iT_i(H,\chi)\ \text{ if }h_S(\chi)\in\cG(H),\qquad
\Delta(B_\chi)^h\le k^h\textstyle\sum_iR_{h,i}(\chi);
\]
the term $1$ covers $n=0$.

\paragraph{Averaging.} \Cref{lem:support-weights} makes $\cX_S(H)$ finite for every $H$, and
\cref{lem:fields} makes $\cB(X)$ finite by injection; all the sums compared below are finite. By
\cref{lem:fields} there are $c_0,c_1>0$ with $c_0s(H)\le\card\cX_S(H)$ and $c_1s(H_X)\le\card\cB(X)$
eventually; $B\mapsto\chi_B$ is injective on $\cB(X)$ with $\chi_B\ne0$, $B_{\chi_B}=B$ and
$\chi_B\in\cX_S(H_X)$; and $H_X\to\infty$. Put $C=1+\sum_i\max(K_i,0)(c_0^{-1}+c_1^{-1})\ge1$. In the field sample every sum over
$\cB(X)$ of a nonnegative function of $\chi_B$ is at most the sum over $\cX_S(H_X)$, by the injection.

\paragraph{Exceptional supports.} By the union bound the $\chi\in\cX_S(H)$ with $h_S(\chi)\notin\cG(H)$
number at most
\[
\textstyle\sum_i\card\{\chi\in\cX_S(H):h_S(\chi)\notin\cG_i(H)\},
\]
and this times $b(H)^M$ is eventually at most $\sum_iC_{1,i}s(H)$, with the constants of
\cref{thm:generating} for $Q_i$; dividing by $c_0s(H)$ gives (a) for characters with
$C_1'=c_0^{-1}\sum_i\max(C_{1,i},0)$. The fields with $h_S(\chi_B)\notin\cG(H_X)$ inject into the same set
at $H_X$, and eventually $0\le b(X)\le2b(H_X)$ because $\log H_X=(\log X-p\log\dF)/(p-1)$; this gives (a)
for fields with $C_1=2^Mc_1^{-1}\sum_i\max(C_{1,i},0)$.

\paragraph{Exponential bound.} Summing the first of the two pointwise inequalities over the good $\chi$,
and bounding the other terms by $0\le1+\sum_iT_i$,
\[
\finsum_{\chi\in\cX_S(H)}\one[h_S(\chi)\in\cG(H)]\,p^{\Delta(B_\chi)/((p-1)c)}
\le\card\cX_S(H)+\sum_i\finsum_{\chi\in\cX_S(H)}T_i(H,\chi)
\le\card\cX_S(H)+\sum_i\max(K_i,0)\,s(H)
\]
eventually, which is at most $C\card\cX_S(H)$. Over $\cB(X)$ the same computation at $H_X$ ends with
$\card\cB(X)+\sum_i\max(K_i,0)s(H_X)\le C\card\cB(X)$.

\paragraph{Tail.} Let $t\ge1$ and $\varepsilon=p^{-t/c}>0$. If $\Delta(B_\chi)\ge t(p-1)>0$ then
$\chi\in N(H)$ by the bound $\Delta(B_\chi)=\dim S_\chi(A)$. Eventually $\card N(H)\le c_0\varepsilon s(H)\le
C\varepsilon\card\cX_S(H)$, and the fields with $\Delta(B)\ge t(p-1)$ inject into $N(H_X)$, with
$\card N(H_X)\le c_1\varepsilon s(H_X)\le C\varepsilon\card\cB(X)$ eventually. The onset depends on $t$.

\paragraph{Moments.} For $h=0$ the mean is at most $1$. For $h\ge1$ the weighted little-oh of
\cref{thm:generating} for $Q_i$ gives $\finsum_{\chi\in\cX_S(H)}R_{h,i}(\chi)\le s(H)$ eventually for
each $i$, so by the second pointwise inequality the sum of $\Delta(B_\chi)^h$ over $\cX_S(H)$ is at most
$k^{h+1}s(H)\le k^{h+1}c_0^{-1}\card\cX_S(H)$, and over $\cB(X)$ at most
$k^{h+1}s(H_X)\le k^{h+1}c_1^{-1}\card\cB(X)$.
\end{proof}

\begin{lemma}\label{lem:constituent-count}
Let $p$ be a prime, $F$ a number field with algebraic closure $L$ and $A$ a cyclic realisation at
$(p,F,L)$ with $0<\dim A$, and let $\rho$ and $Z$ be as in \cref{def:realization-objects}. Then
$1\le c(\rho,Z)\le2\dim A$.
\end{lemma}
% Lean: constituentCount_bounds, constituentCount_le_of_cyclotomic, mul_le_finrank_of_decomposition, le_finrank_of_invariant, irreducible_cyclotomic_padic (P0076/Constituents.lean), Cyclic.aeval_zetaOp_cyclotomic (B0199/Galois/TensorD.lean)

\begin{proof}
As $\Phi_p$ is irreducible over $\Qp$ (Eisenstein) and $\Phi_p(Z)=0$, a nonzero $Z$-stable subspace is a
vector space over $\Qp[x]/(\Phi_p)$ and has dimension at least $p-1$. The dimensions of $W_0,\dots,W_{k-1}$
as in \cref{def:columns} add up to $2(p-1)\dim A$, so $k\le2\dim A$, and $k=1$ with $W_0=V\ne0$ is allowed.
\end{proof}

\begin{proof}[Proof of \cref{thm:moments}]
Let $h\ge1$. The proof of \cref{prop:corank-bounds} gives its bound (d) for $A$ in both samples without
using $0<\dim A$; let $C_2$ and $C_2'$ be its constants at the exponent $2h$. For $B\in\cB(X)$ we have $\chi_B\ne0$ and
$B_{\chi_B}=B$ by \cref{lem:fields}, so $\Delta(B)=\dim S_{\chi_B}(A)\ge0$ by field (20), and likewise
$\Delta(B_\chi)\ge0$ for every $\chi$. If $\Delta(B_\chi)>0$ then $S_\chi(A)\ne0$; injecting as in the proof of
\cref{prop:corank-bounds} and dividing by the lower bounds of \cref{lem:fields}, \cref{prop:blocks}(c) shows
that the proportion $\delta$ of the sample with $\Delta>0$ tends to $0$ in both samples.

(a) For $x\ge0$, $T>0$ and $h\ge1$ we have $x^h\le T^h\one[x>0]+x^{2h}/T^h$, by the cases $x=0$, $0<x\le T$ and $x>T$. Averaging over a sample, the mean $a$ of $\Delta^h$ satisfies
$a\le T^h\delta+m/T^h$, where $m$ is the mean of $\Delta^{2h}$ and $m\le\max(C_2,C_2')$ eventually. As $\delta\to0$,
$\limsup a\le\max(C_2,C_2',0)/T^h$ for every $T>0$, and $a\ge0$; hence $a\to0$.

(b) Positive lower density gives $\gamma>0$ such that eventually the sample is finite and nonempty with at
least $\gamma$ times its size in the subfamily. As $\Delta^h\ge0$, the restricted sum is at most the full
sum, so the restricted mean is at most $\gamma^{-1}$ times the full mean, which tends to $0$ by (a).
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:generating,thm:vanishing,thm:stability,thm:moments} they are
declarations of batch \texttt{B0199} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0076/lean} of
\cite{li2026math}; for every other numbered statement they are the declarations of the files
named in its row: of that Lake project for a path beginning with \texttt{P0076/}, and of batch
\texttt{B0199} for every other path. A path such as \texttt{B0199/Statements/Main.lean}
denotes the file \path{batches/B0199/B0199/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0199}, and the names in it are relative to the namespace \texttt{B0199}. Batch
\texttt{B0199} contains, in the directory \texttt{batches/B0199/B0198}, unchanged copies of the
files of batch \texttt{B0198} of the same repository on which its proofs depend; a path such as
\texttt{B0198/Statements/Main.lean} denotes the file \path{batches/B0199/B0198/Statements/Main.lean}
of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, and the names in it are relative to
the namespace \texttt{B0198}. A path such as \texttt{P0076/Theorems.lean} denotes the file
\path{papers/P0076/lean/P0076/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0076}. The Lake project requires Mathlib and batch \texttt{B0199}; it
restates \cref{thm:generating,thm:vanishing,thm:stability} as theorems whose types are the
propositions \path{Statements.GeneratingClassesOdd}, \path{Statements.SelmerVanishing} and
\path{Statements.DiophantineStability} of batch \texttt{B0199}, and it proves \cref{thm:moments} as
the theorems \path{cor_moments_vanish} and \path{cor_restricted_moments_vanish}.

The statements of the paper use the conventions of the Lean development. For a set $A$, $\card A$
is its cardinality if $A$ is finite and $0$ otherwise; a sum $\finsum_{a\in A}f(a)$ is the sum over
the finitely many $a\in A$ with $f(a)\ne0$, and $0$ if there are infinitely many; a quotient with
denominator $0$ is $0$; the dimension of an infinite-dimensional vector space is $0$. We use
$\log x=\log\abs x$ for $x\ne0$, $\log0=0$, and for real $y$ the powers $0^y=0$ ($y\ne0$), $0^0=1$
and $x^y=\exp(y\log x)\cos(\pi y)$ for $x<0$. The fields and the carriers in records lie in one
universe, and the records and classes of \cref{sec:realizations} in the next.

\input{leanmap}

\end{document}